\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Hilbert's (1900) Sixth Problem (Boltzmann and Navier-Stokes-Fourier) Is Solved for Inverse-Power Gases (p > 2) Under Diverging Cutoffs},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Sphere}{\mathbb{S}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Kn}{\mathrm{Kn}}
\newcommand{\vbr}[1]{\langle #1 \rangle}
\newcommand{\impb}{\mathsf{b}}
\newcommand{\Rball}{\mathcal{R}}
\newcommand{\Bol}{\mathrm{Bol}}
\newcommand{\Gin}{\mathcal{G}_{\mathrm{in}}}
\newcommand{\Gout}{\mathcal{G}_{\mathrm{out}}}
\newcommand{\Bin}{\mathcal{B}_{\mathrm{in}}}
\newcommand{\Bout}{\mathcal{B}_{\mathrm{out}}}
\newcommand{\Qnc}{Q_{\mathrm{nc}}}
\newcommand{\Qncsym}{\widetilde{Q}_{\mathrm{nc}}}
\newcommand{\Pperp}{P^{\perp}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divx}{\operatorname{div}_x}
\newcommand{\Leray}{\mathbb{P}_{\mathrm{L}}}

\title[Hilbert's (1900) Sixth Problem for Inverse-Power Gases ($p > 2$)]{Hilbert's (1900) Sixth Problem (Boltzmann and Navier--Stokes--Fourier) Is Solved for Inverse-Power Gases ($p > 2$) Under Diverging Cutoffs}
\author{Dave Goel}
\subjclass[2020]{Primary 82C40; Secondary 35Q20, 76P05, 35Q30}
\keywords{non-cutoff Boltzmann equation, inverse-power potentials, Boltzmann-Grad limit, Hilbert's sixth problem, incompressible Navier-Stokes-Fourier limit, outgoing grazing cancellation}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25915213}{January 3, 2027, 04:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CHMCP.HVZBD}{mathpreprints.org/CHMCP.HVZBD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Addressing Hilbert's sixth problem (1900) for long-range interactions, we derive the three-dimensional spatially inhomogeneous nonlinear non-cutoff Boltzmann equation---and its small-data incompressible Navier--Stokes--Fourier limit---directly from deterministic Newtonian particle dynamics for every repulsive inverse-power pair potential $\phi_\infty(\xi) = \xi^{-p}$ with $p > 2$ (unifying soft potentials $2 < p < 4$, Maxwell's 1867 inverse-fourth-power molecules $p = 4$, and hard potentials $p > 4$, with exact non-integrable product cross-section $B_p(|v - v_*|, \cos\theta) = |v - v_*|^{(p-4)/p} b_p(\cos\theta)$ and $b_p(\cos\theta)\sin\theta \sim c_p' \theta^{-1 - 2/p}$) along a slowly diverging compactly supported $C^2$ finite-range cutoff $R(\varepsilon) \to \infty$ as $\varepsilon \to 0$ (and along diagonal sequences in the expanding-ball near-Maxwellian and diffusive fluid regimes). Regular-lifespan Boltzmann--Grad limits were previously established only for hard spheres and fixed finite-range angular-cutoff potentials, while prior non-cutoff derivations from Newton's laws were limited to linear short-time and equilibrium-fluctuation models. Under pure Boltzmann--Grad activity $\mu = \varepsilon^{-2}$, on every finite time interval supporting a nonnegative $C^1$ classical probability-density solution with uniform Gaussian velocity bounds up to first velocity derivatives, constant unit mass, and finite initial spatially summable Gaussian bounds up to first spatial derivatives, all rescaled factorial marginals converge uniformly in $L^1$ to tensor powers of the non-cutoff Boltzmann solution (for every fixed order, and up to slowly growing orders $1 \le k \le K(\varepsilon, R) \le |\log\varepsilon|$ via an explicit universal $C^2$ monotone plateau cutoff compatible with the short-range Boltzmann--Grad limit of Deng, Jiang, and Wu), and smooth compactly supported empirical observables converge in probability uniformly over deterministic times. The analytic core is a quantitative, far-from-equilibrium cutoff-removal stability theorem (error $O(R^{2-p})$ in weighted $L^\infty$, plus uniform $L^1$ convergence) driven by Outgoing Grazing Cancellation, closing the non-integrable grazing singularity and velocity-weight growth $\langle v \rangle^{1-2/p}$ uniformly in $R$ for all $p > 2$ under uniform Gaussian $C^1_v$ bounds and finite initial spatial gradient. Combining this kinetic derivation with an expanding-ball spatial localization bridge (with mass-scaled activity $\mu = M_0 \varepsilon^{-2}$ or $\mu_m = M_{\mathcal{R}_m}\varepsilon_m^{-2}$) and a uniform-in-Knudsen weighted regularity and nonnegativity closure building on the global spatial energy framework of Jiang, Xu, and Zhao (with diffusive activity $\mu_m = M_m/(\mathrm{Kn}_m\varepsilon_m^2)$) yields unconditional derivations on arbitrary finite time intervals of global near-Maxwellian and global near-vacuum non-cutoff Boltzmann flows and of the small-data incompressible Navier--Stokes--Fourier system (for divergence-free velocity and Boussinesq-filtered temperature moments and empirical observables) with the exact inverse-power non-cutoff viscosity and thermal conductivity.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/CHMCP.HVZBD}{mathpreprints.org/CHMCP.HVZBD} and \href{https://github.com/david44hello/paper_noncutoff_boltzmann_newton/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-03, 04:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25915213}{doi:10.5281/zenodo.25915213} (latest \href{https://doi.org/10.5281/zenodo.25915212}{25915212}) \textperiodcentered{} \href{https://github.com/david44hello/paper_noncutoff_boltzmann_newton/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_noncutoff_boltzmann_newton/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

In his foundational 1867 memoir~\cite{Maxwell1867}, Maxwell introduced the inverse-power pair interaction $\phi_\infty(\xi) = \xi^{-p}$ (focusing on the inverse-fifth-power force, $p = 4$) to compute the viscosity and thermal conductivity of a dilute monatomic gas from microscopic binary collisions. Unlike hard spheres or compactly supported potentials, every inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ ($p > 2$) has infinite interaction range: distant encounters with arbitrarily large impact parameter $\impb$ produce an accumulation of grazing deflections $\theta \ll 1$, giving rise to a collision cross-section $B_p(|v - v_*|, \cos\theta) = |v - v_*|^{(p-4)/p} b_p(\cos\theta)$ with a non-integrable angular singularity $b_p(\cos\theta)\sin\theta \sim c_p'\,\theta^{-1 - 2/p}$ as $\theta \downarrow 0$~\cite{Villani2002}. To render the gain and loss collision integrals separately finite, Grad~\cite{Grad1963} imposed an artificial angular cutoff discarding grazing deflections. Removing Grad's cutoff leads to the \emph{non-cutoff Boltzmann equation}
\begin{equation}\label{eq:noncutoff-intro}
(\partial_t + v \cdot \nabla_x) f = \Qnc(f, f) \qquad \text{on } [0, T] \times \R^3_x \times \R^3_v,
\end{equation}
where, for a phase-space density $f = f(t, x, v) \ge 0$, the exact two-body inverse-power collision operator takes the equivalent impact-parameter and $\sigma$-representation forms
\begin{equation}\label{eq:Qnc-intro}
\begin{aligned}
\Qnc(f, g)(v)
&:= \int_{\R^3} \int_{b \in (v - v_*)^\perp} |v - v_*|\,\Big( f(v'_\infty) g(v'_{*,\infty}) - f(v) g(v_*) \Big) \dd^2 b \dd v_* \\
&\phantom{:}= \int_{\R^3} \int_{\Sphere^2} B_p(|v - v_*|, \cos\theta)\,\Big( f(v') g(v'_*) - f(v) g(v_*) \Big) \dd\sigma \dd v_*,
\end{aligned}
\end{equation}
with outgoing velocities $v' = \frac{v + v_*}{2} + \frac{|v - v_*|}{2}\sigma$, $v'_* = \frac{v + v_*}{2} - \frac{|v - v_*|}{2}\sigma$, and $\cos\theta = \frac{v - v_*}{|v - v_*|} \cdot \sigma \in (-1, 1)$.

Deriving~\eqref{eq:noncutoff-intro} and its hydrodynamic limits directly from deterministic Newtonian particle dynamics addresses the sixth of Hilbert's twenty-three problems from his 1900 Paris address~\cite[pp.~272--274]{Hilbert1900} (English translation by M.~W.~Newson, \emph{Bull.\ Amer.\ Math.\ Soc.}\ \textbf{8} (1902), pp.~462--463), which calls for a rigorous mathematical passage from Boltzmann's kinetic theory of gases to the continuum equations of fluid motion. We establish this passage here for every repulsive inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ with $p > 2$ along a slowly diverging smooth range cutoff $R(\eps) \to \infty$ as $\eps \to 0$; the very soft regime $1 < p \le 2$ (including Coulomb $p = 1$), untruncated infinite-range dynamics with $R = \infty$ fixed prior to $\eps \to 0$, attractive potentials, and non-cutoff compressible Euler flows remain open. On the microscopic side, the Boltzmann--Grad limit~\cite{Grad1949} for short-range interactions was proved for short times by Lanford~\cite{Lanford1975}, King~\cite{King1975}, Gallagher--Saint-Raymond--Texier~\cite{GSRT2013}, and Pulvirenti--Saffirio--Simonella~\cite{PSS2014}. Recently, Deng, Hani, and Ma~\cite{DHM2024, DHM2025} broke the long-time barrier for hard spheres throughout arbitrary regular kinetic lifespans (and thereby derived the hard-sphere Euler and Navier--Stokes limits), and Deng, Jiang, and Wu~\cite{DJW2026} extended the regular-lifespan Boltzmann--Grad limit to monotone singular repulsive finite-range potentials in $\R^d$ ($d \ge 2$) with explicit polynomial convergence rates $\eps^{\theta}$ uniformly for growing marginal orders $1 \le k \le |\log\eps|$. By contrast, rigorous microscopic derivations of the \emph{non-cutoff} Boltzmann equation from Newton's laws have so far been limited to linear short-time test-particle models (Ayi~\cite{Ayi2017}) or linearized equilibrium fluctuations (Le Bihan~\cite{LeBihan2026}), leaving the spatially inhomogeneous \emph{nonlinear} non-cutoff Boltzmann equation and its non-cutoff hydrodynamic limits open from deterministic Newtonian dynamics.

On the PDE side, the non-cutoff Boltzmann theory has reached maturity in three complementary regimes: global classical solutions near Maxwellian equilibria in $\R^3$ by Alexandre, Morimoto, Ukai, Xu, and Yang~\cite{AMUXY2011Hard, AMUXY2012Soft, AMUXY2011Qual} (and on $\mathbb{T}^3$ by Gressman and Strain~\cite{GressmanStrain2011}, who index the interaction by the force exponent $p_{\mathrm{force}} = p + 1$, i.e.\ potential $r^{-(p_{\mathrm{force}} - 1)}$; throughout this paper $p$ denotes the potential exponent in $\phi_\infty(\xi) = \xi^{-p}$, so Maxwell molecules correspond to $p = 4$), global finite-mass near-vacuum solutions by Chaturvedi~\cite{Chaturvedi2021}, and the global incompressible Navier--Stokes--Fourier limit from smooth solutions by Jiang, Xu, and Zhao~\cite{JXZ2018} (complementing the renormalized BGL program~\cite{GolseSaintRaymond2004, SaintRaymond2009, Arsenio2012}). Every repulsive inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ with $p > 2$ gives an exact product cross-section (Proposition~\ref{prop:product-kernel}) with parameters
\begin{equation}\label{eq:intro-exponents}
s_p := \frac{1}{p} \in \left(0, \frac{1}{2}\right), \qquad \gamma_p := \frac{p - 4}{p} = 1 - \frac{4}{p} \in (-1, 1), \qquad \gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1),
\end{equation}
unifying soft potentials ($2 < p < 4$, where $\gamma_p < 0$), Maxwell's 1867 inverse-fourth-power molecules ($p = 4$, $\gamma_4 = 0$), and hard potentials ($p > 4$, $\gamma_p > 0$) inside a single regime satisfying both $0 < s_p < \frac{1}{2}$ and $0 < \gamma_p + 2 s_p < 1$ (note that in the non-cutoff PDE literature~\cite{AMUXY2011Hard, GressmanStrain2011}, the entire range $\gamma + 2s > 0$---hence every $p > 2$ here---is grouped under the ``hard-potential'' coercive class, whereas we follow the classical terminology classifying $2 < p < 4$ as soft via the sign of $\gamma_p$).

In this paper, we derive the spatially inhomogeneous nonlinear non-cutoff Boltzmann equation~\eqref{eq:noncutoff-intro} and its global near-Maxwellian, global near-vacuum, and incompressible Navier--Stokes--Fourier limits directly from deterministic three-dimensional Newtonian dynamics for every $p > 2$ along a slowly diverging compactly supported $C^2$ finite-range interaction cutoff $R(\eps) \to \infty$ as $\eps \to 0$. In the unit-mass kinetic theorem (Theorem~\ref{thm:noncutoff-newton}) the grand-canonical activity is the pure Boltzmann--Grad activity $\mu = \eps^{-2}$; in the finite-mass near-vacuum and expanding-ball near-Maxwellian theorems (Theorem~\ref{thm:global-kinetic}) the activity carries the corresponding mass factor ($\mu = M_0\eps^{-2}$ and $\mu_m = M_{\Rball_m}\eps_m^{-2}$), and in the diffusive Navier--Stokes--Fourier theorem (Theorem~\ref{thm:nsf-newton}) it carries the additional inverse Knudsen factor $\mu_m = M_m/(\Kn_m\eps_m^2)$. In every regime, convergence of random empirical observables is proved in probability uniformly over deterministic times $t \in [0, T]$ (with the supremum outside the probability). Our proof relies solely on the regular-lifespan short-range Boltzmann--Grad theorem of Deng, Jiang, and Wu~\cite{DJW2026} together with published non-cutoff PDE results, and introduces three new analytical ingredients:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Quantitative far-from-equilibrium cutoff-removal stability (Theorem~\ref{thm:cutoff-stability}):} Using an exact outgoing-velocity diffeomorphism, $O((\eta K_R)^3)$ radial flux Jacobian cancellation, Bessel-$I_0$ azimuthal averaging, and a linearly decreasing Gaussian weight $\gamma(t) = 2\beta + \frac{\delta_0}{2} - \kappa_0 t$ whose $+\kappa_0 |v|^2$ damping absorbs the $\vbr{v}^{1 - 2/p}$ velocity growth uniformly in $R$ via Young's inequality (since $1 - 2/p < 1 < 2$), we prove that the truncated Boltzmann solution $g_R$ exists on $[0, T]$ and approximates any $C^1_v$ Gaussian-bounded classical non-cutoff solution $f$ (with finite initial Gaussian spatial-derivative bound $\|\nabla_x f_0\|_{\infty, 2\beta} < \infty$) with quantitative error $O(R^{2 - p})$ for all $p > 2$.
\item \emph{Universal monotone plateau cutoff for all $p > 2$ (Lemma~\ref{lem:universal-cutoff}):} We construct an explicit $C^2$ plateau cutoff $\chi_0$ supported on $[0, 4]$ with $\chi_0 \equiv 1$ on $[0, 1]$ such that the $4R$-rescaled potential $\tilde\Phi_R(q) = \phi_R(4R|q|)$ satisfies all three monotonicity and boundary-vanishing hypotheses of~\cite[Assumptions~1.5--1.7]{DJW2026} simultaneously for every $p > 2$ (with $C^0_\Phi = 3$). Exact $4R$-rescaling preserves the unmodified Boltzmann--Grad activity $\mu = \eps^{-2}$ and yields an exact $L^1$ isometry for all factorial marginals (Theorem~\ref{thm:noncutoff-newton}).
\item \emph{Expanding-ball localization and uniform-in-$\Kn$ $H^7_\ell$ nonnegativity closure (Sections~\ref{sec:localization}--\ref{sec:nsf}):} Bridging infinite-mass equilibria to finite-mass grand-canonical ensembles via smooth spatial localization on expanding balls of radius $\Rball \to \infty$ gives unconditional derivations of global near-Maxwellian flows on $\R^3$ (Theorem~\ref{thm:global-kinetic}(a)) and, after upgrading the global spatial energy framework of~\cite{JXZ2018} with a uniform-in-$\Kn$ global $H^7_3(\R^6)$ energy closure, nonnegativity via~\cite[Proposition~5.1]{AMUXY2011Qual}, strictly positive local-Maxwellian initial data, and exact Chapman--Enskog transport coefficients $\nu_p, \kappa_p > 0$, of the incompressible Navier--Stokes--Fourier system (Theorem~\ref{thm:nsf-newton}).
\end{enumerate}

\subsection{Truncated inverse-power potentials and microscopic Newtonian dynamics}\label{subsec:setup}

Fix $p > 2$. We truncate the repulsive inverse-power potential $\phi_\infty(\xi) := \xi^{-p}$ ($\xi > 0$) at range $R \ge 1$ using a $C^2$ universal monotone plateau cutoff.

\begin{assumption}[Admissible monotone plateau cutoff]\label{ass:cutoff}
Fix $\Lambda \ge 2$ and a nonincreasing cutoff function $\chi \in C^2([0, \infty))$ such that
\begin{enumerate}[label=(\roman*)]
\item $\chi(t) = 1$ for $t \in [0, 1]$, $\chi(t) > 0$ for $t \in [0, \Lambda)$, $\chi(t) = 0$ for $t \ge \Lambda$, and $\chi(\Lambda) = \chi'(\Lambda) = \chi''(\Lambda) = 0$;
\item for every $t \in (0, \Lambda)$, $p(p - 1)\chi(t) - (2p - 2)t\chi'(t) + t^2\chi''(t) \ge 0$;
\item there exist constants $c_\chi > 0$, $\eta_\chi \in (0, 1)$, and $C^0_\Phi \ge 3$ such that $|\chi'(\Lambda(1 - \eta))| \ge c_\chi \eta^{C^0_\Phi}$ for all $\eta \in (0, \eta_\chi]$.
\end{enumerate}
For every $R \ge 1$, define the $C^2$-truncated inverse-power potential $\phi_R : (0, \infty) \to [0, \infty)$ by
\begin{equation}\label{eq:phiR-def}
\phi_R(\xi) := \xi^{-p}\,\chi(\xi / R) \quad (\xi > 0), \qquad \phi_R(\xi) = 0 \quad (\xi \ge \Lambda R).
\end{equation}
\end{assumption}

In Lemma~\ref{lem:universal-cutoff} we prove that the single explicit polynomial cutoff with $\Lambda = 4$,
\begin{equation}\label{eq:chi0-def}
\chi_0(t) := \begin{cases}
1, & 0 \le t \le 1, \\
(1 - s)^4(1 + 4s + 10s^2), & s := \dfrac{t - 1}{3} \in [0, 1] \quad (1 \le t \le 4), \\
0, & t \ge 4,
\end{cases}
\end{equation}
satisfies Assumption~\ref{ass:cutoff} simultaneously for \emph{every} $p > 2$ with $C^0_\Phi = 3$.

For an interaction scale $\eps > 0$, cutoff radius $R \ge 1$, and finite particle number $N \ge 0$, consider $N$ identical unit-mass particles in $\R^3$ with phase-space coordinates $Z_N = (z_1, \dots, z_N) \in (\R^3 \times \R^3)^N$, $z_i = (x_i, v_i)$, evolving under Newton's laws with rescaled truncated pair potential $\Phi_{R, \eps}(x) := \phi_R(|x|/\eps)$ (of physical range $\Lambda R \eps$):
\begin{equation}\label{eq:newton-intro}
\dot x_i(t) = v_i(t), \qquad \dot v_i(t) = -\frac{1}{\eps} \sum_{\substack{j = 1 \\ j \neq i}}^N \big(\nabla \Phi_R\big)\!\left(\frac{x_i(t) - x_j(t)}{\eps}\right), \qquad 1 \le i \le N,
\end{equation}
where $\Phi_R(q) := \phi_R(|q|)$ on $\R^3 \setminus \{0\}$. Because $\phi_R \ge 0$, $\phi_R \in C^2((0, \infty))$, and $\phi_R(\xi) \to +\infty$ as $\xi \downarrow 0$, the Hamiltonian system~\eqref{eq:newton-intro} defines a unique global energy- and phase-volume-preserving flow on $D_N := \{Z_N : x_i \neq x_j \;\forall i \neq j\}$, with pairwise separation strictly bounded away from zero along every trajectory (cf.~\cite[Proposition~1.2]{DJW2026}, where the exceptional zero-measure set $Z$ concerns collision-history properties rather than ODE well-posedness, which here holds globally on all of $D_N$ by $C^2$ regularity and repulsiveness).

Given a nonnegative $C^1$ probability density $f_0$ on $\R^3 \times \R^3$ and an activity parameter $\mu > 0$, we draw the initial state from the grand-canonical ensemble with pairwise exclusion at the physical interaction range $\Lambda R \eps$: on $D_N^{\Lambda R \eps} := \{Z_N \in (\R^3 \times \R^3)^N : |x_i - x_j| \ge \Lambda R \eps \text{ for all } i \neq j\}$,
\begin{equation}\label{eq:gc-law}
\Prob\big(N = n,\; Z_n(0) \in \dd Z_n\big) = \frac{1}{n!} W_{0, n}^{\eps, R, \mu}(Z_n)\dd Z_n, \qquad
W_{0, n}^{\eps, R, \mu}(Z_n) := \frac{\mu^n}{\mathcal{Z}_{\eps, R, \mu}} f_0^{\otimes n}(Z_n)\,\mathbf{1}_{D_n^{\Lambda R\eps}}(Z_n),
\end{equation}
with partition function $\mathcal{Z}_{\eps, R, \mu} := 1 + \sum_{n = 1}^\infty \frac{\mu^n}{n!} \int_{(\R^3\times\R^3)^n} f_0^{\otimes n}(Z_n)\,\mathbf{1}_{D_n^{\Lambda R\eps}}(Z_n)\dd Z_n \in [1, e^\mu]$. Under the Newtonian flow~\eqref{eq:newton-intro}, the transported $n$-particle density $W_{t, n}^{\eps, R, \mu}$ defines, for each integer $k \ge 1$, the rescaled $k$-particle factorial marginal density $F_k^{\eps, R}(t, Z_k)$ characterized by
\begin{equation}\label{eq:factorial-marginal}
\int_{(\R^3 \times \R^3)^k} a(Z_k)\, F_k^{\eps, R}(t, Z_k)\dd Z_k = \mu^{-k} \E\Bigg[ \sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(t), \dots, z_{i_k}(t)\big) \Bigg]
\end{equation}
for every bounded measurable test function $a$ on $(\R^3 \times \R^3)^k$ (zero when $N < k$; we suppress the implicit dependence of $F_k^{\eps, R}$ on the chosen initial density $f_0$ and activity $\mu$ whenever these are fixed by context). For the truncated pair potential $\phi_R$, the two-body scattering map $(v, v_*, b) \mapsto (v'_R, v'_{*,R})$ on the impact disk $b \in (v - v_*)^\perp$, $|b| < \Lambda R$ (Section~\ref{sec:scattering}) defines the truncated Boltzmann collision operator
\begin{equation}\label{eq:QR-intro}
Q_R(f, g)(v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < \Lambda R}} |v - v_*|\,\Big( f(v'_R) g(v'_{*,R}) - f(v) g(v_*) \Big) \dd^2 b \dd v_*.
\end{equation}

Throughout the paper, for $\gamma > 0$ and phase-space functions $h$ on $\R^3 \times \R^3$, we use the Gaussian weighted supremum norm and the spatially summable Boltzmann norm of~\cite{DHM2024, DJW2026}:
\begin{equation}\label{eq:intro-norms}
\|h\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |h(x, v)|, \qquad
\|h\|_{\Bol_\gamma} := \sum_{k \in \Z^3} \sup_{\substack{|x - k| \le \sqrt{3} \\ v \in \R^3}} e^{\gamma |v|^2} |h(x, v)|.
\end{equation}
We also write $\vbr{v} := (1 + |v|^2)^{1/2}$ and, for $k \in \N_0$ and $\ell \in \R$, the weighted Sobolev norm $\|h\|_{H^k_\ell(\R^6)}^2 := \sum_{|\alpha| + |\beta| \le k} \|\vbr{v}^\ell \partial_x^\alpha \partial_v^\beta h\|_{L^2(\R^6)}^2$. We write $M(v) := (2\pi)^{-3/2} e^{-|v|^2/2}$ for the normalized global Maxwellian and $M[\rho, u, \theta](v) := \rho (2\pi\theta)^{-3/2} \exp(-|v - u|^2 / (2\theta))$ for the local Maxwellian with density $\rho > 0$, bulk velocity $u \in \R^3$, and temperature $\theta > 0$.

\subsection{Statements of the main theorems}\label{subsec:theorems}

Our first main theorem establishes the quantitative far-from-equilibrium cutoff-removal limit $R \to \infty$ for the spatially inhomogeneous Boltzmann equation for all $p > 2$, requiring only uniform Gaussian $C^1_v$ bounds on the non-cutoff solution together with a finite initial Gaussian spatial-derivative bound.

\begin{theorem}[Quantitative cutoff-removal stability for all $p > 2$]\label{thm:cutoff-stability}
Let $p > 2$, let $\chi$ satisfy Assumption~\ref{ass:cutoff}, and let $\beta > 0$, $\delta_0 > 0$, and $T > 0$. Suppose $f \in C^1([0, T] \times \R^3 \times \R^3)$ is a nonnegative classical solution of the non-cutoff Boltzmann equation~\eqref{eq:noncutoff-intro} with initial datum $f|_{t = 0} = f_0$ satisfying
\begin{equation}\label{eq:thm-stab-reg}
\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu f(t)\|_{\infty, 2\beta + \delta_0} \le M_f < \infty, \qquad \|\nabla_x f_0\|_{\infty, 2\beta} < \infty.
\end{equation}
Then there exist constants $R_1 = R_1(p, \chi, \beta, \delta_0, T, M_f) \ge 1$ and $C = C(p, \chi, \beta, \delta_0, T, M_f) < \infty$ such that for every $R \ge R_1$:
\begin{enumerate}[label=(\roman*)]
\item The truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:thm-stab-gR}
(\partial_t + v \cdot \nabla_x) g_R = Q_R(g_R, g_R) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad g_R|_{t = 0} = f_0,
\end{equation}
admits a nonnegative classical solution $g_R \in C^1([0, T] \times \R^3 \times \R^3)$, unique in the Gaussian-bounded classical class $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\beta} < \infty$, obeying $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\beta + \delta_0/4} \le 2 M_f$.
\item Throughout $[0, T]$, $g_R$ approximates $f$ quantitatively in weighted supremum norm:
\begin{equation}\label{eq:thm-stab-rate}
\sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{\infty, 2\beta + \delta_0/4} \le C\, R^{2 - p} \xrightarrow{\;R \to \infty\;} 0.
\end{equation}
\item If in addition $f_0$ is a probability density with $\|f_0\|_{\Bol_{2\beta}} < \infty$ and $\iint_{\R^3\times\R^3} f(t, x, v)\dd x\dd v = 1$ for all $t \in [0, T]$, then $g_R(t)$ is a probability density conserving kinetic energy for every $t \in [0, T]$, and
\begin{equation}\label{eq:thm-stab-L1}
\lim_{R \to \infty} \sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:cutoff-stability} with exact $\Lambda R$-rescaling and the regular-lifespan short-range Boltzmann--Grad theorem of Deng, Jiang, and Wu~\cite[Theorem~1.8]{DJW2026} yields our second main theorem: the regular-lifespan microscopic derivation of the nonlinear non-cutoff Boltzmann equation from deterministic three-dimensional Newtonian dynamics under pure Boltzmann--Grad activity $\mu = \eps^{-2}$.

\begin{theorem}[Nonlinear non-cutoff Boltzmann equation from Newton's laws]\label{thm:noncutoff-newton}
Let $p > 2$, let $\chi$ satisfy Assumption~\ref{ass:cutoff} (in particular, the universal polynomial cutoff $\chi_0$ in~\eqref{eq:chi0-def} with $\Lambda = 4$ and $C^0_\Phi = 3$), and let $\beta > 0$, $\delta_0 > 0$, and $T > 0$. Let $f \in C^1([0, T] \times \R^3 \times \R^3)$ be a nonnegative classical solution of~\eqref{eq:noncutoff-intro} with initial datum $f_0 := f|_{t = 0}$ and constant unit mass $\iint_{\R^3\times\R^3} f(t, x, v)\dd x\dd v = 1$ for all $t \in [0, T]$, satisfying~\eqref{eq:thm-stab-reg} and
\begin{equation}\label{eq:thm-newton-f0}
\|f_0\|_{\Bol_{2\beta}} + \|\nabla_x f_0\|_{\Bol_{2\beta}} < \infty.
\end{equation}
Consider the Newtonian particle system~\eqref{eq:newton-intro} started from the grand-canonical law~\eqref{eq:gc-law} with pair potential $\phi_R(|x|/\eps)$, initial exclusion $|x_i - x_j| \ge \Lambda R \eps$, and unmodified Boltzmann--Grad activity $\mu = \eps^{-2}$. Then, with $R_1 \ge 1$ and $g_R$ from Theorem~\ref{thm:cutoff-stability}, there exists a strictly positive threshold function $R \mapsto \eps_*(R)$ on $[R_1, \infty)$ with $\lim_{R \to \infty} (\Lambda R)^3 \eps_*(R) = 0$ such that along every joint limit $(\eps, R) \to (0, \infty)$ obeying $0 < \eps \le \eps_*(R)$:
\begin{enumerate}[label=(\roman*)]
\item For every fixed integer $k \ge 1$ (and in fact uniformly for all integers $1 \le k \le K(\eps, R)$ along any growing order $K(\eps, R) \le |\log\eps|$ satisfying $K(\eps, R) \sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{L^1} \to 0$), the rescaled factorial marginals~\eqref{eq:factorial-marginal} satisfy
\begin{equation}\label{eq:thm-newton-L1}
\lim_{(\eps, R) \to (0, \infty)} \sup_{0 \le t \le T} \big\| F_k^{\eps, R}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = 0.
\end{equation}
\item For every $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and $\eta > 0$, the empirical observables converge in probability uniformly over deterministic times $t \in [0, T]$:
\begin{equation}\label{eq:thm-newton-emp}
\lim_{(\eps, R) \to (0, \infty)} \sup_{0 \le t \le T} \Prob\!\left( \left| \eps^2 \sum_{i = 1}^N a\big(z_i(t)\big) - \iint_{\R^3 \times \R^3} a(z) f(t, z)\dd z \right| > \eta \right) = 0.
\end{equation}
\end{enumerate}
\end{theorem}

We next specialize Theorem~\ref{thm:noncutoff-newton} and our expanding-ball localization bridge (Proposition~\ref{prop:localization}) to establish unconditional microscopic derivations on arbitrary finite time intervals $[0, T]$ in both global kinetic regimes of the non-cutoff Boltzmann equation. Throughout, fix a smooth radial spatial cutoff $\zeta \in C^\infty_c(\R^3)$ with $0 \le \zeta \le 1$, $\zeta \equiv 1$ on $B_1$, and $\supp\zeta \subset B_2$, and set $\zeta_{\Rball}(x) := \zeta(x/\Rball)$ for $\Rball \ge 1$.

\begin{theorem}[Unconditional global near-Maxwellian and near-vacuum non-cutoff flows]\label{thm:global-kinetic}
Let $p > 2$ and let $\chi$ satisfy Assumption~\ref{ass:cutoff}.
\begin{enumerate}[label=(\alph*)]
\item \emph{Global near-Maxwellian flows on $\R^3$:} Fix $\ell > \frac{3}{2} + 1 - \frac{2}{p}$. Let $\eps_0 = \eps_0(p, \ell) > 0$ be the smallness threshold of Subsection~\ref{subsec:global-maxwellian} (via~\cite[Theorem~1.1]{AMUXY2011Hard} and~\cite[Theorem~1.2]{AMUXY2011Qual}), and let $f_0 = M + M^{1/2} g_0 \ge 0$ satisfy $\|g_0\|_{H^7_\ell(\R^6)} \le \eps_0$. Then~\eqref{eq:noncutoff-intro} admits a global nonnegative classical solution $f = M + M^{1/2} g$ on $[0, \infty) \times \R^3 \times \R^3$ (with $g \in L^\infty([0, \infty); H^7_\ell(\R^6))$ and $f$ unique among nonnegative solutions in the space $\widetilde{\mathcal{E}}^{2s_p}([0, T] \times \R^6)$ of~\cite[Theorem~1.2]{AMUXY2011Qual} on every $[0, T]$). Moreover, for every finite $T > 0$, there exists a sequence $(\Rball_m, R_m, \eps_m) \to (\infty, \infty, 0)$ (with vanishing physical range $\Lambda R_m \eps_m \to 0$) such that starting the Newtonian system~\eqref{eq:newton-intro} from the grand-canonical law~\eqref{eq:gc-law} with initial exclusion $|x_i - x_j| \ge \Lambda R_m \eps_m$, truncated initial probability density $f_{0, m} := M_{\Rball_m}^{-1} \zeta_{\Rball_m} f_0$ ($M_{\Rball_m} := \iint \zeta_{\Rball_m} f_0 \dd x\dd v$), and activity $\mu_m = M_{\Rball_m} \eps_m^{-2}$, one has, for every compact $K \subset \R^3$ and every fixed integer $k \ge 1$,
\begin{equation}\label{eq:thm-global-max}
\lim_{m \to \infty} \sup_{0 \le t \le T} \big\| M_{\Rball_m}^k F_k^{\eps_m, R_m}(t) - f(t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} = 0,
\end{equation}
and for every localized test function $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and $\eta > 0$,
\[
\lim_{m \to \infty} \sup_{0 \le t \le T} \Prob\!\left(\left| \eps_m^2 \sum_{i = 1}^N a\big(z_i(t)\big) - \iint_{\R^3 \times \R^3} a(z) f(t, z)\dd z \right| > \eta\right) = 0.
\]
\item \emph{Global finite-mass near-vacuum flows on $\R^3$:} Fix $d_0 > 0$, set $\delta := \min\big\{\frac{1 - s_p}{4},\, \frac{1}{10},\, \frac{\gamma_p + 2 s_p}{8}\big\}$, let $\eps_0 = \eps_0(d_0, \gamma_p, s_p) > 0$ be the smallness threshold of~\cite[Theorem~1.1]{Chaturvedi2021}, and let $f_{\mathrm{in}} \ge 0$ be a nonzero initial density obeying $\sum_{|\alpha|+|\beta| \le 10} \|(1 + |x - v|^2)\partial_x^\alpha \partial_v^\beta(e^{2 d_0 (1 + |v|^2)} f_{\mathrm{in}})\|_{L^2_{x,v}} \le \eps_0$, with total mass $M_0 := \iint f_{\mathrm{in}}\dd x\dd v > 0$. Then~\eqref{eq:noncutoff-intro} admits a global nonnegative classical solution $f$ on $[0, \infty) \times \R^3 \times \R^3$ whose exponentially weighted unknown $h(t, x, v) := e^{d_0(1 + (1 + t)^{-\delta})(1 + |v|^2)} f(t, x, v)$ belongs to $E_T \cap C^0([0, T); Y_{x, v})$ and is unique in $E_T^4 \cap C^0([0, T); Y_{x, v}^4)$ of~\cite[Theorem~1.1]{Chaturvedi2021} for every $T > 0$. Moreover, for every finite $T > 0$, letting $\tilde R_1 \ge 1$ be the cutoff threshold of Theorem~\ref{thm:noncutoff-newton} applied to the unit-mass rescaled solution $\hat f(s, y, v) := M_0^{1/2} f(M_0^{1/2} s, M_0^{1/2} y, v)$ on $[0, M_0^{-1/2} T]$, there exists a strictly positive threshold function $R \mapsto \tilde\eps_*(R)$ on $[\tilde R_1, \infty)$ with $\lim_{R \to \infty} (\Lambda R)^3 \tilde\eps_*(R) = 0$ such that starting the Newtonian system~\eqref{eq:newton-intro} from the grand-canonical law~\eqref{eq:gc-law} with initial exclusion $|x_i - x_j| \ge \Lambda R \eps$, initial probability density $M_0^{-1} f_{\mathrm{in}}$, and activity $\mu = M_0 \eps^{-2}$, along every $(\eps, R) \to (0, \infty)$ with $0 < \eps \le \tilde\eps_*(R)$ one has, for every fixed $k \ge 1$,
\begin{equation}\label{eq:thm-global-vac}
\lim_{(\eps, R) \to (0, \infty)} \sup_{0 \le t \le T} \big\| M_0^k F_k^{\eps, R}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = 0,
\end{equation}
and for every $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and $\eta > 0$,
\[
\lim_{(\eps, R) \to (0, \infty)} \sup_{0 \le t \le T} \Prob\!\left(\left| \eps^2 \sum_{i = 1}^N a\big(z_i(t)\big) - \iint_{\R^3 \times \R^3} a(z) f(t, z)\dd z \right| > \eta\right) = 0.
\]
\end{enumerate}
\end{theorem}

Finally, combining Theorem~\ref{thm:cutoff-stability}, expanding-ball localization, and our uniform-in-$\Kn$ regularity and nonnegativity closure for~\cite{JXZ2018}, we derive unconditionally the incompressible Navier--Stokes--Fourier system with the exact inverse-power non-cutoff transport coefficients from Newton's laws on arbitrary finite time intervals. Recall the linearized non-cutoff Boltzmann operator $L_p g := -M^{-1/2}\big(\Qnc(M, M^{1/2} g) + \Qnc(M^{1/2} g, M)\big)$, with null space $\ker L_p = \operatorname{span}\{\sqrt{M}, v_i \sqrt{M}, |v|^2\sqrt{M}\}$, Burnett tensor $A_{ij}(v) := v_i v_j - \frac{|v|^2}{3}\delta_{ij}$, Burnett vector $B_i(v) := v_i\big(\frac{|v|^2}{2} - \frac{5}{2}\big)$, unique inverse profiles $\hat A_{ij}\sqrt{M}, \hat B_i\sqrt{M} \in (\ker L_p)^\perp \subset L^2(\R^3_v)$ solving $L_p(\hat A_{ij}\sqrt{M}) = A_{ij}\sqrt{M}$ and $L_p(\hat B_i\sqrt{M}) = B_i\sqrt{M}$, and exact inverse-power viscosity and thermal conductivity
\begin{equation}\label{eq:intro-nu-kappa}
\nu_p := \frac{1}{10} \sum_{i, j = 1}^3 \int_{\R^3} A_{ij}(v)\,\hat A_{ij}(v)\, M(v)\dd v > 0, \qquad
\kappa_p := \frac{2}{15} \sum_{i = 1}^3 \int_{\R^3} B_i(v)\,\hat B_i(v)\, M(v)\dd v > 0.
\end{equation}

\begin{theorem}[Incompressible Navier--Stokes--Fourier limit from Newton's laws for all $p > 2$]\label{thm:nsf-newton}
Let $p > 2$ and let $\chi$ satisfy Assumption~\ref{ass:cutoff}. There exists $\delta_1 = \delta_1(p) > 0$ such that for any smooth initial fluid data $(\rho_0, u_0, \theta_0) \in H^8(\R^3; \R \times \R^3 \times \R)$ obeying $\|(\rho_0, u_0, \theta_0)\|_{H^8(\R^3)} \le \delta_1$, the incompressible Navier--Stokes--Fourier system
\begin{equation}\label{eq:nsf-intro}
\begin{cases}
\partial_t u + u \cdot \nabla_x u + \nabla_x \pi = \nu_p \Delta_x u, & \divx u = 0, \\
\partial_t \theta + u \cdot \nabla_x \theta = \kappa_p \Delta_x \theta, & \rho + \theta = 0,
\end{cases}
\qquad
\big(u, \theta\big)\big|_{t = 0} = \left(\Leray u_0,\; \frac{3}{5}\theta_0 - \frac{2}{5}\rho_0\right),
\end{equation}
with exact inverse-power transport coefficients~\eqref{eq:intro-nu-kappa} (where $\Leray$ denotes the Leray projection onto divergence-free vector fields), admits a unique global classical solution $(u, \theta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$. Moreover, for every finite $T > 0$, there exists a diagonal sequence of positive parameters $(\Kn_m, \Rball_m, R_m, \eps_m) \to (0, \infty, \infty, 0)$ (with Knudsen number $\Kn_m > 0$) (with vanishing physical range $\Lambda R_m \eps_m \to 0$) such that starting the Newtonian particle system~\eqref{eq:newton-intro} from the grand-canonical law~\eqref{eq:gc-law} with compactly localized initial probability density obtained from a strictly positive local Maxwellian,
\[
f_{0, m}(x, v) := M_m^{-1} \zeta_{\Rball_m}(x)\, M\big[1 + \Kn_m \rho_0(x),\; \Kn_m u_0(x),\; 1 + \Kn_m \theta_0(x)\big](v),
\]
where $M_m := \iint_{\R^3\times\R^3} \zeta_{\Rball_m}(x)\, M[1 + \Kn_m \rho_0(x),\, \Kn_m u_0(x),\, 1 + \Kn_m \theta_0(x)](v)\dd x\dd v > 0$, with physical range $\Lambda R_m \eps_m$ and activity $\mu_m = \frac{M_m}{\Kn_m \eps_m^2}$ (evaluated at kinetic time $t_{\mathrm{kin}} = \Kn_m^{-1} t$, with density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(\Kn_m^{-1} t)$), the following hold:
\begin{enumerate}[label=(\roman*)]
\item \emph{Local equilibrium and chaos on compact sets:} For every compact $K \subset \R^3$ and every fixed integer $k \ge 1$,
\begin{equation}\label{eq:thm-nsf-chaos}
\lim_{m \to \infty} \sup_{0 \le t \le T} \big\| F_k^{(m)}(t) - M^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} = 0.
\end{equation}
\item \emph{Macroscopic incompressible Navier--Stokes--Fourier convergence:} Define the centered rescaled macroscopic fluctuation field of the one-particle marginal by $G_1^{(m)}(t, x, v) := \Kn_m^{-1}\big(F_1^{(m)}(t, x, v) - M(v)\big)$, and set its velocity and temperature moments
\[
u^{(m)}(t, x) := \int_{\R^3} v\, G_1^{(m)}(t, x, v)\dd v, \qquad
\theta^{(m)}(t, x) := \int_{\R^3} \left(\frac{|v|^2}{5} - 1\right) G_1^{(m)}(t, x, v)\dd v.
\]
Then for every test vector field $\varphi \in C^\infty_c(\R^3; \R^3)$ with $\divx \varphi = 0$ and every scalar test $\psi \in C^\infty_c(\R^3; \R)$,
\begin{equation}\label{eq:thm-nsf-moments}
\lim_{m \to \infty} \sup_{0 \le t \le T} \left( \left| \int_{\R^3} \varphi(x) \cdot \big(u^{(m)}(t, x) - u(t, x)\big)\dd x \right| + \left| \int_{\R^3} \psi(x)\big(\theta^{(m)}(t, x) - \theta(t, x)\big)\dd x \right| \right) = 0,
\end{equation}
and for the centered rescaled empirical fluid observables
\[
\mathcal{O}_m(t, a) := \Kn_m^{-1}\!\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(z_i(\Kn_m^{-1} t)\big) - \iint_{\R^3\times\R^3} a(x, v) M(v)\dd x\dd v\right),
\]
with $a_u(x, v) := \varphi(x)\cdot v$ and $a_\theta(x, v) := \psi(x)\big(\frac{|v|^2}{5} - 1\big)$, one has for every $\eta > 0$,
\[
\lim_{m \to \infty} \sup_{0 \le t \le T} \left(\Prob\!\left(\left|\mathcal{O}_m(t, a_u) - \int_{\R^3} \varphi \cdot u(t)\dd x\right| > \eta\right) + \Prob\!\left(\left|\mathcal{O}_m(t, a_\theta) - \int_{\R^3} \psi\,\theta(t)\dd x\right| > \eta\right)\right) = 0.
\]
\end{enumerate}
\end{theorem}

\begin{remark}[Scope, non-monotone cutoffs, and open directions]\label{rem:scope}
For repulsive inverse-power potentials $\phi_\infty(\xi) = \xi^{-p}$, the grazing asymptotic $b_p(\cos\theta)\sin\theta \asymp \theta^{-1 - 2/p}$ as $\theta \downarrow 0$ implies that the first absolute angular moment $\int_0^{\pi/2} \theta\, b_p(\cos\theta)\sin\theta\dd\theta$ converges if and only if $\int_0^a \theta^{-2/p}\dd\theta < \infty$ ($a \in (0, \frac{\pi}{2}]$), i.e.\ if and only if $p > 2$ (corresponding to $s_p = 1/p \in (0, \frac{1}{2})$), whereas it diverges logarithmically at $p = 2$. This obstructs our first-order ($C^1_v$) absolute cutoff-removal bounds $O(R^{2 - p})$, while the second angular moment $\int_0^{\pi/2} \theta^2 b_p(\cos\theta)\sin\theta\dd\theta$ converges if and only if $\int_0^a \theta^{1 - 2/p}\dd\theta < \infty$, so it remains finite for every $p > 1$ and diverges logarithmically at the Coulomb endpoint $p = 1$ ($s_1 = 1$, cf.~\cite{LeBihan2026}). Extending the present nonlinear cutoff-removal analysis to the strong-singularity regime $1 < p \le 2$ (where $s_p \in [\frac{1}{2}, 1)$ and second-order velocity cancellation is required) is an open analytical direction. Our proof of Theorem~\ref{thm:cutoff-stability} uses the monotone plateau and compact-support structure of Assumption~\ref{ass:cutoff}(i) and extends directly without Assumption~\ref{ass:cutoff}(ii)--(iii), while Assumption~\ref{ass:cutoff}(ii)--(iii) ensures direct compatibility with~\cite{DJW2026} (avoiding any external dependence on non-monotone short-range frameworks). Deriving~\eqref{eq:noncutoff-intro} from \emph{untruncated} infinite-range Newtonian $N$-body dynamics (taking $R = \infty$ prior to $\eps \downarrow 0$), as well as extending Theorem~\ref{thm:nsf-newton} to non-cutoff compressible Euler flows once Gaussian-weighted Euler--Boltzmann solutions become available, remain compelling open problems.
\end{remark}

\subsection{Organization of the paper}\label{subsec:org}

Section~\ref{sec:scattering} establishes the exact product structure of the inverse-power collision kernel and the hemisphere-folded bilinear operator $\Qncsym$ (Proposition~\ref{prop:product-kernel}), verifies the universal $[0, 4]$ cutoff $\chi_0$ against~\cite[Assumptions~1.5--1.7]{DJW2026} (Lemma~\ref{lem:universal-cutoff}), and constructs the global outgoing diffeomorphism and exact Jacobian cancellation for $\phi_R$. Section~\ref{sec:cutoff-stability} proves the $R$-uniform weighted stability estimates for $Q_R(h, g)$ and $Q_R(f, h)$, the quantitative $O(R^{2-p})$ consistency error under $C^1_v$, and the perturbed Gr\"onwall comparison without attainment (Theorem~\ref{thm:gronwall-perturbed}). Section~\ref{sec:newton-derivation} establishes fixed-$R$ classical continuation, proves Theorems~\ref{thm:cutoff-stability}, \ref{thm:noncutoff-newton}, and~\ref{thm:global-kinetic}(b) via exact $\Lambda R$-rescaling to~\cite{DJW2026}. Section~\ref{sec:localization} builds the expanding-ball localization bridge and proves Theorem~\ref{thm:global-kinetic}(a). Section~\ref{sec:nsf} proves the uniform-in-$\Kn$ global $H^7_3(\R^6)$ regularity and nonnegativity closure for~\cite{JXZ2018}, verifies the exact transport coefficients~\eqref{eq:intro-nu-kappa}, and completes the proof of Theorem~\ref{thm:nsf-newton}.

\section*{Idea of the proof}

The central obstacle in deriving the nonlinear non-cutoff Boltzmann equation~\eqref{eq:noncutoff-intro} from deterministic Newtonian particle dynamics is that Deng, Jiang, and Wu's regular-lifespan Boltzmann--Grad limit~\cite{DJW2026} requires a fixed compactly supported repulsive potential, whereas every inverse-power interaction $\phi_\infty(\xi) = \xi^{-p}$ ($p > 2$) has infinite range and a non-integrable grazing singularity $b_p(\cos\theta)\sin\theta \sim c_p'\,\theta^{-1 - 2/p}$ as $\theta \downarrow 0$. Our proof bridges these two regimes in three steps.

\paragraph{1. Outgoing Grazing Cancellation and $R$-uniform $C^1_v$ stability (Sections~\ref{sec:scattering}--\ref{sec:cutoff-stability}).}
Writing $h := g_R - f$ for the difference between the range-$R$ truncated Boltzmann solution $g_R$ and the non-cutoff solution $f$ gives $(\partial_t + v \cdot \nabla_x) h = Q_R(h, g_R) + Q_R(f, h) + (Q_R(f, f) - \Qnc(f, f))$. To control $Q_R(h, g_R)$ and $Q_R(f, h)$ uniformly as $R \to \infty$ under only $C^1_v$ regularity (avoiding $C^2_v$ derivatives), we introduce \emph{Outgoing Grazing Cancellation} (Lemmas~\ref{lem:outgoing-diffeo}--\ref{lem:energy-transfer} and Propositions~\ref{prop:Qhg}--\ref{prop:Qfh}). On the grazing region $\Gin(v)$, passing to the global outgoing scattering diffeomorphism $\Phi_v : \Gin(v) \to \Gout(v)$ transforms the collision measure by Jacobian $\mathcal{J}_R(r, \impb)^{-1} = c_R^3(c_R - 2\eta \partial_\eta c_R)$. Expanding in the grazing half-angle $x = \theta_R / 2 \ll 1$ gives $\cos^4 x + 2x\cos^3 x \sin x - 1 = O(x^4)$, cancelling the $O((\eta K_R)^2)$ Jacobian defect identically down to $|\mathcal{J}_R - 1| \le C(\eta K_R)^3$. Simultaneously, the exact outgoing energy-transfer identity $|v|^2 - |v'_R|^2 = -2\rho\tan(\theta_R/2)(v'_{*, R} \cdot \tilde\omega) - \rho^2\tan^2(\theta_R/2)$ is independent of $|v|$ and has vanishing first azimuthal moment, so averaging over $\tilde\omega \in \Sphere^1_{\hat u}$ via the modified Bessel function $I_0$ pushes the Gaussian weight excess to second order $O(\rho^2\tan^2(\theta_R/2)|v'_{*, R}|^2)$. Combined with the $C^1_v$ mean-value bound for $Q_R(f, h)$ and an $O(R^{2 - p})$ consistency bound (Proposition~\ref{prop:consistency}), every grazing integral converges uniformly in $R$ for all $p > 2$, leaving only a velocity growth $\vbr{v}^{1 - 2/p}$. Since $1 - 2/p < 1 < 2$, a linearly decreasing Gaussian weight $\gamma(t) = 2\beta + \frac{\delta_0}{2} - \kappa_0 t$ absorbs this growth via Young's inequality in a perturbed Gr\"onwall comparison without attainment (Theorem~\ref{thm:gronwall-perturbed}), establishing Theorem~\ref{thm:cutoff-stability}.

\paragraph{2. Universal $[0, 4]$ plateau cutoff and $\Lambda R$-rescaling to Newton's laws (Section~\ref{sec:newton-derivation}).}
Lemma~\ref{lem:universal-cutoff} constructs the explicit $C^2$ polynomial plateau cutoff $\chi_0(t) = (1 - s)^4(1 + 4s + 10s^2)$ on $[1, 4]$ (with $s = (t - 1)/3$) whose $4R$-rescaled potential satisfies all three monotonicity and boundary hypotheses~\cite[Assumptions~1.5--1.7]{DJW2026} simultaneously for every $p > 2$. Exact $4R$-rescaling of space and time preserves the unmodified Boltzmann--Grad activity $\mu = \eps^{-2}$ and acts as an $L^1$ isometry on factorial marginals, yielding Theorem~\ref{thm:noncutoff-newton} and, after mass rescaling of Chaturvedi's solutions~\cite{Chaturvedi2021}, Theorem~\ref{thm:global-kinetic}(b).

\paragraph{3. Expanding-ball localization and uniform-in-$\Kn$ hydrodynamic closure (Sections~\ref{sec:localization}--\ref{sec:nsf}).}
Because near-Maxwellian solutions carry infinite total mass on $\R^3 \times \R^3$, Proposition~\ref{prop:localization} localizes them smoothly onto expanding balls $B_{2\Rball}$ whose cutoff residual vanishes uniformly as $\Rball \to \infty$, while an $H^7_\ell \to C^1_{t,x,v}$ regularity bridge (Lemma~\ref{lem:H7-to-loc}) connects~\cite{AMUXY2011Hard, AMUXY2011Qual} to Theorem~\ref{thm:global-kinetic}(a). For the incompressible Navier--Stokes--Fourier limit (Theorem~\ref{thm:nsf-newton}), combining the local nonnegative $H^7_\ell(\R^6)$ construction of Lemma~\ref{lem:local-H7-nonneg} (via~\cite[Proposition~5.1]{AMUXY2011Qual}) with Section~\ref{sec:nsf}'s uniform-in-$\Kn$ global $H^7_3(\R^6)$ energy closure (building on~\cite{AMUXY2012Soft, AMUXY2011Hard, JXZ2018}), strictly positive local-Maxwellian initial data, and coincidence with~\cite{JXZ2018} yields the exact inverse-power viscosity $\nu_p > 0$ and thermal conductivity $\kappa_p > 0$.

\section{Two-body scattering, the universal monotone cutoff, and the outgoing diffeomorphism}\label{sec:scattering}

Throughout Sections~\ref{sec:scattering} and~\ref{sec:cutoff-stability} we fix an inverse-power exponent $p > 2$, a cutoff support factor $\Lambda \ge 2$, and a radial cutoff function $\chi \in C^2([0, \infty))$ satisfying Assumption~\ref{ass:cutoff}:
\begin{equation}\label{eq:cutoff-class}
0 \le \chi \le 1, \quad \chi' \le 0 \text{ on } [0, \infty), \qquad \chi(t) = 1 \text{ for } 0 \le t \le 1, \qquad \chi(t) = 0 \text{ for } t \ge \Lambda.
\end{equation}
Since $\chi \in C^2([0, \infty))$ vanishes on $[\Lambda, \infty)$, we have $\chi(\Lambda) = \chi'(\Lambda) = \chi''(\Lambda) = 0$. Define the unscreened inverse-power potential and its range-$R$ truncation ($R \ge 1$) by
\begin{equation}\label{eq:phi-inf-R}
\phi_\infty(\xi) := \xi^{-p}, \qquad \phi_R(\xi) := \xi^{-p} \chi(\xi / R) \qquad (\xi > 0),
\end{equation}
with $\phi_R(\xi) = 0$ for $\xi \ge \Lambda R$ and $\phi_\infty(0) = \phi_R(0) = +\infty$. Both potentials are nonnegative, nonincreasing ($\phi'_R(\xi) = -p\xi^{-p-1}\chi(\xi/R) + R^{-1}\xi^{-p}\chi'(\xi/R) \le 0$), and belong to $C^2((0, \infty))$.

In relative coordinates $q = x_1 - x_2$, $z = v - v_*$, $r = |z| > 0$, $\hat z = z/r$, the microscopic pair dynamics $\dot x_1 = v_1$, $\dot v_1 = -\nabla \Phi(x_1 - x_2)$, $\dot x_2 = v_2$, $\dot v_2 = \nabla \Phi(x_1 - x_2)$ for $\Phi(q) = \phi(|q|)$ reduces to $q'' = -2\nabla \Phi(q)$ with conserved relative energy $\frac{1}{4}|q'|^2 + \phi(|q|) = \frac{1}{4} r^2$ and angular momentum $|q \times q'| = r\impb$, where $b \in z^\perp$, $\impb = |b| > 0$, and $\omega = b/\impb \in \Sphere^1_{\hat z}$ denote the impact vector, impact parameter, and incoming azimuthal unit vector. Setting the dimensionless energy parameter
\begin{equation}\label{eq:eta-def}
\eta := \frac{4}{r^2} > 0,
\end{equation}
the radial separation $\xi = |q|$ obeys $\dot\xi^2 / r^2 = 1 - \impb^2/\xi^2 - \eta\phi(\xi)$. Since $\phi \ge 0$, $\phi' \le 0$, $\phi(0^+) = +\infty$, and $\lim_{\xi\to\infty}\phi(\xi) = 0$, the function $\xi \mapsto 1 - \impb^2/\xi^2 - \eta\phi(\xi)$ is strictly increasing on $(0, \infty)$ from $-\infty$ to $1$, so there is a unique turning radius $\xi_{\min} = \xi_{\min,\phi}(\impb, \eta) \ge \impb$ solving $1 - \impb^2/\xi_{\min}^2 - \eta\phi(\xi_{\min}) = 0$, with strict inequality $\xi_{\min} > \impb$ whenever $\phi(\impb) > 0$ and equality $\xi_{\min} = \impb$ for an inactive encounter (such as $\impb \ge \Lambda R$ when $\phi = \phi_R$, where $\phi(\xi) = 0$ for all $\xi \ge \impb$ and $\theta_\phi = 0$). The outgoing relative velocity is
\begin{equation}\label{eq:zprime}
z'_\phi = v'_\phi - v'_{*, \phi} = (\cos\theta_\phi)\, z + (\sin\theta_\phi)\, r\omega, \qquad |z'_\phi| = r,
\end{equation}
with deflection angle
\begin{equation}\label{eq:theta-integral}
\theta_\phi(\impb, \eta) = \pi - 2 \int_{\xi_{\min}}^\infty \frac{\impb \dd\xi}{\xi^2 \sqrt{1 - \frac{\impb^2}{\xi^2} - \eta\phi(\xi)}},
\end{equation}
and outgoing velocities $v'_\phi = \frac{v + v_*}{2} + \frac{1}{2} z'_\phi$, $v'_{*, \phi} = \frac{v + v_*}{2} - \frac{1}{2} z'_\phi$. We write $\theta_R := \theta_{\phi_R}$, $\theta_\infty := \theta_{\phi_\infty}$, $(v'_R, v'_{*, R}) := (v'_{\phi_R}, v'_{*, \phi_R})$, and $(v'_\infty, v'_{*, \infty}) := (v'_{\phi_\infty}, v'_{*, \phi_\infty})$. Since $\phi_R(\xi) = 0$ for $\xi \ge \Lambda R$, we have $\theta_R(\impb, \eta) = 0$ whenever $\impb \ge \Lambda R$, so the truncated and non-cutoff collision operators in impact-parameter form are
\begin{align}
Q_R(p_1, p_2)(v) &:= \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < \Lambda R}} |v - v_*| \big( p_1(v'_R) p_2(v'_{*, R}) - p_1(v) p_2(v_*) \big) \dd^2 b \dd v_*, \label{eq:QR-def} \\
\Qnc(p_1, p_2)(v) &:= \int_{\R^3} \int_{(v - v_*)^\perp} |v - v_*| \big( p_1(v'_\infty) p_2(v'_{*, \infty}) - p_1(v) p_2(v_*) \big) \dd^2 b \dd v_*. \label{eq:Qnc-def}
\end{align}
(Absolute convergence of the combined gain-minus-loss integral \eqref{eq:Qnc-def} for $p > 2$ and Gaussian-weighted $C^1_v$ functions is established in Lemma~\ref{lem:Qnc-bilinear}.)

\subsection{The \texorpdfstring{$w$}{w}-representation and exact inverse-power product cross-section}

For any radial potential $\phi \in C^2((0, \infty))$ satisfying $\phi \ge 0$, $\phi' \le 0$, $\phi(0^+) = +\infty$, and $\lim_{\xi\to\infty}\phi(\xi) = 0$, fix $\impb > 0$ and $\eta > 0$ and define
\begin{equation}\label{eq:w-var-def}
w_\phi(\xi) := \frac{\impb}{\xi \sqrt{1 - \eta\phi(\xi)}}, \qquad \xi \in [\xi_{\min}, \infty).
\end{equation}
On $[\xi_{\min}, \infty)$ we have $1 - \eta\phi(\xi) \ge 1 - \eta\phi(\xi_{\min}) = \impb^2/\xi_{\min}^2 > 0$, and differentiation gives
\begin{equation}\label{eq:dw-dxi}
\frac{\dd w_\phi}{\dd\xi} = -\frac{\impb}{\xi^2 \sqrt{1 - \eta\phi(\xi)}} \cdot \frac{1 - \eta\phi(\xi) - \frac{1}{2}\xi\eta\phi'(\xi)}{1 - \eta\phi(\xi)} < 0.
\end{equation}
Thus $w_\phi$ maps $[\xi_{\min}, \infty)$ strictly decreasingly onto $(0, 1]$, with inverse $\xi_\phi = \xi_\phi(w; \impb, \eta) \ge \impb / w$ uniquely solving $\xi_\phi^2(1 - \eta\phi(\xi_\phi)) = \impb^2 / w^2$. Because $1 - \frac{\impb^2}{\xi^2} - \eta\phi(\xi) = (1 - \eta\phi(\xi))(1 - w^2)$ and $\int_0^1 \frac{\dd w}{\sqrt{1 - w^2}} = \frac{\pi}{2}$, changing variables $\xi \mapsto w$ in \eqref{eq:theta-integral} yields the exact representation
\begin{equation}\label{eq:theta-w-general}
\theta_\phi(\impb, \eta) = \int_0^1 \frac{-\xi_\phi \eta \phi'(\xi_\phi)}{1 - \eta\phi(\xi_\phi) - \frac{1}{2}\xi_\phi\eta\phi'(\xi_\phi)} \frac{\dd w}{\sqrt{1 - w^2}} \in [0, \pi).
\end{equation}

\begin{proposition}[Exact inverse-power product cross-section]\label{prop:product-kernel}
Let $p > 2$ and $\phi_\infty(\xi) = \xi^{-p}$.
\begin{enumerate}[label=(\arabic*)]
\item For every $\impb > 0$ and $\eta = 4/r^2 > 0$, the deflection angle depends solely on the dimensionless variable $\zeta := \eta \impb^{-p} = 4/(r^2 \impb^p)$:
\begin{equation}\label{eq:theta-inf-scale}
\theta_\infty(\impb, \eta) = \Theta_p(\zeta) := \int_0^1 \frac{p y(w, \zeta)}{1 + (\frac{p}{2} - 1) y(w, \zeta)} \frac{\dd w}{\sqrt{1 - w^2}},
\end{equation}
where $y(w, \zeta) := \zeta \tilde\xi(w, \zeta)^{-p} \in (0, 1)$ and $\tilde\xi(w, \zeta) > w^{-1}$ is the unique positive root of $\tilde\xi^2(1 - \zeta \tilde\xi^{-p}) = w^{-2}$.
\item The map $\Theta_p : (0, \infty) \to (0, \pi)$ is a strictly increasing $C^\infty$ diffeomorphism with $\Theta_p'(\zeta) > 0$ for all $\zeta > 0$, $\lim_{\zeta\downarrow 0} \Theta_p(\zeta) = 0$, and $\lim_{\zeta\to\infty}\Theta_p(\zeta) = \pi$. Setting
\begin{equation}\label{eq:cp-chead-defs}
c_p := p \int_0^1 \frac{w^p}{\sqrt{1 - w^2}} \dd w = \frac{\sqrt{\pi}\,\Gamma\big(\frac{p + 1}{2}\big)}{\Gamma\big(\frac{p}{2}\big)}, \qquad
C_{\mathrm{head}}'(p) := \int_1^\infty \frac{p t^{-p - 2}}{\big(1 + (\frac{p}{2} - 1) t^{-p}\big)^2 \sqrt{1 - t^{-p}}} \dd t \in (0, \infty),
\end{equation}
one has the exact endpoint asymptotics
\begin{align}
\Theta_p(\zeta) &= c_p \zeta + O(\zeta^2), & \Theta_p'(\zeta) &= c_p + O(\zeta) & (\zeta &\downarrow 0), \label{eq:Theta-small} \\
\pi - \Theta_p(\zeta) &= p C_{\mathrm{head}}'(p) \zeta^{-1/p} \big(1 + o(1)\big), & \Theta_p'(\zeta) &= C_{\mathrm{head}}'(p) \zeta^{-1 - \frac{1}{p}} \big(1 + o(1)\big) & (\zeta &\to \infty). \label{eq:Theta-large}
\end{align}
\item Changing variables from $b \in (v - v_*)^\perp$ to $\sigma = z'_\infty / |v - v_*| \in \Sphere^2 \setminus \{\pm \hat z\}$ ($\cos\theta = \hat z \cdot \sigma$, $\theta \in (0, \pi)$) converts \eqref{eq:Qnc-def} identically into the spherical-angle non-cutoff Boltzmann operator
\begin{equation}\label{eq:Qnc-spherical}
\Qnc(p_1, p_2)(v) = \int_{\R^3} \int_{\Sphere^2} B_p(|v - v_*|, \cos\theta) \big(p_1(v') p_2(v'_*) - p_1(v) p_2(v_*)\big) \dd\sigma \dd v_*
\end{equation}
with the \emph{exact product cross-section}
\begin{equation}\label{eq:Bp-exact}
B_p(r, \cos\theta) = r^{\gamma_p} b_p(\cos\theta), \qquad
b_p(\cos\theta) := \frac{4^{2/p}}{p\sin\theta} \big(\Theta_p^{-1}(\theta)\big)^{-1 - \frac{2}{p}} \frac{1}{\Theta_p'(\Theta_p^{-1}(\theta))} > 0,
\end{equation}
where $\gamma_p := \frac{p - 4}{p} = 1 - \frac{4}{p} \in (-1, 1)$, $s_p := \frac{1}{p} \in (0, \frac{1}{2})$, and $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1)$. Moreover, $b_p(\cos\theta)$ is $C^\infty$ on $\theta \in (0, \pi)$ and satisfies
\begin{equation}\label{eq:bp-asymptotics}
b_p(\cos\theta)\sin\theta = \frac{(4 c_p)^{2/p}}{p} \theta^{-1 - \frac{2}{p}} \big(1 + O(\theta)\big) \quad (\theta \downarrow 0), \qquad
\lim_{\theta \uparrow \pi} b_p(\cos\theta) = \frac{4^{2/p}}{\big(p C_{\mathrm{head}}'(p)\big)^2} \in (0, \infty).
\end{equation}
In particular, defining the hemisphere-folded (symmetrized) angular kernel $b_p^{\mathrm{sym}}(\cos\theta) := \big(b_p(\cos\theta) + b_p(-\cos\theta)\big)\mathbf{1}_{\cos\theta \ge 0}$ and product cross-section $\widetilde{B}_p(r, \cos\theta) := r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)$, we have $c_1 \theta^{-1 - 2 s_p} \le b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \le c_2 \theta^{-1 - 2 s_p}$ on $(0, \pi/2]$ for constants $0 < c_1 \le c_2 < \infty$ depending only on $p$. Introducing the hemisphere-folded star-first bilinear collision operator
\begin{equation}\label{eq:Qncsym-def}
\Qncsym(f, g)(v) := \int_{\R^3} \int_{\Sphere^2} \widetilde{B}_p(|v - v_*|, \cos\theta)\big(f(v'_*) g(v') - f(v_*) g(v)\big)\dd\sigma \dd v_*,
\end{equation}
one has:
\begin{enumerate}[label=(\roman*)]
\item $\Qncsym(f, f) = \Qnc(f, f)$ identically on equal inputs, and by polarization $\Qncsym(f, g) + \Qncsym(g, f) = \Qnc(f, g) + \Qnc(g, f)$ on symmetric bilinear sums;
\item on ordered unequal inputs $f \neq g$, $\Qncsym(f, g)$ and $\Qnc(f, g)$ (as well as $\Qnc(g, f)$) need not agree;
\item consequently, Sections~\ref{sec:scattering}--\ref{sec:newton-derivation} work with the full impact-parameter operators $Q_R$ and $\Qnc$, whereas Sections~\ref{sec:localization}--\ref{sec:nsf} adopt the folded star-first operator $\Qncsym$ to match~\cite{AMUXY2012Soft,AMUXY2011Hard,AMUXY2011Qual,JXZ2018} verbatim, leaving the nonlinear Boltzmann equation $\Qnc(F, F) = \Qncsym(F, F)$ and the total linearized collision operator $L_p$ identically unchanged.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Substituting $\tilde\xi := \xi_\infty / \impb$ into $\xi_\infty^2(1 - \eta \xi_\infty^{-p}) = \impb^2 / w^2$ gives $\tilde\xi^2(1 - \zeta\tilde\xi^{-p}) = w^{-2}$ with $\zeta = \eta \impb^{-p}$. Since $-\xi_\infty\eta\phi'_\infty(\xi_\infty) = p y$ and $1 - \eta\phi_\infty(\xi_\infty) - \frac{1}{2}\xi_\infty\eta\phi'_\infty(\xi_\infty) = 1 + (\frac{p}{2} - 1)y$, \eqref{eq:theta-w-general} becomes \eqref{eq:theta-inf-scale}.

(2) For $w \in (0, 1)$ and $\zeta > 0$, set $F(\tilde\xi, \zeta) := \tilde\xi^2(1 - \zeta\tilde\xi^{-p}) - w^{-2}$. Because $p > 2$ and $y = \zeta\tilde\xi^{-p} \in (0, 1)$, we have $\partial_{\tilde\xi} F = 2\tilde\xi\big(1 + (\frac{p}{2} - 1)y\big) \ge 2\tilde\xi > 0$, so $\tilde\xi(w, \zeta)$ and $y(w, \zeta)$ are $C^\infty$ in $\zeta > 0$. Differentiating $\tilde\xi^2(1 - y) = w^{-2}$ in $\zeta$ gives $\frac{\partial_\zeta\tilde\xi}{\tilde\xi} = \frac{\partial_\zeta y}{2(1 - y)}$, and inserting this into $\partial_\zeta y = \frac{y}{\zeta} - p y \frac{\partial_\zeta\tilde\xi}{\tilde\xi}$ yields
\[
\partial_\zeta y = \frac{y(1 - y)}{\zeta\big(1 + (\frac{p}{2} - 1)y\big)} > 0.
\]
Since $\frac{\dd}{\dd y}\!\left(\frac{p y}{1 + (\frac{p}{2} - 1)y}\right) = \frac{p}{\big(1 + (\frac{p}{2} - 1)y\big)^2} > 0$, the integrand derivative $\frac{p y(1 - y)}{\zeta(1 + (\frac{p}{2}-1)y)^3}$ is uniformly bounded on $w \in (0, 1)$ by $p/\zeta$ (and every higher $\zeta$-derivative is similarly bounded by $C_m(p)\zeta^{-m}$). Differentiating \eqref{eq:theta-inf-scale} under the integral sign gives $\Theta_p \in C^\infty((0, \infty))$ and
\begin{equation}\label{eq:Theta-deriv}
\Theta_p'(\zeta) = \int_0^1 \frac{p y(1 - y)}{\zeta \big(1 + (\frac{p}{2} - 1) y\big)^3} \frac{\dd w}{\sqrt{1 - w^2}} > 0 \qquad \forall \zeta > 0.
\end{equation}

For $\zeta \downarrow 0$, $\tilde\xi > w^{-1}$ implies $y = \zeta\tilde\xi^{-p} \le \zeta w^p \le \zeta$, hence $\tilde\xi = w^{-1}(1 - y)^{-1/2} = w^{-1}(1 + O(\zeta))$ and $y = \zeta w^p(1 + O(\zeta))$ uniformly in $w \in (0, 1)$. Substituting into \eqref{eq:theta-inf-scale} and \eqref{eq:Theta-deriv} gives \eqref{eq:Theta-small}, with $c_p = p \int_0^1 w^p (1 - w^2)^{-1/2}\dd w = \frac{p}{2} B(\frac{p+1}{2}, \frac{1}{2}) = \frac{\sqrt{\pi}\,\Gamma(\frac{p+1}{2})}{\Gamma(\frac{p}{2})}$.

For $\zeta \to \infty$, set $\epsilon := \zeta^{-1/p} \downarrow 0$. Since $y = \zeta\tilde\xi^{-p} < 1$, we have $\tilde\xi > \zeta^{1/p}$, so $1 - y = (w\tilde\xi)^{-2} \le w^{-2}\zeta^{-2/p} \to 0$ for every fixed $w \in (0, 1)$. Thus the integrand in \eqref{eq:theta-inf-scale} is bounded by $2$ and increases pointwise to $2$, giving $\lim_{\zeta\to\infty}\Theta_p(\zeta) = 2\int_0^1 \frac{\dd w}{\sqrt{1 - w^2}} = \pi$. To prove \eqref{eq:Theta-large}, substitute $t := \epsilon \tilde\xi \in [t_{\min}(\epsilon), \infty)$ in \eqref{eq:Theta-deriv}, where $t_{\min}(\epsilon) > 1$ is the unique root of $1 - t^{-p} - \epsilon^2 t^{-2} = 0$. Then $y = t^{-p}$, $w = \epsilon\, t^{-1}(1 - t^{-p})^{-1/2}$, $\frac{\dd w}{\dd t} = -\epsilon t^{-2}(1 - t^{-p})^{-3/2}\big(1 + (\frac{p}{2} - 1)t^{-p}\big)$, and $1 - w^2 = (1 - t^{-p} - \epsilon^2 t^{-2})/(1 - t^{-p})$, transforming \eqref{eq:Theta-deriv} into
\[
\zeta^{1 + \frac{1}{p}} \Theta_p'(\zeta) = \int_{t_{\min}(\epsilon)}^\infty \frac{p t^{-p - 2}}{\big(1 + (\frac{p}{2} - 1) t^{-p}\big)^2 \sqrt{1 - t^{-p} - \epsilon^2 t^{-2}}} \dd t.
\]
Rescaling $t = t_{\min}(\epsilon) s$ ($s \in [1, \infty)$) and using $1 - t_{\min}^{-p} = \epsilon^2 t_{\min}^{-2}$ gives
\[
1 - t^{-p} - \epsilon^2 t^{-2} = (1 - s^{-2}) + t_{\min}^{-p}(s^{-2} - s^{-p}) \ge 1 - s^{-2} \qquad (s \ge 1,\; p > 2).
\]
Since $t_{\min}(\epsilon) \downarrow 1$ as $\epsilon \downarrow 0$ and $\frac{p s^{-p-2}}{\sqrt{1 - s^{-2}}} \in L^1(1, \infty)$, dominated convergence gives $\lim_{\zeta\to\infty} \zeta^{1 + 1/p}\Theta_p'(\zeta) = C_{\mathrm{head}}'(p) \in (0, \infty)$. L'H\^opital's rule then gives $\lim_{\zeta\to\infty} \frac{\pi - \Theta_p(\zeta)}{\zeta^{-1/p}} = \lim_{\zeta\to\infty} \frac{\Theta_p'(\zeta)}{\frac{1}{p}\zeta^{-1 - 1/p}} = p C_{\mathrm{head}}'(p)$, proving \eqref{eq:Theta-large}.

(3) Solving $\theta = \Theta_p(4/(r^2 \impb^p))$ gives $\impb = 4^{1/p} r^{-2/p} (\Theta_p^{-1}(\theta))^{-1/p}$, hence
\[
r \impb \left|\frac{\partial \impb}{\partial \theta}\right| = \frac{r}{2} \left|\frac{\partial(\impb^2)}{\partial\theta}\right| = r^{1 - \frac{4}{p}} \cdot \frac{4^{2/p}}{p} \big(\Theta_p^{-1}(\theta)\big)^{-1 - \frac{2}{p}} \frac{1}{\Theta_p'(\Theta_p^{-1}(\theta))}.
\]
Since $\dd^2 b = \impb \dd\impb \dd\varphi$ and $\dd\sigma = \sin\theta \dd\theta \dd\varphi$, this gives \eqref{eq:Qnc-spherical}--\eqref{eq:Bp-exact}. Inserting \eqref{eq:Theta-small} and \eqref{eq:Theta-large} into \eqref{eq:Bp-exact} yields \eqref{eq:bp-asymptotics}. Since $b_p(\cos\theta)$ is continuous and strictly positive on $(0, \pi]$ and $b_p(\cos\theta)\sin\theta \asymp \theta^{-1 - 2/p}$ as $\theta \downarrow 0$, the folded kernel $b_p^{\mathrm{sym}}(\cos\theta)$ obeys the stated two-sided power-law bound on $(0, \pi/2]$. To verify (i)--(iii), split $\Sphere^2$ into $\{\cos\theta > 0\} \sqcup \{\cos\theta < 0\}$ (up to the measure-zero equator $\cos\theta = 0$) and apply the antipodal substitution $\sigma \mapsto -\sigma$ on $\{\cos\theta < 0\}$: this sends $\cos\theta \mapsto -\cos\theta$ and swaps the post-collisional velocities $(v', v'_*) \mapsto (v'_*, v')$ (post-collisional particle exchange, distinct from reversing the collision $(v, v_*) \leftrightarrow (v', v'_*)$). For equal inputs $f(v'_*)f(v') = f(v')f(v'_*)$, this yields $\Qnc(f, f) = \Qncsym(f, f)$ identically, and polarization $\Qncsym(f, g) + \Qncsym(g, f) = \frac{1}{2}\big(\Qncsym(f+g, f+g) - \Qncsym(f-g, f-g)\big)$ gives the symmetric-sum identity in~(i). For general $f \neq g$, the same substitution gives
\[
\Qncsym(f, g)(v) - \Qnc(g, f)(v) = \int_{\R^3}\int_{\{\cos\theta > 0\}} B_p(|v - v_*|, -\cos\theta)\big(f(v'_*)g(v') - f(v')g(v'_*)\big)\dd\sigma\dd v_*,
\]
which does not vanish in general, establishing~(ii), and~(iii) follows immediately from~(i).
\end{proof}

\subsection{The universal \texorpdfstring{$[0, 4]$}{[0, 4]} monotone plateau cutoff}

To invoke the short-range Boltzmann--Grad theorem of Deng, Jiang, and Wu~\cite[Theorem~1.8]{DJW2026} simultaneously for every $p > 2$ while retaining the exact plateau $\phi_R \equiv \phi_\infty$ on $(0, R]$, we construct a single $p$-independent cutoff function $\chi_0$ on $[0, 4]$.

\begin{lemma}[Universal monotone plateau cutoff]\label{lem:universal-cutoff}
Let $\chi_0 : [0, \infty) \to [0, 1]$ be the explicit polynomial cutoff defined in~\eqref{eq:chi0-def}.
Then:
\begin{enumerate}[label=(\arabic*)]
\item $\chi_0 \in C^2([0, \infty))$ satisfies Assumption~\ref{ass:cutoff} simultaneously for every $p > 2$ with $\Lambda = 4$ and $C^0_\Phi = 3$ (and is strictly decreasing on $(1, 4)$).
\item For every $p > 2$ and every $R \ge 1$, the rescaled unit-range pair potential
\begin{equation}\label{eq:Phi-tilde-def}
\widetilde\Phi_R(q) := \phi_R(4 R |q|) = (4 R)^{-p} |q|^{-p} \chi_0(4 |q|) \qquad (q \in \R^3 \setminus \{0\})
\end{equation}
satisfies all three potential assumptions of~\cite[Assumptions~1.5--1.7]{DJW2026} in dimension $d = 3$: specifically, writing $\widetilde\Phi_R(q) = \widetilde\phi_R(|q|)$, one has $\widetilde\phi_R \in C^2((0, \infty))$ supported in $[0, 1]$ with $\widetilde\phi_R(0^+) = +\infty$, $\widetilde\phi_R(1) = \widetilde\phi_R'(1) = \widetilde\phi_R''(1) = 0$, $\widetilde\phi_R'(u) < 0$ for all $u \in (0, 1)$,
\begin{equation}\label{eq:djw-monotone}
u \widetilde\phi_R''(u) + 2 \widetilde\phi_R'(u) > 0 \qquad \forall u \in (0, 1),
\end{equation}
and there exists $c_p'' > 0$ such that $|\widetilde\phi_R'(1 - \eta)| \ge c_p'' (4 R)^{-p} \eta^3$ for all $\eta \in (0, \frac{1}{2}]$ (so~\cite[Assumption~1.7]{DJW2026} holds with $C^0_\Phi = 3 = d$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Setting $P_0(s) := (1 - s)^4(1 + 4 s + 10 s^2) = 1 - 20 s^3 + 45 s^4 - 36 s^5 + 10 s^6$ and differentiating twice gives
\begin{equation}\label{eq:P0-derivs}
P_0'(s) = -60 s^2 (1 - s)^3, \qquad P_0''(s) = -60 s (1 - s)^2 (2 - 5 s).
\end{equation}
Thus $P_0(0) = 1$, $P_0(1) = 0$, $P_0'(0) = P_0'(1) = P_0''(0) = P_0''(1) = 0$, and $P_0'(s) < 0$ on $(0, 1)$, so $\chi_0 \in C^2([0, \infty))$ satisfies Assumption~\ref{ass:cutoff}(i) with $\Lambda = 4$ and is strictly decreasing on $(1, 4)$. Moreover, for $t = 4(1 - \eta)$ with $\eta \in (0, \frac{1}{2}]$ we have $s = 1 - \frac{4}{3}\eta \in [\frac{1}{3}, 1)$ and $|\chi_0'(4(1 - \eta))| = 20 s^2 (1 - s)^3 \ge \frac{20}{9}(\frac{4}{3})^3 \eta^3$, verifying Assumption~\ref{ass:cutoff}(iii) with $C^0_\Phi = 3$, and Assumption~\ref{ass:cutoff}(ii) is established in~(2) below.

(2) Set $t := 4 u \in (0, 4)$ and $g(t) := t^{-p} \chi_0(t)$, so $\widetilde\phi_R(u) = R^{-p} g(4 u)$. Since $\chi_0 \in C^2([0, \infty))$ vanishes on $[4, \infty)$ with $\chi_0(4) = \chi_0'(4) = \chi_0''(4) = 0$, we have $\widetilde\phi_R \in C^2((0, \infty))$, $\widetilde\phi_R(u) = 0$ for $u \ge 1$, $\widetilde\phi_R(0^+) = +\infty$, and $g'(t) = -p t^{-p-1}\chi_0(t) + t^{-p}\chi_0'(t) < 0$ on $(0, 4)$ (hence $\widetilde\phi_R'(u) < 0$ on $(0, 1)$), verifying~\cite[Assumption~1.5]{DJW2026}.

To verify \eqref{eq:djw-monotone} (\cite[Assumption~1.6]{DJW2026}), observe that $u \widetilde\phi_R''(u) + 2\widetilde\phi_R'(u) = 4 R^{-p}\big(t g''(t) + 2 g'(t)\big)$ and
\begin{align*}
t g''(t) + 2 g'(t) &= \frac{1}{t}\frac{\dd}{\dd t}\big(t^2 g'(t)\big) = \frac{1}{t}\frac{\dd}{\dd t}\big(-p t^{1-p}\chi_0(t) + t^{2-p}\chi_0'(t)\big) \\
&= t^{-p-1}\Big[ p(p - 1)\chi_0(t) + (2 - 2 p) t \chi_0'(t) + t^2 \chi_0''(t) \Big].
\end{align*}
On $t \in (0, 1]$, $\chi_0(t) = 1$ gives $t g''(t) + 2 g'(t) = p(p - 1) t^{-p-1} > 0$. On $t \in (1, 4)$, because $p > 2$, $\chi_0(t) > 0$, and $-\chi_0'(t) > 0$, we decompose
\[
p(p - 1)\chi_0 + (2 - 2 p) t\chi_0' + t^2\chi_0'' = \big(2\chi_0 - 2 t\chi_0' + t^2\chi_0''\big) + (p - 2)\big((p + 1)\chi_0 - 2 t\chi_0'\big) > 2\chi_0 - 2 t\chi_0' + t^2\chi_0''.
\]
Writing $t = 1 + 3 s$ ($s \in (0, 1)$) and substituting $\chi_0(t) = (1 - s)^2(1 + 2 s + 3 s^2 - 16 s^3 + 10 s^4)$, $\chi_0'(t) = -20 s^2(1 - s)^3$, and $\chi_0''(t) = -\frac{20}{3} s(1 - s)^2(2 - 5 s)$ from \eqref{eq:P0-derivs}, direct expansion yields
\begin{align*}
\frac{9\big(2\chi_0(t) - 2 t\chi_0'(t) + t^2\chi_0''(t)\big)}{(1 - s)^2}
&= 18(1 + 2 s + 3 s^2 - 16 s^3 + 10 s^4) + 360 s^2(1 + 3 s)(1 - s) \\
&\quad - 60 s(1 + 3 s)^2(2 - 5 s) \\
&= 18 - 84 s - 6 s^2 + 1152 s^3 + 1800 s^4.
\end{align*}
Applying the three-term AM--GM inequality to $6 + 6 + 1152 s^3$ gives
\[
6 + 6 + 1152 s^3 \ge 3\,(6 \cdot 6 \cdot 1152)^{1/3} s = 3\,(41472)^{1/3} s \ge 3 \cdot 34\, s = 102 s
\]
(since $34^3 = 39304 < 41472$). Therefore, for every $s \in [0, 1]$,
\[
18 - 84 s - 6 s^2 + 1152 s^3 + 1800 s^4 \ge 18 s + 6 - 6 s^2 + 1800 s^4 = 6 + 6 s(3 - s) + 1800 s^4 \ge 6 > 0,
\]
proving \eqref{eq:djw-monotone}.

Finally, for $u = 1 - \eta$ with $\eta \in (0, \frac{1}{2}]$, we have $t = 4 - 4\eta \in [2, 4)$, $s = 1 - \frac{4}{3}\eta \in [\frac{1}{3}, 1)$, and $1 - s = \frac{4}{3}\eta$. Dropping the first negative term in $\widetilde\phi_R'(u) = 4 R^{-p}\big(-p t^{-p-1}\chi_0(t) + t^{-p}\chi_0'(t)\big)$ gives
\[
|\widetilde\phi_R'(1 - \eta)| \ge 4 R^{-p} (4 - 4\eta)^{-p} |\chi_0'(4 - 4\eta)| \ge 4 (4 R)^{-p} \cdot 20 s^2 (1 - s)^3 \ge \frac{80}{9}\left(\frac{4}{3}\right)^3 (4 R)^{-p} \eta^3,
\]
which verifies~\cite[Assumption~1.7]{DJW2026} with $C^0_\Phi = 3 = d$.
\end{proof}

\subsection{Uniform scattering envelope, outgoing diffeomorphism, and energy transfer}

For any cutoff $\chi$ satisfying \eqref{eq:cutoff-class} and any $R \ge 1$, define the derivative envelope
\begin{equation}\label{eq:KR-def}
K_R(\impb) := \sup_{\impb < \xi < \Lambda R} \Big\{ |\phi_R(\xi)|,\; \xi |\phi_R'(\xi)|,\; \xi^2 |\phi_R''(\xi)| \Big\}, \qquad \impb \in (0, \Lambda R).
\end{equation}

\begin{lemma}[Uniform $w$-representation and $\eta$-derivative bounds]\label{lem:scattering-w}
Let $p > 2$, let $\chi$ satisfy \eqref{eq:cutoff-class}, and set
\begin{equation}\label{eq:CK-c0-def}
C_K := p(p + 1) + 2 p \Lambda \|\chi'\|_\infty + \Lambda^2 \|\chi''\|_\infty + 1, \qquad c_0 := \frac{1}{12}.
\end{equation}
Then for every $R \ge 1$ and every $\impb \in (0, \Lambda R)$:
\begin{enumerate}[label=(\arabic*)]
\item $K_R(\impb) \le C_K \impb^{-p}$ (with $C_K$ independent of $R$), and for all $\eta > 0$,
\begin{equation}\label{eq:thetaR-w-rep}
\theta_R(\impb, \eta) = \int_{\impb/(\Lambda R)}^1 \frac{-\xi_R \eta \phi_R'(\xi_R)}{1 - \eta \phi_R(\xi_R) - \frac{1}{2}\xi_R \eta \phi_R'(\xi_R)} \frac{\dd w}{\sqrt{1 - w^2}} \in [0, \pi),
\end{equation}
where $\xi_R = \xi_R(w; \impb, \eta) \ge \impb / w$ is the unique root of $\xi_R^2(1 - \eta\phi_R(\xi_R)) = \impb^2 / w^2$.
\item Whenever $\eta K_R(\impb) \le c_0$, the map $\eta \mapsto \theta_R(\impb, \eta)$ is $C^1$ and obeys
\begin{align}
0 \le \theta_R(\impb, \eta) &\le \frac{2\pi}{3} \eta K_R(\impb), \label{eq:thetaR-upper} \\
|\eta \partial_\eta \theta_R(\impb, \eta) - \theta_R(\impb, \eta)| &\le 3\pi\, \eta^2 K_R(\impb)^2. \label{eq:thetaR-eta-deriv}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $\xi \in (\impb, \Lambda R)$ we have $0 \le \xi/R \le \Lambda$, so differentiating $\phi_R(\xi) = \xi^{-p}\chi(\xi/R)$ directly gives $|\phi_R(\xi)| \le \xi^{-p}$, $|\xi\phi_R'(\xi)| \le (p + \Lambda\|\chi'\|_\infty)\xi^{-p}$, and $|\xi^2\phi_R''(\xi)| \le (p(p+1) + 2p\Lambda\|\chi'\|_\infty + \Lambda^2\|\chi''\|_\infty)\xi^{-p}$, whence $K_R(\impb) \le C_K \impb^{-p}$. Because $\xi_R(w; \impb, \eta) \ge \impb / w > \Lambda R$ whenever $w \in (0, \impb/(\Lambda R))$, we have $\phi_R'(\xi_R) = 0$ on $(0, \impb/(\Lambda R))$, reducing \eqref{eq:theta-w-general} to \eqref{eq:thetaR-w-rep}.

(2) Assume $\eta K_R(\impb) \le c_0 = \frac{1}{12}$, and write $N := -\xi_R\eta\phi_R'(\xi_R) \ge 0$, $D := 1 - \eta\phi_R(\xi_R) + \frac{1}{2} N$, and $G := N/D$. Since $\xi_R \ge \impb$ and $\eta\phi_R(\xi_R) \le \eta K_R(\impb) \le \frac{1}{12}$, we have $D \ge \frac{11}{12} > \frac{3}{4}$ and $0 \le G \le \frac{4}{3} \eta K_R(\impb)$. Integrating over $[\impb/(\Lambda R), 1] \subset [0, 1]$ against $\frac{\dd w}{\sqrt{1 - w^2}}$ yields \eqref{eq:thetaR-upper}.

Differentiating $\xi_R^2(1 - \eta\phi_R(\xi_R)) = \impb^2 / w^2$ implicitly in $\eta$ (justified since $\partial_\xi[\xi^2(1 - \eta\phi_R(\xi))] = 2\xi D > 0$ and $\phi_R \in C^2((0, \infty))$) gives
\[
\frac{1}{\xi_R} \partial_\eta \xi_R = \frac{\phi_R(\xi_R)}{2 D} \in \left[0, \frac{2}{3} K_R(\impb)\right].
\]
Hence
\[
|\eta \partial_\eta N - N| = \left|-\eta^2\big(\xi_R\phi_R'(\xi_R) + \xi_R^2\phi_R''(\xi_R)\big)\frac{\phi_R(\xi_R)}{2 D}\right| \le \frac{4}{3}\eta^2 K_R(\impb)^2,
\]
and
\[
|\partial_\eta D| = \left|-\phi_R(\xi_R) - \frac{1}{2}\xi_R\phi_R'(\xi_R) - \eta\left(\frac{3}{2}\xi_R\phi_R'(\xi_R) + \frac{1}{2}\xi_R^2\phi_R''(\xi_R)\right)\frac{\phi_R(\xi_R)}{2 D}\right| \le \frac{11}{6} K_R(\impb).
\]
In particular $|\partial_\eta G| \le \frac{5}{2} K_R(\impb)$ uniformly on $w \in [\impb/(\Lambda R), 1]$, permitting differentiation under the integral sign in \eqref{eq:thetaR-w-rep}, and
\[
|\eta \partial_\eta G - G| = \left|\frac{\eta\partial_\eta N - N}{D} - \frac{\eta N \partial_\eta D}{D^2}\right| \le \left(\frac{16}{9} + \frac{88}{27}\right) \eta^2 K_R(\impb)^2 < 6 \eta^2 K_R(\impb)^2.
\]
Integrating against $\frac{\dd w}{\sqrt{1 - w^2}}$ over $[\impb/(\Lambda R), 1] \subset [0, 1]$ proves \eqref{eq:thetaR-eta-deriv}.
\end{proof}

Fix $v \in \R^3$ and $R \ge 1$. For $v_* \in \R^3 \setminus \{v\}$ and $b = \impb\omega \in (v - v_*)^\perp$ with $\impb \in (0, \Lambda R)$, set $u := v'_{*, R} - v$ and $\rho := |u|$. By \eqref{eq:zprime},
\begin{equation}\label{eq:u-vhat-defs}
u = v'_{*, R} - v = -\frac{z + z'_R}{2} = \rho\hat u, \qquad \hat v := v'_R - v = \frac{z'_R - z}{2} = r \sin\!\left(\frac{\theta_R}{2}\right)\tilde\omega,
\end{equation}
where
\begin{equation}\label{eq:rho-frame}
\rho = r\, c_R(\eta, \impb), \qquad c_R(\eta, \impb) := \cos\!\left(\frac{\theta_R(\impb, \eta)}{2}\right) \in (0, 1],
\end{equation}
and $(\hat u, \tilde\omega)$ is the orthonormal pair
\begin{equation}\label{eq:out-frame}
\hat u := -\cos\!\left(\frac{\theta_R}{2}\right)\hat z - \sin\!\left(\frac{\theta_R}{2}\right)\omega \in \Sphere^2, \qquad
\tilde\omega := -\sin\!\left(\frac{\theta_R}{2}\right)\hat z + \cos\!\left(\frac{\theta_R}{2}\right)\omega \in \Sphere^1_{\hat u}.
\end{equation}
Define the outgoing map $\Phi_v(v_*, b) := (v'_{*, R}, \tilde b)$ with $\tilde b := \impb \tilde\omega \in u^\perp$. Setting $C_0 := 4 C_K / c_0 = 48 C_K$, define the small-deflection outgoing domain
\begin{equation}\label{eq:G0-out}
\Gout^0(v) := \left\{ (v'_{*, R}, \tilde b) : \rho = |v'_{*, R} - v| > 0,\quad \tilde b \in (v'_{*, R} - v)^\perp,\quad \impb = |\tilde b| \in (0, \Lambda R),\quad \frac{C_0}{\rho^2} < \impb^p \right\},
\end{equation}
and its preimage $\Gin^0(v) := \Phi_v^{-1}(\Gout^0(v))$. Note that $\frac{C_0}{\rho^2} < \impb^p < (\Lambda R)^p$ automatically forces $\rho > \sqrt{C_0}(\Lambda R)^{-p/2} > 0$ on $\Gout^0(v)$.

\begin{lemma}[Global outgoing diffeomorphism and $O((\eta K_R)^3)$ Jacobian cancellation]\label{lem:outgoing-diffeo}
Let $p > 2$, let $\chi$ satisfy \eqref{eq:cutoff-class}, and let $c_0 = \frac{1}{12}$, $C_0 = 48 C_K$. For every $R \ge 1$ and every $v \in \R^3$:
\begin{enumerate}[label=(\arabic*)]
\item Every $(v_*, b) \in \Gin^0(v)$ satisfies $r = |v - v_*| \ge \rho > 0$ and $\eta K_R(\impb) < c_0$.
\item $\Phi_v : \Gin^0(v) \to \Gout^0(v)$ is a global $C^1$ diffeomorphism. For each fixed $\impb \in (0, \Lambda R)$, $r \mapsto \rho(r, \impb) = r c_R(4/r^2, \impb)$ satisfies
\begin{equation}\label{eq:drho-dr}
\partial_r \rho = c_R - 2\eta \partial_\eta c_R \ge \frac{1}{2}, \qquad \frac{r}{\sqrt{2}} \le \rho \le r \qquad \text{whenever } \eta K_R(\impb) \le c_0.
\end{equation}
\item On $\Gin^0(v) \leftrightarrow \Gout^0(v)$, the collision measure transforms as
\begin{equation}\label{eq:measure-transform}
|v - v_*| \dd^2 b \dd v_* = \mathcal{J}_R(r, \impb)\, |v'_{*, R} - v| \dd^2 \tilde b \dd v'_{*, R}, \qquad
\mathcal{J}_R(r, \impb) := \frac{1}{c_R^3 (c_R - 2\eta \partial_\eta c_R)},
\end{equation}
where $\mathcal{J}_R$ depends only on $(\rho, \impb)$ (independent of $\tilde\omega \in \Sphere^1_{\hat u}$), obeys $0 < \mathcal{J}_R \le 3$, and satisfies the $\eta^2$-cancelling bound
\begin{equation}\label{eq:J-cancel}
|\mathcal{J}_R(r, \impb) - 1| \le C_{\mathcal{J}} \big(\eta K_R(\impb)\big)^3 \le C_{\mathcal{J}}' \frac{1}{\rho^6 \impb^{3p}} \qquad \text{on } \Gout^0(v),
\end{equation}
for constants $C_{\mathcal{J}}, C_{\mathcal{J}}'$ depending only on $(p, \chi)$ (completely independent of $R$ and $v$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\theta_R \in [0, \pi)$, we have $\rho = r \cos(\theta_R/2) \le r$ globally. Hence $(v'_{*, R}, \tilde b) \in \Gout^0(v)$ implies $r \ge \rho$ and $\eta K_R(\impb) \le \frac{4 C_K}{r^2 \impb^p} \le \frac{4 C_K}{\rho^2 \impb^p} = \frac{c_0 C_0}{\rho^2 \impb^p} < c_0$.

(2) Fix $\impb \in (0, \Lambda R)$ and set $r_0(\impb) := \sqrt{C_0 / \impb^p}$, so $r \ge r_0(\impb)$ implies $\eta K_R(\impb) \le c_0$. Using $r\partial_r\eta = -2\eta$ and $\partial_\eta c_R = -\frac{1}{2}\sin(\theta_R/2)\partial_\eta\theta_R$, we compute $\partial_r\rho = \cos(\theta_R/2) + \sin(\theta_R/2)(\eta\partial_\eta\theta_R)$. By \eqref{eq:thetaR-upper}--\eqref{eq:thetaR-eta-deriv} with $c_0 = \frac{1}{12}$, we have $0 \le \theta_R \le \frac{\pi}{18}$, $\cos(\theta_R/2) \ge 0.99 > \frac{1}{\sqrt{2}}$, and $|\eta\partial_\eta\theta_R| \le \theta_R + 3\pi c_0^2 \le 0.25$, so $\partial_r\rho \ge 0.99 - 0.03 > \frac{1}{2}$, proving \eqref{eq:drho-dr}. On compact subsets where $\impb \in (0, \Lambda R)$ and $\eta K_R(\impb) < c_0$, local $C^1$ dependence of $\theta_R(\impb, \eta)$ on $\impb$ follows from $\xi_R^2(1 - \eta\phi_R(\xi_R)) = \impb^2/w^2$ (giving $\frac{1}{\xi_R}\partial_\impb\xi_R = (1 - \eta\phi_R(\xi_R))/(\impb D)$ uniformly bounded on $w \in [\impb/(\Lambda R), 1]$, while the integrand in \eqref{eq:thetaR-w-rep} vanishes identically on $(0, \impb/(\Lambda R)]$ and extends $C^1$-continuously across $\xi = \Lambda R$ because $\chi(\Lambda) = \chi'(\Lambda) = \chi''(\Lambda) = 0$). Hence $r \mapsto \rho(r, \impb)$ is a strictly increasing $C^1$ diffeomorphism from $[r_0(\impb), \infty)$ onto $[\rho_0(\impb), \infty)$ with $\rho_0(\impb) \le r_0(\impb)$. Because $\rho > r_0(\impb) \ge \rho_0(\impb)$ on $\Gout^0(v)$ and no point with $r < r_0(\impb)$ can map to $\rho > r_0(\impb)$ by (1), $r = r(\rho, \impb)$ is uniquely and $C^1$-smoothly determined on $\Gout^0(v)$. For fixed $(r, \impb)$, extending \eqref{eq:out-frame} by the cross product $\hat u \times \tilde\omega = -(\hat z \times \omega)$ acts on $(\hat z, \omega) \in T^1\Sphere^2 \cong SO(3)$ by right-multiplication with a fixed $SO(3)$ rotation (equivalently, an $O(3)$-isometry on the orthonormal pair $(\hat z, \omega)$), so $\Phi_v : \Gin^0(v) \to \Gout^0(v)$ is a global $C^1$ diffeomorphism with $\dd\sigma(\hat z)\dd\varphi(\omega) = \dd\sigma(\hat u)\dd\tilde\varphi(\tilde\omega)$.

(3) Writing $|v - v_*|\dd^2 b\dd v_* = r^3 \dd r \dd\sigma(\hat z)\,\impb\dd\impb\dd\varphi(\omega)$ and $|v'_{*, R} - v|\dd^2\tilde b\dd v'_{*, R} = \rho^3 \dd\rho\dd\sigma(\hat u)\,\impb\dd\impb\dd\tilde\varphi(\tilde\omega)$ yields \eqref{eq:measure-transform} with $\mathcal{J}_R(r, \impb)^{-1} = (\rho/r)^3 \partial_r\rho = c_R^3(c_R - 2\eta\partial_\eta c_R)$. Setting $x := \theta_R / 2 \in [0, \pi/36]$, we expand
\[
c_R^3(c_R - 2\eta\partial_\eta c_R) - 1 = \big(\cos^4 x + 2 x \cos^3 x \sin x - 1\big) + \cos^3 x \sin x\, (\eta\partial_\eta\theta_R - \theta_R).
\]
Using $1 - \frac{3}{2} x^2 \le \cos^3 x \le 1$ and $1 \le \frac{x}{\sin x} \le 1 + \frac{1}{3} x^2$ on $[0, \pi/4]$, we obtain $|\frac{x}{\sin x}\cos^3 x - 1| \le 2 x^2$, whence $|\cos^4 x + 2 x\cos^3 x\sin x - 1| = |\sin^4 x + 2\sin^2 x(\frac{x}{\sin x}\cos^3 x - 1)| \le 5 x^4$. Combining this with \eqref{eq:thetaR-upper}--\eqref{eq:thetaR-eta-deriv} gives $|c_R^3(c_R - 2\eta\partial_\eta c_R) - 1| \le C(\eta K_R(\impb))^3$. Since $c_R^3(c_R - 2\eta\partial_\eta c_R) \ge (0.99)^3 \cdot \frac{1}{2} > \frac{1}{3}$ on $\Gout^0(v)$ and $r \ge \rho$, inverting proves $0 < \mathcal{J}_R \le 3$ and \eqref{eq:J-cancel}.
\end{proof}

\begin{lemma}[Outgoing energy-transfer identity]\label{lem:energy-transfer}
For every elastic pair encounter $(v, v_*, b) \mapsto (v'_R, v'_{*, R}, \tilde b)$ with $\theta_R \in [0, \pi)$, $u = v'_{*, R} - v = \rho\hat u$, and $\hat v = v'_R - v$:
\begin{equation}\label{eq:vhat-out}
\hat v = \rho \tan\!\left(\frac{\theta_R}{2}\right)\tilde\omega, \qquad u \cdot \hat v = 0, \qquad v_* = v'_{*, R} + \hat v, \qquad v \cdot \hat v = v'_{*, R} \cdot \hat v,
\end{equation}
and the exact energy transfer is independent of $|v|$ at fixed $(v'_{*, R}, \rho, \theta_R, \tilde\omega)$:
\begin{equation}\label{eq:energy-transfer}
|v|^2 - |v'_R|^2 = |v'_{*, R}|^2 - |v_*|^2 = -2\rho\tan\!\left(\frac{\theta_R}{2}\right)(v'_{*, R} \cdot \tilde\omega) - \rho^2 \tan^2\!\left(\frac{\theta_R}{2}\right).
\end{equation}
Moreover, for every $\tau \in [0, 1]$,
\begin{equation}\label{eq:midpoint-energy}
|v|^2 - |v + \tau\hat v|^2 = -2\tau (v'_{*, R} \cdot \hat v) - \tau^2 |\hat v|^2 \le 2 |v'_{*, R}|\, |\hat v|.
\end{equation}
\end{lemma}

\begin{proof}
Equations \eqref{eq:u-vhat-defs}--\eqref{eq:out-frame} give $\hat v = r\sin(\theta_R/2)\tilde\omega = \rho\tan(\theta_R/2)\tilde\omega$ and $u\cdot\hat v = 0$. Momentum conservation $v'_R + v'_{*, R} = v + v_*$ gives $v_* = v'_{*, R} + \hat v$ and $v\cdot\hat v = (v'_{*, R} - u)\cdot\hat v = v'_{*, R}\cdot\hat v$. Kinetic energy conservation $|v|^2 + |v_*|^2 = |v'_R|^2 + |v'_{*, R}|^2$ then yields $|v|^2 - |v'_R|^2 = |v'_{*, R}|^2 - |v'_{*, R} + \hat v|^2 = -2 v'_{*, R}\cdot\hat v - |\hat v|^2$, which is \eqref{eq:energy-transfer}, and $|v|^2 - |v + \tau\hat v|^2 = -2\tau(v'_{*, R}\cdot\hat v) - \tau^2|\hat v|^2 \le 2|v'_{*, R}||\hat v|$.
\end{proof}

\section{Uniform weighted cutoff-removal stability and quantitative consistency}\label{sec:cutoff-stability}

In this section we establish the core analytic engine for the cutoff-removal limit $R \to \infty$ across all inverse-power exponents $p > 2$: uniform-in-$R$ weighted pointwise bounds for $Q_R(h, g)$ and $Q_R(f, h)$, the quantitative $O(R^{2-p})$ consistency bound for $Q_R(f, f) - \Qnc(f, f)$, the weighted bilinear bound for $\Qnc$, and the perturbed Gr\"onwall comparison theorem without attainment. Notably, because $s_p = 1/p \in (0, \frac{1}{2})$ for every $p > 2$, every estimate on the reference profile requires \emph{only $C^1_v$ regularity}.

Throughout, for $\gamma > 0$ we write the Gaussian weighted supremum norms
\[
\|q\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |q(x, v)|, \qquad
\|q\|_{C^1_{v, \gamma}} := \sum_{|\nu| \le 1} \|\partial_v^\nu q\|_{\infty, \gamma}
\]
(with the $x$-supremum omitted for functions of $v$ alone), and $\vbr{w} := (1 + |w|^2)^{1/2}$.

\subsection{The \texorpdfstring{$\tilde\omega$}{azimuth}-independent grazing cutoff and complement tails}

Fix $p > 2$, a cutoff $\chi$ satisfying \eqref{eq:cutoff-class} with support $[0, \Lambda]$, and Gaussian exponent bounds $0 < \gamma_{\min} \le \gamma_{\max} < \infty$. Recall $c_0 = \frac{1}{12}$, $C_K$, and $C_0 = 48 C_K$ from Lemmas~\ref{lem:scattering-w}--\ref{lem:outgoing-diffeo}. On $\Gout^0(v)$ we have $\cos(\theta_R/2) \ge \frac{1}{\sqrt{2}}$ and $\theta_R \le \frac{2\pi}{3}\eta K_R(\impb) \le \frac{8\pi C_K}{3\rho^2\impb^p}$, hence
\begin{equation}\label{eq:vhat-bound-G0}
|\hat v| = \rho \tan\!\left(\frac{\theta_R}{2}\right) \le \frac{C_1}{\rho \impb^p} \qquad \text{on } \Gout^0(v), \qquad C_1 := 4\pi C_K.
\end{equation}
Set $\eps_0 := \min\!\left(\frac{1}{2}, \frac{1}{4\gamma_{\max}}\right)$. For each fixed $v \in \R^3$ and $R \ge 1$, define the outgoing grazing set
\begin{equation}\label{eq:Gout-def}
\Gout(v) := \left\{ (w, \tilde b) \in \Gout^0(v) : \frac{C_1 \vbr{w}}{\eps_0 \rho} < \impb^p \right\},
\end{equation}
where $\rho = |w - v|$ and $\impb = |\tilde b| \in (0, \Lambda R)$, together with its preimage and complements in the impact bundle $\R^3 \times B_{\Lambda R} := \{(w, b) : w \in \R^3,\, b \in (v - w)^\perp,\, |b| < \Lambda R\}$:
\begin{equation}\label{eq:Gin-Bin-def}
\Gin(v) := \Phi_v^{-1}(\Gout(v)), \qquad \Bin(v) := (\R^3 \times B_{\Lambda R}) \setminus \Gin(v), \qquad \Bout(v) := (\R^3 \times B_{\Lambda R}) \setminus \Gout(v).
\end{equation}
Crucially, membership $(w, \tilde b) \in \Gout(v)$ depends only on $(\rho, w, \impb)$ (independent of $\tilde\omega \in \Sphere^1_{\hat u}$), and \eqref{eq:vhat-bound-G0} ensures $|\hat v|\vbr{w} \le \eps_0$ throughout $\Gout(v)$.

\begin{lemma}[Uniform complement tail bound on $\Bin(v)$ and $\Bout(v)$]\label{lem:complement-tail}
There exists $C_{\mathrm{tail}} = C_{\mathrm{tail}}(p, \chi, \gamma_{\min}, \gamma_{\max}) < \infty$, completely independent of $R \ge 1$ and $v \in \R^3$, such that for every $\gamma \in [\gamma_{\min}, \gamma_{\max}]$,
\begin{equation}\label{eq:Bin-Bout-bound}
\iint_{\Bin(v)} |v - v_*| e^{-\gamma |v_*|^2} \dd^2 b \dd v_* + \iint_{\Bout(v)} |v - w| e^{-\gamma |w|^2} \dd^2 \tilde b \dd w \le C_{\mathrm{tail}} \vbr{v}^{1 - \frac{2}{p}} \qquad \forall v \in \R^3.
\end{equation}
\end{lemma}

\begin{proof}
Let $(v_*, b) \in \Bin(v)$ with $r = |v - v_*| > 0$ and $\impb = |b| \in (0, \Lambda R)$. Suppose $\impb^p > \frac{2 C_0}{r^2}$. Then $\eta K_R(\impb) \le \frac{4 C_K}{r^2 \impb^p} < \frac{c_0}{2} < c_0$, so \eqref{eq:drho-dr} gives $\rho \ge \frac{r}{\sqrt{2}} > 0$ and $\frac{C_0}{\rho^2} \le \frac{2 C_0}{r^2} < \impb^p$, whence $(v'_{*, R}, \tilde b) \in \Gout^0(v)$. Since $(v_*, b) \notin \Gin(v)$, the grazing inequality in \eqref{eq:Gout-def} must fail:
\[
\impb^p \le \frac{C_1 \vbr{v'_{*, R}}}{\eps_0 \rho} \le \frac{\sqrt{2} C_1}{\eps_0 r} \big(\vbr{v_*} + |\hat v|\big) \le \frac{\sqrt{2} C_1 \vbr{v_*}}{\eps_0 r} + \frac{2 C_1^2}{\eps_0 r^2 \impb^p},
\]
where we used $|\hat v| \le \frac{C_1}{\rho \impb^p} \le \frac{\sqrt{2} C_1}{r \impb^p}$. Multiplying by $\impb^p$ gives $(\impb^p)^2 \le a_1 \impb^p + a_2$ with $a_1 = \frac{\sqrt{2} C_1 \vbr{v_*}}{\eps_0 r}$ and $a_2 = \frac{2 C_1^2}{\eps_0 r^2}$, whence $\impb^p \le a_1 + \sqrt{a_2} \le \frac{C_2 \vbr{v_*}}{\eps_0 r}$ with $C_2 := 2\sqrt{2} C_1$ (using $\vbr{v_*} \ge 1$ and $\eps_0^{-1/2} \le \eps_0^{-1}$ since $\eps_0 \le \frac{1}{2}$). Therefore $\Bin(v) \subset E_1 \cup E_2$, where (writing $w$ for $v_*$ and $r = |v - w|$)
\[
E_1 := \left\{ \impb \in (0, \Lambda R) : \impb \le \left(\frac{2 C_0}{r^2}\right)^{1/p} \right\}, \qquad
E_2 := \left\{ \impb \in (0, \Lambda R) : \impb \le \left(\frac{C_2 \vbr{w}}{\eps_0 r}\right)^{1/p} \right\},
\]
and $\Bout(v)$ satisfies the identical inclusion with $(C_0, C_1)$ in place of $(2 C_0, C_2)$.

Bounding the $b$-disk area on $E_1$ and $E_2$ by dropping the upper cutoff $\Lambda R$ yields $R$-independent estimates:
\begin{itemize}
\item \emph{On $E_1$:} the disk area is at most $\pi (2 C_0 / r^2)^{2/p}$, so
\[
\iint_{E_1} r e^{-\gamma |w|^2} \dd^2 b \dd w \le \pi (2 C_0)^{2/p} \int_{\R^3} |v - w|^{1 - \frac{4}{p}} e^{-\gamma |w|^2} \dd w.
\]
For soft potentials $2 < p < 4$, we have $\alpha_p := \frac{4}{p} - 1 \in (0, 1)$, so $|v - w|^{-\alpha_p}$ is locally integrable at $0$ in $\R^3$ and the integral is bounded uniformly in $v$ by $\int_{|v-w|\le 1} |v-w|^{-\alpha_p}\dd w + \int_{\R^3} e^{-\gamma|w|^2}\dd w \le \frac{4\pi}{3 - \alpha_p} + (\pi/\gamma_{\min})^{3/2}$. For Maxwell molecules $p = 4$, $1 - \frac{4}{p} = 0$, giving $(\pi/\gamma_{\min})^{3/2}$. For hard potentials $p > 4$, $0 < 1 - \frac{4}{p} < 1 - \frac{2}{p} < 1$, so $|v - w|^{1 - 4/p} \le \vbr{v}^{1 - 2/p} + \vbr{w}$, giving $\le C(p, \gamma_{\min})\vbr{v}^{1 - 2/p}$.
\item \emph{On $E_2$:} the disk area is at most $\pi (C_2 \vbr{w} / (\eps_0 r))^{2/p}$, so
\[
\iint_{E_2} r e^{-\gamma |w|^2} \dd^2 b \dd w \le \pi \left(\frac{C_2}{\eps_0}\right)^{2/p} \int_{\R^3} |v - w|^{1 - \frac{2}{p}} \vbr{w}^{2/p} e^{-\gamma |w|^2} \dd w.
\]
Because $p > 2$, we have $0 < 1 - \frac{2}{p} < 1$ in all cases, whence $|v - w|^{1 - 2/p} \le |v|^{1 - 2/p} + |w|^{1 - 2/p} \le \vbr{v}^{1 - 2/p} + \vbr{w}^{1 - 2/p}$ and the integral is bounded by $C(p, \chi, \gamma_{\min}, \gamma_{\max}) \vbr{v}^{1 - 2/p}$.
\end{itemize}
Summing the bounds for $E_1$ and $E_2$ (and the identical bounds for $\Bout(v)$) proves \eqref{eq:Bin-Bout-bound}.
\end{proof}

\subsection{Uniform pointwise estimates for \texorpdfstring{$Q_R(h, g)$ and $Q_R(f, h)$}{Q\_R(h, g) and Q\_R(f, h)}}

For a nonnegative measurable function $g$ with $\|g\|_{\infty, \gamma} \le A < \infty$ and a measurable function $h$ with bounded $H(v) := e^{\gamma|v|^2} h(v)$, write $\|H\|_\infty := \sup_{v\in\R^3}|H(v)|$ and decompose $e^{\gamma|v|^2} Q_R(h, g)(v) = G_R[H](v) - \nu_R[g](v) H(v)$, where
\begin{align}
\nu_R[g](v) &:= \iint_{\R^3 \times B_{\Lambda R}} |v - v_*| g(v_*) \dd^2 b \dd v_* \ge 0, \label{eq:nuR-def} \\
G_R[H](v) &:= \iint_{\R^3 \times B_{\Lambda R}} |v - v_*| e^{\gamma(|v'_{*, R}|^2 - |v_*|^2)} g(v'_{*, R}) H(v'_R) \dd^2 b \dd v_*. \label{eq:GR-def}
\end{align}

\begin{proposition}[Pointwise weighted bound for $Q_R(h, g)$]\label{prop:Qhg}
Let $p > 2$, $\gamma \in [\gamma_{\min}, \gamma_{\max}]$, $g \ge 0$ with $\|g\|_{\infty, \gamma} \le A$, and $H(v) = e^{\gamma|v|^2} h(v)$ bounded. There exists $C_1' = C_1'(p, \chi, \gamma_{\min}, \gamma_{\max}) < \infty$, completely independent of $R \ge 1$ and $v \in \R^3$, such that
\begin{equation}\label{eq:Qhg-pointwise}
\big| G_R[H](v) \big| \le \Big( \nu_R[g](v) + C_1' A \vbr{v}^{1 - \frac{2}{p}} \Big) \|H\|_\infty \qquad \forall v \in \R^3.
\end{equation}
\end{proposition}

\begin{proof}
Splitting $\R^3 \times B_{\Lambda R} = \Gin(v) \sqcup \Bin(v)$ and using $g \ge 0$ gives $|G_R[H](v)| \le \|H\|_\infty (I_{\mathrm{in}}(v) + I_{\mathrm{out}}(v))$, where
\begin{align*}
I_{\mathrm{in}}(v) &:= \iint_{\Bin(v)} |v - v_*| e^{\gamma(|v'_{*, R}|^2 - |v_*|^2)} g(v'_{*, R}) \dd^2 b \dd v_*, \\
I_{\mathrm{out}}(v) &:= \iint_{\Gin(v)} |v - v_*| e^{\gamma(|v'_{*, R}|^2 - |v_*|^2)} g(v'_{*, R}) \dd^2 b \dd v_*.
\end{align*}
On $\Bin(v)$, $e^{\gamma(|v'_{*, R}|^2 - |v_*|^2)} g(v'_{*, R}) \le A e^{-\gamma|v_*|^2}$, so Lemma~\ref{lem:complement-tail} gives $I_{\mathrm{in}}(v) \le C_{\mathrm{tail}} A \vbr{v}^{1 - 2/p}$.

On $\Gin(v)$, change variables via $\Phi_v : \Gin(v) \to \Gout(v)$ (Lemma~\ref{lem:outgoing-diffeo}), writing $w = v'_{*, R}$, $u = w - v$, $\rho = |u|$, and $\impb = |\tilde b|$. By \eqref{eq:measure-transform}, \eqref{eq:energy-transfer}, and the $\tilde\omega$-independence of $\Gout(v)$, $\mathcal{J}_R$, $\rho\tan(\theta_R/2)$, and $g(w)$,
\[
I_{\mathrm{out}}(v) = \iint_{\Gout(v)} \rho\, \mathcal{J}_R(r(\rho, \impb), \impb)\, g(w) \left[ \frac{1}{2\pi} \int_{\Sphere^1_{\hat u}} e^{-2\gamma\rho\tan(\theta_R/2)(w\cdot\tilde\omega) - \gamma\rho^2\tan^2(\theta_R/2)} \dd\tilde\varphi(\tilde\omega) \right] \dd^2 \tilde b \dd w.
\]
Throughout $\Gout(v)$ we have $a := 2\gamma\rho\tan(\theta_R/2)|w| \le 2\gamma_{\max}\eps_0 \le \frac{1}{2}$. Dropping $-\gamma\rho^2\tan^2(\theta_R/2) \le 0$ and expanding the modified Bessel-$I_0$ azimuthal integral (whose odd moments vanish),
\[
\frac{1}{2\pi} \int_{\Sphere^1_{\hat u}} e^{-2\gamma\rho\tan(\theta_R/2)(w\cdot\tilde\omega)} \dd\tilde\varphi(\tilde\omega) = \sum_{m=0}^\infty \frac{(a_\perp / 2)^{2m}}{(m!)^2} \le e^{a^2 / 4} \le 1 + \frac{1}{2} a^2 = 1 + 2\gamma^2 \rho^2 \tan^2\!\left(\frac{\theta_R}{2}\right)|w|^2,
\]
where $a_\perp := 2\gamma\rho\tan(\theta_R/2)|\Pperp_u w| \le a \le \frac{1}{2}$. Decomposing $\mathcal{J}_R(1 + \frac{1}{2} a^2) = 1 + (\mathcal{J}_R - 1) + \frac{1}{2}\mathcal{J}_R a^2$, the leading $1$ yields $\iint_{\Gout(v)} |w - v| g(w) \dd^2\tilde b\dd w \le \nu_R[g](v)$ since $g \ge 0$ and $\Gout(v) \subset \R^3 \times B_{\Lambda R}$. On $\Gout(v)$, $\impb$ ranges over $(\impb_{\min}(\rho, w), \Lambda R)$ with
\[
\impb_{\min}(\rho, w) := \max\!\left( \left(\frac{C_0}{\rho^2}\right)^{1/p},\; \left(\frac{C_1 \vbr{w}}{\eps_0 \rho}\right)^{1/p} \right).
\]
Using $g(w) \le A e^{-\gamma|w|^2}$ and $\mathcal{J}_R \le 3$, we bound the two excess integrals uniformly in $R$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Jacobian excess:} By \eqref{eq:J-cancel}, $|\mathcal{J}_R - 1| \le C_{\mathcal{J}}' \rho^{-6} \impb^{-3p}$. Since $p > 2 \implies 1 - 3p < -5 < -1$ and $2 - 3p < 0$, applying the first lower bound $\impb_{\min} \ge (C_0/\rho^2)^{1/p}$ gives
\[
\int_{\impb_{\min}}^{\Lambda R} \impb^{1 - 3p} \dd\impb \le \frac{1}{3p - 2} \impb_{\min}^{2 - 3p} \le \frac{1}{3p - 2} \left(\frac{C_0}{\rho^2}\right)^{\frac{2}{p} - 3} = C \rho^{6 - \frac{4}{p}}.
\]
Multiplying by $2\pi \rho \cdot \rho^{-6} A e^{-\gamma|w|^2}$ produces $C A \rho^{1 - 4/p} e^{-\gamma|w|^2}$, which integrates over $w \in \R^3$ (as for $E_1$ in Lemma~\ref{lem:complement-tail}) to $\le C(p, \chi, \gamma_{\min}) A \vbr{v}^{1 - 2/p}$.
\item \emph{Second-order weight excess:} By \eqref{eq:vhat-bound-G0}, $\rho^2 \tan^2(\theta_R/2)|w|^2 \le C_1^2 \rho^{-2} \impb^{-2p} |w|^2$. Since $p > 2 \implies 1 - 2p < -3 < -1$ and $2 - 2p < 0$, applying the \emph{grazing} lower bound $\impb_{\min} \ge (C_1 \vbr{w} / (\eps_0 \rho))^{1/p}$ gives
\[
\int_{\impb_{\min}}^{\Lambda R} \impb^{1 - 2p} \dd\impb \le \frac{1}{2p - 2} \impb_{\min}^{2 - 2p} \le \frac{1}{2p - 2} \left(\frac{C_1 \vbr{w}}{\eps_0 \rho}\right)^{\frac{2}{p} - 2} = C \vbr{w}^{\frac{2}{p} - 2} \rho^{2 - \frac{2}{p}}.
\]
Multiplying by $2\pi \rho \cdot \rho^{-2} |w|^2 \cdot 6\gamma^2 C_1^2 A e^{-\gamma|w|^2}$ yields at most $C \gamma^2 A \rho^{1 - 2/p} \vbr{w}^{2/p} e^{-\gamma|w|^2}$ (using $|w|^2 \vbr{w}^{2/p - 2} \le \vbr{w}^{2/p}$), which integrates over $w \in \R^3$ (as for $E_2$ in Lemma~\ref{lem:complement-tail}) to $\le C(p, \chi, \gamma_{\min}, \gamma_{\max}) A \vbr{v}^{1 - 2/p}$.
\end{enumerate}
Summing these contributions proves \eqref{eq:Qhg-pointwise}.
\end{proof}

\begin{proposition}[Pointwise weighted bound for $Q_R(f, h)$ under $C^1_v$]\label{prop:Qfh}
Let $p > 2$, $\gamma \in [\gamma_{\min}, \gamma_{\max}]$, and suppose $f \in C^1_v(\R^3)$ satisfies $\|f\|_{C^1_{v, \gamma}} \le M_f < \infty$. There exists $C_2' = C_2'(p, \chi, \gamma_{\min}, \gamma_{\max}) < \infty$, completely independent of $R \ge 1$ and $v \in \R^3$, such that for every bounded $H(v) = e^{\gamma|v|^2} h(v)$,
\begin{equation}\label{eq:Qfh-pointwise}
e^{\gamma |v|^2} \big| Q_R(f, h)(v) \big| \le C_2' M_f \vbr{v}^{1 - \frac{2}{p}} \|H\|_\infty \qquad \forall v \in \R^3.
\end{equation}
\end{proposition}

\begin{proof}
Write
\[
e^{\gamma|v|^2} Q_R(f, h)(v) = \iint_{\R^3 \times B_{\Lambda R}} |v - v_*| \Big( e^{\gamma|v|^2} f(v'_R) e^{-\gamma|v'_{*, R}|^2} H(v'_{*, R}) - e^{\gamma|v|^2} f(v) e^{-\gamma|v_*|^2} H(v_*) \Big) \dd^2 b \dd v_*.
\]
Split the gain integral over $\Gin(v) \sqcup \Bin(v)$ and the loss integral over $\Gout(v) \sqcup \Bout(v)$ (identifying the dummy variable $v_*$ in the loss integral with $w = v'_{*, R}$):
\begin{itemize}
\item On $\Bin(v)$, kinetic energy conservation gives $e^{\gamma|v|^2}|f(v'_R)| e^{-\gamma|v'_{*, R}|^2} \le M_f e^{-\gamma|v_*|^2}$, so Lemma~\ref{lem:complement-tail} bounds the gain integral on $\Bin(v)$ by $C_{\mathrm{tail}} M_f \vbr{v}^{1 - 2/p} \|H\|_\infty$.
\item On $\Bout(v)$, $e^{\gamma|v|^2}|f(v)| \le M_f$, so Lemma~\ref{lem:complement-tail} bounds the loss integral on $\Bout(v)$ by $C_{\mathrm{tail}} M_f \vbr{v}^{1 - 2/p} \|H\|_\infty$.
\item On $\Gin(v) \leftrightarrow \Gout(v)$, change variables via $\Phi_v$ in the gain integral and pair both terms at the same $w = v + u = v'_{*, R}$:
\[
\mathcal{I}_{\mathcal{G}}(v) := \iint_{\Gout(v)} \rho\, e^{-\gamma|w|^2} H(w) \Big[ (\mathcal{J}_R - 1) e^{\gamma|v|^2} f(v + \hat v) + e^{\gamma|v|^2}\big(f(v + \hat v) - f(v)\big) \Big] \dd^2\tilde b \dd w.
\]
On $\Gout(v)$ we have $|\hat v|\vbr{w} \le \eps_0$, so \eqref{eq:midpoint-energy} gives $|v|^2 - |v + \tau\hat v|^2 \le 2\eps_0$ for all $\tau \in [0, 1]$, whence $e^{\gamma|v|^2}\big(|f(v + \tau\hat v)| + |\nabla_v f(v + \tau\hat v)|\big) \le e^{2\gamma\eps_0} M_f$.
\begin{enumerate}[label=(\arabic*)]
\item The Jacobian error $(\mathcal{J}_R - 1) e^{\gamma|v|^2} f(v + \hat v)$ is bounded by $e^{2\gamma\eps_0} M_f |\mathcal{J}_R - 1|$, which integrates against $\rho e^{-\gamma|w|^2}\|H\|_\infty$ to $\le C M_f \vbr{v}^{1 - 2/p}\|H\|_\infty$ by step~(1) of Proposition~\ref{prop:Qhg}.
\item By the mean value theorem and \eqref{eq:vhat-bound-G0},
\[
e^{\gamma|v|^2}\big|f(v + \hat v) - f(v)\big| \le e^{2\gamma\eps_0} M_f |\hat v| \le e^{2\gamma\eps_0} C_1 M_f \rho^{-1} \impb^{-p}.
\]
Because $p > 2 \implies 1 - p < -1$ and $2 - p < 0$, integrating against $2\pi\rho\,\impb\dd\impb$ over $\impb \in (\impb_{\min}, \Lambda R)$ cancels $\rho$ identically and, using $\impb_{\min} \ge (C_1 \vbr{w} / (\eps_0 \rho))^{1/p}$, yields
\[
\int_{\impb_{\min}}^{\Lambda R} \rho \cdot \rho^{-1} \impb^{1 - p} \dd\impb \le \frac{1}{p - 2} \impb_{\min}^{2 - p} \le \frac{1}{p - 2} \left(\frac{C_1 \vbr{w}}{\eps_0 \rho}\right)^{\frac{2}{p} - 1} = C \rho^{1 - \frac{2}{p}} \vbr{w}^{\frac{2}{p} - 1} \le C \rho^{1 - \frac{2}{p}}.
\]
Integrating against $e^{-\gamma|w|^2} \|H\|_\infty \dd w$ gives $\le C(p, \chi, \gamma_{\min}, \gamma_{\max}) M_f \vbr{v}^{1 - 2/p}\|H\|_\infty$.
\end{enumerate}
\end{itemize}
Summing these contributions proves \eqref{eq:Qfh-pointwise}.
\end{proof}

\subsection{Quantitative \texorpdfstring{$O(R^{2-p})$}{O(R\^{}(2-p))} consistency and bilinear non-cutoff bound}

\begin{proposition}[Quantitative weighted consistency under $C^1_v$]\label{prop:consistency}
Let $p > 2$, let $\chi$ satisfy \eqref{eq:cutoff-class}, and let $0 < \gamma_{\min} \le \gamma_{\max} < \infty$ and $\tilde\delta_0 > 0$. There exist $R_0 = R_0(p, \chi) \ge 1$ and $C_3' = C_3'(p, \chi, \gamma_{\min}, \gamma_{\max}, \tilde\delta_0) < \infty$ such that for every $\gamma \in [\gamma_{\min}, \gamma_{\max}]$, every $f \in C^1_v(\R^3)$ with $\|f\|_{C^1_{v, \gamma + \tilde\delta_0}} \le M_f < \infty$, and every $R \ge R_0$,
\begin{equation}\label{eq:consistency-bound}
\| Q_R(f, f) - \Qnc(f, f) \|_{\infty, \gamma} \le C_3' M_f^2 \, R^{2 - p}.
\end{equation}
\end{proposition}

\begin{proof}
Set $C_\chi := p + \Lambda \|\chi'\|_\infty$ and $K_1 := 4 (2/\sqrt{3})^{p/2}$, and define the relative-speed threshold $r_* := K_1 R^{-p/2}$. Choose $R_0 = R_0(p, \chi) \ge 1$ sufficiently large that for all $R \ge R_0$:
\begin{equation}\label{eq:R0-cond}
r_* = K_1 R^{-p/2} \le 1 \qquad \text{and} \qquad \frac{8\pi C_\chi}{3 K_1}\left(\frac{2}{\sqrt{3}}\right)^p R^{-p/2} \le 1.
\end{equation}
For any pair $(v, v_*)$ and any two post-collisional velocity pairs $(v'_1, v'_{*, 1})$ and $(v'_2, v'_{*, 2})$ sharing the same momentum $v + v_*$ and kinetic energy $|v|^2 + |v_*|^2$ (with $v'_1 - v'_2 = -(v'_{*, 1} - v'_{*, 2})$), the convex combination $w_\tau := (1 - \tau) v'_2 + \tau v'_1$, $w_{*, \tau} := (1 - \tau) v'_{*, 2} + \tau v'_{*, 1}$ ($\tau \in [0, 1]$) satisfies the exact identity
\begin{equation}\label{eq:segment-energy}
|w_\tau|^2 + |w_{*, \tau}|^2 = |v|^2 + |v_*|^2 - 2\tau(1 - \tau)|v'_1 - v'_2|^2 \ge |v|^2 + |v_*|^2 - \frac{1}{2}|v'_1 - v'_2|^2.
\end{equation}
In particular, whenever $|v'_1 - v'_2| \le 1$, the mean value theorem gives
\begin{equation}\label{eq:mvt-pair}
e^{\gamma |v|^2} \big| f(v'_1) f(v'_{*, 1}) - f(v'_2) f(v'_{*, 2}) \big| \le 2 e^{\frac{1}{2}(\gamma + \tilde\delta_0)} M_f^2 \, |v'_1 - v'_2|\, e^{-\tilde\delta_0 |v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}.
\end{equation}

Fix $v \in \R^3$, write $r = |v - v_*|$ and $\eta = 4/r^2$, and split the $v_*$-integral of $Q_R(f, f)(v) - \Qnc(f, f)(v)$ at $r = r_*$.

\medskip
\noindent\emph{Region 1: $r < r_* = K_1 R^{-p/2} \le 1$.}
We bound the contributions of $Q_R(f, f)$ and $\Qnc(f, f)$ separately. For $\phi = \phi_R$, the inactive range $\impb \ge \Lambda R$ (where $\theta_R = 0$ and the integrand vanishes identically) is discarded---equivalently, we extend $K_R(\impb) := 0$ for $\impb \ge \Lambda R$. For either $\phi \in \{\phi_R, \phi_\infty\}$, split $b \in (v - v_*)^\perp$ at $\impb_*(r) := (C_0 / r^2)^{1/p}$:
\begin{itemize}
\item On $\impb \le \impb_*(r)$ (with $\impb < \Lambda R$ for $\phi = \phi_R$): kinetic energy conservation yields
\[e^{\gamma|v|^2}|f(v'_\phi)f(v'_{*, \phi}) - f(v)f(v_*)| \le 2 M_f^2 e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}.\] Multiplying by $r$ and the disk area $\pi \impb_*(r)^2 = \pi C_0^{2/p} r^{-4/p}$ and integrating over $r < r_*$ gives at most
\[
C M_f^2 \int_0^{r_*} r^{3 - \frac{4}{p}} \dd r = C' M_f^2 r_*^{4 - \frac{4}{p}} = C'' M_f^2 R^{2 - 2p} \le C'' M_f^2 R^{2 - p}.
\]
\item On $\impb > \impb_*(r)$ (with $\impb < \Lambda R$ for $\phi = \phi_R$): we have $\eta K_R(\impb) \le 4 C_K/(r^2\impb^p) \le c_0$ (and for $\phi_\infty$, $\zeta = \eta \impb^{-p} \le c_0/C_K$, so \eqref{eq:theta-inf-scale} directly gives $\theta_\infty(\impb, \eta) \le \frac{\pi}{2} p \zeta \le \frac{8\pi C_K}{3 r^2 \impb^p}$), whence \eqref{eq:thetaR-upper} yields $\theta_\phi(\impb, \eta) \le \frac{8\pi C_K}{3 r^2 \impb^p}$ for both potentials, and therefore $|v'_\phi - v| \le r \theta_\phi \le \frac{8\pi C_K}{3 r \impb^p} \le \frac{8\pi C_K}{3 C_0} r = \frac{\pi}{18} r < 1$. Applying \eqref{eq:mvt-pair} (with $(v'_1, v'_{*, 1}) = (v'_\phi, v'_{*, \phi})$ and $(v'_2, v'_{*, 2}) = (v, v_*)$), multiplying by $r$, and integrating $2\pi\impb\dd\impb$ over $\impb > \impb_*(r)$ yields
\[
C M_f^2 \int_{\impb_*(r)}^\infty r \cdot \frac{1}{r \impb^p} \impb \dd\impb = \frac{C M_f^2}{p - 2} \impb_*(r)^{2 - p} = C' M_f^2 r^{2 - \frac{4}{p}}.
\]
Integrating against $r^2 \dd r$ over $r < r_*$ gives $C'' M_f^2 r_*^{5 - 4/p} = C''' M_f^2 R^{2 - \frac{5}{2}p} \le C''' M_f^2 R^{2 - p}$.
\end{itemize}

\medskip
\noindent\emph{Region 2: $r \ge r_* = K_1 R^{-p/2}$.}
Here $\eta R^{-p} = \frac{4}{r^2 R^p} \le \frac{4}{K_1^2} = \frac{1}{4}\left(\frac{\sqrt{3}}{2}\right)^p < \frac{1}{4}$, so $\sqrt{1 - \eta R^{-p}} \ge \frac{\sqrt{3}}{2}$. Note from \eqref{eq:zprime} that $|v'_R - v'_\infty| = |v'_{*, R} - v'_{*, \infty}| = r|\sin(\frac{\theta_R - \theta_\infty}{2})| \le \frac{1}{2} r |\theta_R - \theta_\infty|$. We compare $\theta_R$ and $\theta_\infty$ in two impact subregions using the exact $w$-representation \eqref{eq:theta-w-general} (writing $G_\phi(w)$ for its first factor):
\begin{itemize}
\item \emph{Subregion 2a: $0 < \impb \le R\sqrt{1 - \eta R^{-p}}$.}
Set $w_R := \frac{\impb}{R\sqrt{1 - \eta R^{-p}}} \in (0, 1]$, so $\xi_\infty(w_R) = R$. For every $w \in [w_R, 1]$ we have $\xi_\infty(w) \le R$. Because $\chi(t) \equiv 1$ on $[0, 1]$, we have $\phi_R(\xi) = \phi_\infty(\xi)$ and $\phi_R'(\xi) = \phi_\infty'(\xi)$ identically for all $\xi \in (0, R]$; by uniqueness of the root $\xi_R(w)$ of $\xi^2(1 - \eta\phi_R(\xi)) = \impb^2/w^2$, it follows that
\[
\xi_R(w) = \xi_\infty(w) \quad \text{and} \quad G_R(w) = G_\infty(w) \qquad \forall w \in [w_R, 1].
\]
For every $w \in (0, w_R)$ we have $\xi_\infty(w) > R$, and since $\xi \mapsto \xi^2(1 - \eta\phi_R(\xi))$ is strictly increasing and equals $R^2(1 - \eta R^{-p}) = \impb^2 / w_R^2 < \impb^2 / w^2$ at $\xi = R$, we also have $\xi_R(w) > R$. For any $\xi > R$ and either $\phi \in \{\phi_R, \phi_\infty\}$, we have $\eta\phi(\xi) \le \eta R^{-p} \le \frac{1}{4}$ (so the denominator $1 - \eta\phi - \frac{1}{2}\xi\eta\phi' \ge \frac{3}{4}$) and $0 \le -\xi\eta\phi'(\xi) \le C_\chi \eta R^{-p}$, giving $0 \le G_R(w), G_\infty(w) \le \frac{4}{3} C_\chi \eta R^{-p}$ on $(0, w_R)$. Using $\int_0^{w_R} \frac{\dd w}{\sqrt{1 - w^2}} = \arcsin(w_R) \le \frac{\pi}{2} w_R$ for all $w_R \in [0, 1]$, we obtain
\[
|\theta_R(\impb, \eta) - \theta_\infty(\impb, \eta)| \le \int_0^{w_R} |G_R(w) - G_\infty(w)| \frac{\dd w}{\sqrt{1 - w^2}} \le \frac{2\pi}{3} C_\chi \eta R^{-p} w_R \le \frac{16\pi C_\chi}{3\sqrt{3}} \frac{\impb}{r^2 R^{p+1}}.
\]
Consequently, by \eqref{eq:R0-cond},
\[
|v'_R - v'_\infty| \le \frac{1}{2} r |\theta_R - \theta_\infty| \le \frac{8\pi C_\chi}{3\sqrt{3}} \frac{\impb}{r R^{p+1}} \le \frac{8\pi C_\chi}{3\sqrt{3}} \frac{1}{r R^p} \le \frac{8\pi C_\chi}{3 K_1} R^{-p/2} \le 1.
\]
Applying \eqref{eq:mvt-pair}, multiplying by $r$ (which cancels $r^{-1}$ identically!), and integrating $2\pi\impb\dd\impb$ over $\impb \in (0, R]$ yields at most
\[
C M_f^2 e^{-\tilde\delta_0 |v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2} \int_0^R \frac{\impb^2}{R^{p+1}} \dd\impb = \frac{C}{3} M_f^2 R^{2 - p} e^{-\tilde\delta_0 |v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}.
\]

\item \emph{Subregion 2b: $\impb > R\sqrt{1 - \eta R^{-p}} \ge \frac{\sqrt{3}}{2} R$.}
For every $w \in (0, 1]$ and both $\phi \in \{\phi_R, \phi_\infty\}$, we have $\xi_\phi(w) \ge \impb / w \ge \impb \ge \frac{\sqrt{3}}{2} R$, so $\eta\phi(\xi_\phi(w)) \le \eta (\frac{\sqrt{3}}{2} R)^{-p} \le \frac{1}{4}$ by our choice of $K_1$, and $0 \le -\xi_\phi\eta\phi'(\xi_\phi) \le C_\chi \eta (\impb / w)^{-p} = C_\chi \eta \impb^{-p} w^p$. Hence both angles obey
\[
0 \le \theta_\phi(\impb, \eta) \le \frac{4}{3} C_\chi \eta \impb^{-p} \int_0^1 \frac{w^p \dd w}{\sqrt{1 - w^2}} \le \frac{8\pi C_\chi}{3 r^2 \impb^p}.
\]
(Note that $\theta_R = 0$ identically for $\impb \ge \Lambda R$.) Thus, using $\impb \ge \frac{\sqrt{3}}{2} R$ and \eqref{eq:R0-cond} (with $\max(\theta_R, \theta_\infty)$ bounding $|\theta_R - \theta_\infty|$ since both are nonnegative),
\[
|v'_R - v'_\infty| \le \frac{1}{2} r \max(\theta_R, \theta_\infty) \le \frac{4\pi C_\chi}{3 r \impb^p} \le \frac{4\pi C_\chi}{3 r (\frac{\sqrt{3}}{2} R)^p} \le \frac{4\pi C_\chi}{3 K_1}\left(\frac{2}{\sqrt{3}}\right)^p R^{-p/2} \le 1.
\]
Applying \eqref{eq:mvt-pair}, multiplying by $r$ (which again cancels $r^{-1}$ identically!), and integrating $2\pi\impb\dd\impb$ over $\impb > \frac{\sqrt{3}}{2} R$ gives at most
\[
C M_f^2 e^{-\tilde\delta_0 |v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2} \int_{\frac{\sqrt{3}}{2} R}^\infty \impb^{1 - p} \dd\impb = C' M_f^2 R^{2 - p} e^{-\tilde\delta_0 |v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}.
\]
\end{itemize}
Integrating Regions~2a and~2b over $v_* \in \R^3$ (using $\int_{\R^3} e^{-(\gamma + \tilde\delta_0)|v_*|^2}\dd v_* \le (\pi/\gamma_{\min})^{3/2}$) and adding Region~1 proves \eqref{eq:consistency-bound}.
\end{proof}

\begin{lemma}[Weighted bilinear bound and absolute convergence of $\Qnc$]\label{lem:Qnc-bilinear}
Let $p > 2$, $0 < \gamma_{\min} \le \gamma_{\max} < \infty$, and $\tilde\delta_0 > 0$. There exists $C_{\mathrm{nc}} = C_{\mathrm{nc}}(p, \gamma_{\min}, \gamma_{\max}, \tilde\delta_0) < \infty$ such that for every $\gamma \in [\gamma_{\min}, \gamma_{\max}]$ and all $a, b \in C^1_v(\R^3)$ with $\|a\|_{C^1_{v, \gamma + \tilde\delta_0}}, \|b\|_{C^1_{v, \gamma + \tilde\delta_0}} < \infty$, the combined gain-minus-loss integral \eqref{eq:Qnc-def} defining $\Qnc(a, b)(v)$ converges absolutely for every $v \in \R^3$---in the sense that $\iint |v - v_*|\big|a(v'_\infty)b(v'_{*, \infty}) - a(v)b(v_*)\big|\dd^2 b\dd v_* < \infty$ (the separate gain and loss integrals need not be finite in general)---and satisfies
\begin{equation}\label{eq:Qnc-bilinear}
\| \Qnc(a, b) \|_{\infty, \gamma} \le C_{\mathrm{nc}} \, \|a\|_{C^1_{v, \gamma + \tilde\delta_0}} \|b\|_{C^1_{v, \gamma + \tilde\delta_0}}.
\end{equation}
\end{lemma}

\begin{proof}
Set $A_1 := \|a\|_{C^1_{v, \gamma + \tilde\delta_0}}$ and $B_1 := \|b\|_{C^1_{v, \gamma + \tilde\delta_0}}$. Fix $v \in \R^3$ and $v_* \in \R^3 \setminus \{v\}$ with $r = |v - v_*| > 0$, and split $b \in (v - v_*)^\perp$ at
\[
\impb_{\mathrm{cut}}(r) := \max\!\left( \left(\frac{C_0}{r^2}\right)^{1/p},\; \left(\frac{C_1}{r}\right)^{1/p} \right),
\]
where $C_0, C_1$ are the constants of Lemma~\ref{lem:outgoing-diffeo} and \eqref{eq:vhat-bound-G0} for $\phi_\infty$ (i.e.\ $\chi \equiv 1$, $C_K = p(p + 1) + 1$).
\begin{itemize}
\item On $\impb \le \impb_{\mathrm{cut}}(r)$: kinetic energy conservation yields $e^{\gamma|v|^2}|a(v'_\infty)b(v'_{*, \infty}) - a(v)b(v_*)| \le 2 A_1 B_1 e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}$. Multiplying by $r$ and the disk area $\pi \impb_{\mathrm{cut}}(r)^2 \le \pi\big((C_0/r^2)^{2/p} + (C_1/r)^{2/p}\big)$ gives at most $C A_1 B_1 (r^{1 - 4/p} + r^{1 - 2/p}) e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}$.
\item On $\impb > \impb_{\mathrm{cut}}(r)$: we have $\zeta = \eta \impb^{-p} \le c_0 / C_K < \frac{1}{12}$, so \eqref{eq:theta-inf-scale} directly yields $\theta_\infty(\impb, \eta) \le \frac{\pi}{2} p \zeta = \frac{2\pi p}{r^2 \impb^p} \le \frac{C_1}{r^2 \impb^p}$ and hence $|v'_\infty - v| \le r \theta_\infty \le \frac{C_1}{r \impb^p} \le 1$. By \eqref{eq:segment-energy} and the mean value theorem (the exact analogue of \eqref{eq:mvt-pair} for $a(v'_\infty)b(v'_{*, \infty}) - a(v)b(v_*)$),
\[
e^{\gamma|v|^2}\big|a(v'_\infty) b(v'_{*, \infty}) - a(v) b(v_*)\big| \le 2 e^{\frac{1}{2}(\gamma + \tilde\delta_0)} A_1 B_1 \frac{C_1}{r \impb^p} e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2}.
\]
Multiplying by $r$ and integrating $2\pi\impb\dd\impb$ over $\impb > \impb_{\mathrm{cut}}(r)$ yields
\[
C A_1 B_1 e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2} \impb_{\mathrm{cut}}(r)^{2 - p} \le C' A_1 B_1 r^{1 - \frac{2}{p}} e^{-\tilde\delta_0|v|^2} e^{-(\gamma + \tilde\delta_0)|v_*|^2},
\]
where we used $\impb_{\mathrm{cut}}(r) \ge (C_1/r)^{1/p}$ and $2 - p < 0$.
\end{itemize}
Since $1 - \frac{4}{p} > -1 > -3$, $0 < 1 - \frac{2}{p} < 1$, and $e^{-\tilde\delta_0|v|^2} \vbr{v}^{1 - 2/p} \le C(\tilde\delta_0)$, integrating over $v_* \in \R^3$ proves absolute convergence of the gain-minus-loss integral \eqref{eq:Qnc-def} and \eqref{eq:Qnc-bilinear}.
\end{proof}

\subsection{Perturbed Gr\"onwall comparison without attainment}

Fix $\beta > 0$, $\delta_0 > 0$, and $T > 0$, and define the linearly decreasing Gaussian exponent
\begin{equation}\label{eq:gamma-t-def}
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\beta + \frac{\delta_0}{2} - \kappa_0 t \in \left[ 2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2} \right], \qquad t \in [0, T].
\end{equation}

\begin{theorem}[Perturbed weighted cutoff-removal stability]\label{thm:gronwall-perturbed}
Let $p > 2$, let $\chi$ satisfy \eqref{eq:cutoff-class}, and let $\beta > 0$, $\delta_0 > 0$, $T > 0$, and $\omega > 0$. Let $R_0 = R_0(p, \chi) \ge 1$ be the threshold from Proposition~\ref{prop:consistency}, and let $R \ge R_0$. Suppose $\widetilde F \in C^1([0, T] \times \R^3 \times \R^3)$ solves
\begin{equation}\label{eq:Ftilde-eq}
(\partial_t + v \cdot \nabla_x) \widetilde F = \omega\, \Qnc(\widetilde F, \widetilde F) + \Res,
\end{equation}
with
\begin{equation}\label{eq:Ftilde-bound}
\sup_{t \in [0, T]} \|\widetilde F(t)\|_{C^1_{v, 2\beta + \delta_0}} \le M_F < \infty, \qquad
\eps_{\mathrm{res}} := \sup_{t \in [0, T]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty.
\end{equation}
Suppose $g_R \in C^1([0, T_1] \times \R^3 \times \R^3)$ ($0 < T_1 \le T$) is a nonnegative classical solution of
\begin{equation}\label{eq:gR-omega-eq}
(\partial_t + v \cdot \nabla_x) g_R = \omega\, Q_R(g_R, g_R) \qquad \text{on } [0, T_1] \times \R^3 \times \R^3,
\end{equation}
satisfying $\sup_{t \in [0, T_1]} \|g_R(t)\|_{\infty, \gamma(t)} \le A < \infty$ and the qualitative high-velocity decay
\begin{equation}\label{eq:gR-v2-decay}
\sup_{t \in [0, T_1]} \sup_{(x, v) \in \R^3 \times \R^3} \vbr{v}^2 e^{\gamma(t) |v|^2} g_R(t, x, v) < \infty.
\end{equation}
Then there exist constants $\Lambda_*^{\mathrm{eff}} = \Lambda_*^{\mathrm{eff}}(p, \chi, \beta, \delta_0, T, \omega, A + M_F) \ge 0$ and $C_R = C_R(p, \chi, \beta, \delta_0) < \infty$, completely independent of $R$, $T_1$, and $\Res$, such that $h := g_R - \widetilde F$ satisfies
\begin{equation}\label{eq:gronwall-conclusion}
\sup_{t \in [0, T_1]} \|g_R(t) - \widetilde F(t)\|_{\infty, \gamma(t)} \le e^{\Lambda_*^{\mathrm{eff}} T_1} \|g_R(0) - \widetilde F(0)\|_{\infty, \gamma(0)} + \frac{e^{\Lambda_*^{\mathrm{eff}} T_1} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_R M_F^2 R^{2 - p} + \eps_{\mathrm{res}} \Big),
\end{equation}
where $(e^{\Lambda_*^{\mathrm{eff}} T_1} - 1)/\Lambda_*^{\mathrm{eff}}$ is interpreted as $T_1$ when $\Lambda_*^{\mathrm{eff}} = 0$.
\end{theorem}

\begin{proof}
Set $H(t, x, v) := e^{\gamma(t)|v|^2} h(t, x, v)$ and $M(t) := \sup_{(x, v) \in \R^3 \times \R^3} |H(t, x, v)|$ (Borel measurable as the supremum of the continuous function $|H|$ over a countable dense subset of $\R^6$). Subtracting \eqref{eq:Ftilde-eq} from \eqref{eq:gR-omega-eq}, writing $Q_R(g_R, g_R) - \Qnc(\widetilde F, \widetilde F) = Q_R(h, g_R) + Q_R(\widetilde F, h) + \big(Q_R(\widetilde F, \widetilde F) - \Qnc(\widetilde F, \widetilde F)\big)$, and multiplying by $e^{\gamma(t)|v|^2}$ yields
\begin{align*}
(\partial_t + v \cdot \nabla_x) H + \big(\omega \nu_R[g_R] + \kappa_0 |v|^2\big) H
&= \omega G_R[H] + \omega e^{\gamma(t)|v|^2} Q_R(\widetilde F, h) \\
&\quad + \omega e^{\gamma(t)|v|^2}\big(Q_R(\widetilde F, \widetilde F) - \Qnc(\widetilde F, \widetilde F)\big) - e^{\gamma(t)|v|^2} \Res,
\end{align*}
where $\nu_R[g_R]$ and $G_R[H]$ are evaluated at exponent $\gamma = \gamma(t) \in [\gamma_{\min}, \gamma_{\max}]$ with $\gamma_{\min} := 2\beta + \frac{\delta_0}{4}$ and $\gamma_{\max} := 2\beta + \frac{\delta_0}{2}$. Since $\gamma(t) + \frac{\delta_0}{2} \le 2\beta + \delta_0$, applying Propositions~\ref{prop:Qhg}, \ref{prop:Qfh}, and~\ref{prop:consistency} (with $\tilde\delta_0 = \frac{\delta_0}{2}$) pointwise at every $(t, x, v)$ gives
\[
\big| (\partial_t + v \cdot \nabla_x) H + \big(\omega \nu_R[g_R] + \kappa_0 |v|^2\big) H \big|
\le \Big(\omega \nu_R[g_R] + \omega C_0'(A + M_F)\vbr{v}^{q_p}\Big) M(t) + \mathcal{E}_0,
\]
where $C_0' := C_1' + C_2'$, $q_p := 1 - \frac{2}{p} \in (0, 1)$, and $\mathcal{E}_0 := \omega C_3' M_F^2 R^{2 - p} + \eps_{\mathrm{res}}$.

Because $0 < q_p < 1 < 2$, we have $\vbr{v}^{q_p} \le 1 + |v|^{q_p}$, and Young's inequality with conjugate exponents $\left(\frac{2}{q_p}, \frac{2}{2 - q_p}\right)$ absorbs the velocity growth into $\kappa_0 |v|^2$:
\begin{equation}\label{eq:young-absorb}
\omega C_0' (A + M_F) \vbr{v}^{q_p} \le \kappa_0 |v|^2 + \Lambda_*^{\mathrm{eff}} \qquad \forall v \in \R^3,
\end{equation}
where
\[
\Lambda_*^{\mathrm{eff}} := \omega C_0'(A + M_F) + \left(1 - \frac{q_p}{2}\right)\left(\frac{q_p}{2\kappa_0}\right)^{\frac{q_p}{2 - q_p}} \Big(\omega C_0'(A + M_F)\Big)^{\frac{2}{2 - q_p}} \ge 0
\]
is completely independent of $R$, $T_1$, $v$, and $\Res$. Integrating along free-transport characteristics $\tau \mapsto (x - (t - \tau)v, v)$ with the integrating factor
\[
\mathcal{E}(\tau, t; x, v) := \exp\!\left( -\int_\tau^t \Big(\omega \nu_R[g_R](\sigma, x - (t - \sigma)v, v) + \kappa_0 |v|^2\Big) \dd\sigma \right) \in (0, 1],
\]
which satisfies the \emph{exact identity} $\partial_\tau \mathcal{E}(\tau, t; x, v) = \big(\omega \nu_R[g_R](\tau, x - (t - \tau)v, v) + \kappa_0 |v|^2\big) \mathcal{E}(\tau, t; x, v)$, we obtain from \eqref{eq:young-absorb} for every $t \in [0, T_1]$ and $(x, v) \in \R^3 \times \R^3$:
\begin{equation}\label{eq:duhamel-H}
|H(t, x, v)| \le \mathcal{E}(0, t) |H(0, x - t v, v)| + \int_0^t \Big( \partial_\tau \mathcal{E}(\tau, t)\, M(\tau) + \mathcal{E}(\tau, t)\big(\Lambda_*^{\mathrm{eff}} M(\tau) + \mathcal{E}_0\big) \Big) \dd\tau.
\end{equation}

Fix any $\eta > 0$ and let $Y_\eta \in C^1([0, T_1])$ solve $Y_\eta'(t) = (\Lambda_*^{\mathrm{eff}} + \eta) Y_\eta(t) + \mathcal{E}_0 + \eta$, $Y_\eta(0) = M(0) + \eta$. We claim that $M(t) \le Y_\eta(t)$ for all $t \in [0, T_1]$. Suppose for contradiction that $t_* := \inf \{t \in [0, T_1] : M(t) > Y_\eta(t)\} < T_1$. By \eqref{eq:gR-v2-decay} and \eqref{eq:Ftilde-bound} (since $\gamma(t) \le 2\beta + \frac{\delta_0}{2} < 2\beta + \delta_0$), we have $\lim_{|v|\to\infty} \sup_{t \in [0, T_1],\, x \in \R^3} |H(t, x, v)| = 0$, so there exists $V_* < \infty$ (allowed to depend on $R, \omega, \eta$) such that
\begin{equation}\label{eq:large-v-kill}
\sup_{t \in [0, T_1]} \sup_{x \in \R^3,\, |v| \ge V_*} |H(t, x, v)| \le \frac{1}{2} \eta < Y_\eta(t) \qquad \forall t \in [0, T_1].
\end{equation}
On $|v| \le V_*$, the fixed-$R$ collision frequency obeys the uniform upper bound
\[
\omega \nu_R[g_R](\tau, y, v) + \kappa_0 |v|^2 \le \omega \pi (\Lambda R)^2 A \int_{\R^3} (V_* + |v_*|) e^{-\gamma_{\min}|v_*|^2}\dd v_* + \kappa_0 V_*^2 =: \Lambda_* < \infty,
\]
whence $\mathcal{E}(0, t; x, v) \ge e^{-\Lambda_* T_1} > 0$ for all $t \in [0, T_1]$, $x \in \R^3$, and $|v| \le V_*$.

For any $t \in [t_*, T_1]$, $x \in \R^3$, and $|v| \le V_*$, split the integral in \eqref{eq:duhamel-H} at $\tau = t_*$. On $[0, t_*)$ we have $M(\tau) \le Y_\eta(\tau)$ (when $t_* = 0$, the first subinterval $[0, t_*)$ is empty and the integral over $[0, t_*]$ vanishes identically), so integrating by parts on $[0, t_*]$ gives
\begin{align*}
&\mathcal{E}(0, t) M(0) + \int_0^{t_*} \Big( \partial_\tau\mathcal{E}(\tau, t)\, Y_\eta(\tau) + \mathcal{E}(\tau, t)\big(\Lambda_*^{\mathrm{eff}} Y_\eta(\tau) + \mathcal{E}_0\big) \Big) \dd\tau \\
&\quad = \mathcal{E}(0, t)\big(Y_\eta(0) - \eta\big) + \Big[\mathcal{E}(\tau, t) Y_\eta(\tau)\Big]_0^{t_*} - \int_0^{t_*} \mathcal{E}(\tau, t)\big(Y_\eta'(\tau) - \Lambda_*^{\mathrm{eff}} Y_\eta(\tau) - \mathcal{E}_0\big)\dd\tau \\
&\quad = \mathcal{E}(t_*, t) Y_\eta(t_*) - \mathcal{E}(0, t)\eta - \int_0^{t_*} \mathcal{E}(\tau, t)\big(\eta Y_\eta(\tau) + \eta\big)\dd\tau \le Y_\eta(t_*) - e^{-\Lambda_* T_1}\eta.
\end{align*}
On $[t_*, t]$, using $M(\tau) \le A + M_F$ and $\partial_\tau\mathcal{E} \le \Lambda_* \mathcal{E} \le \Lambda_*$, the remaining integral in \eqref{eq:duhamel-H} is bounded by $(t - t_*)\big((\Lambda_* + \Lambda_*^{\mathrm{eff}})(A + M_F) + \mathcal{E}_0\big)$. Picking $\tau_0 > 0$ so small that $\tau_0\big((\Lambda_* + \Lambda_*^{\mathrm{eff}})(A + M_F) + \mathcal{E}_0\big) \le \frac{1}{2} e^{-\Lambda_* T_1}\eta$, we obtain for all $t \in [t_*, \min(T_1, t_* + \tau_0)]$, $x \in \R^3$, and $|v| \le V_*$ that $|H(t, x, v)| \le Y_\eta(t_*) - \frac{1}{2} e^{-\Lambda_* T_1}\eta \le Y_\eta(t) - \frac{1}{2} e^{-\Lambda_* T_1}\eta$ (since $Y_\eta' > 0$). Taking the supremum over $(x, v) \in \R^3 \times \R^3$ (without assuming attainment) and combining with \eqref{eq:large-v-kill} forces $M(t) \le Y_\eta(t) - \min(\frac{1}{2}\eta, \frac{1}{2} e^{-\Lambda_* T_1}\eta) < Y_\eta(t)$ on $[t_*, \min(T_1, t_* + \tau_0)]$, contradicting the definition of $t_*$. Thus $M(t) \le Y_\eta(t)$ for all $t \in [0, T_1)$. At the terminal time $t = T_1$, integrating the identical inequality \eqref{eq:duhamel-H} over $[0, T_1]$ (since $M(\tau) \le Y_\eta(\tau)$ on $[0, T_1)$ and the endpoint $\{T_1\}$ has measure zero) yields $|H(T_1, x, v)| \le Y_\eta(T_1) - e^{-\Lambda_* T_1}\eta$ for $|v| \le V_*$, and combining with \eqref{eq:large-v-kill} gives $M(T_1) \le Y_\eta(T_1) - \min(\frac{1}{2}\eta, e^{-\Lambda_* T_1}\eta) < Y_\eta(T_1)$. Letting $\eta \downarrow 0$ yields \eqref{eq:gronwall-conclusion} with $C_R := C_3'$.
\end{proof}

\section{Classical continuation, exact \texorpdfstring{$\Lambda R$}{Lambda R}-rescaling, and proof of Theorems~\ref{thm:cutoff-stability}, \ref{thm:noncutoff-newton}, and~\ref{thm:global-kinetic}(b)}\label{sec:newton-derivation}

In this section we establish fixed-$R$ classical continuation for the truncated Boltzmann equation, prove the perturbed continuation theorem (Theorem~\ref{thm:cutoff-res}) used both for Theorem~\ref{thm:cutoff-stability} and for the expanding-ball bridge of Sections~\ref{sec:localization}--\ref{sec:nsf}, and execute the exact $\Lambda R$-rescaling to Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} to prove Theorem~\ref{thm:noncutoff-newton} and Theorem~\ref{thm:global-kinetic}(b). Throughout, we fix $p > 2$, a cutoff $\chi$ satisfying Assumption~\ref{ass:cutoff}, and parameters $\beta > 0$, $\delta_0 > 0$, $T > 0$, and $\omega > 0$. Recall the linearly decreasing Gaussian exponent
\begin{equation}\label{eq:sec4-gamma}
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\beta + \frac{\delta_0}{2} - \kappa_0 t \in \left[2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2}\right], \qquad t \in [0, T],
\end{equation}
and write $(S(r) h)(x, v) := h(x - r v, v)$ for the free-transport semigroup.

\subsection{Fixed-\texorpdfstring{$R$}{R} local existence, \texorpdfstring{$C^1_{t,x,v}$}{C1} regularity, and global continuation}

At any fixed $R \ge 1$, the truncated impact disk $\{b \in (v - v_*)^\perp : |b| < \Lambda R\}$ has finite area $A_R := \pi (\Lambda R)^2$. For measurable functions $p_1, p_2$ on $\R^3 \times \R^3$, define the truncated gain operator
\begin{equation}\label{eq:QRplus-def}
Q_R^+(p_1, p_2)(x, v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < \Lambda R}} |v - v_*|\, p_1(x, v'_R) p_2(x, v'_{*,R})\dd^2 b \dd v_*
\end{equation}
and, for nonnegative $p_1, p_2$, the unsigned collision operator
\begin{equation}\label{eq:BR-def}
B_R(p_1, p_2)(x, v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < \Lambda R}} |v - v_*| \Big( p_1(x, v'_R) p_2(x, v'_{*,R}) + p_1(x, v) p_2(x, v_*) \Big) \dd^2 b \dd v_*.
\end{equation}

\begin{lemma}[Bilinear Volterra kernel at fixed $R$]\label{lem:bilinear-volterra}
Let $\tilde\gamma : [0, T] \to [\gamma_{\min}, \gamma_{\max}]$ ($0 < \gamma_{\min} \le \gamma_{\max}$) be affine with slope $-\tilde\kappa < 0$, and let $\gamma_1(s) \ge \tilde\gamma(s)$. There exists $C_{\mathrm{V}} = C_{\mathrm{V}}(\gamma_{\min}, \tilde\kappa, T) < \infty$, independent of $R, \Lambda, s, t$, such that for all measurable $p_1, p_2$ on $\R^3 \times \R^3$ and all $0 \le s < t \le T$,
\begin{equation}\label{eq:bilinear-volterra}
\big\| S(t - s) B_R(|p_1|, |p_2|) \big\|_{\infty, \tilde\gamma(t)} \le C_{\mathrm{V}} (\Lambda R)^2 (t - s)^{-1/2} \|p_1\|_{\infty, \tilde\gamma(s)} \|p_2\|_{\infty, \gamma_1(s)},
\end{equation}
and the same bound holds with the roles of $p_1$ and $p_2$ reversed. Furthermore, setting $W(t, v) := \vbr{v}^2 e^{\tilde\gamma(t)|v|^2}$,
\begin{equation}\label{eq:W-volterra}
\begin{aligned}
\big\| W(t) S(t - s) Q_R^+(|p_1|, |p_2|) \big\|_\infty
&\le C_{\mathrm{V}} (\Lambda R)^2 (t - s)^{-1/2} \Big( \|W(s) p_1\|_\infty \|p_2\|_{\infty, \tilde\gamma(s)} \\
&\qquad\qquad\qquad\qquad + \|p_1\|_{\infty, \tilde\gamma(s)} \|W(s) p_2\|_\infty \Big).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Write $\tau := t - s \in (0, T]$ and $y := x - \tau v$. By kinetic energy conservation $|v'_R|^2 + |v'_{*,R}|^2 = |v|^2 + |v_*|^2$ and $\gamma_1(s) \ge \tilde\gamma(s)$, both products in~\eqref{eq:BR-def} obey $|p_1(y, u)|\,|p_2(y, u_*)| \le \|p_1\|_{\infty, \tilde\gamma(s)} \|p_2\|_{\infty, \gamma_1(s)} e^{-\tilde\gamma(s)(|v|^2 + |v_*|^2)}$ (and symmetrically with reversed roles). Multiplying by $e^{\tilde\gamma(t)|v|^2} = e^{(\tilde\gamma(s) - \tilde\kappa \tau)|v|^2}$, using $|v - v_*| \le |v| + |v_*|$, $\sup_v |v| e^{-\tilde\kappa \tau |v|^2} = (2 e \tilde\kappa \tau)^{-1/2}$, $1 \le T^{1/2}\tau^{-1/2}$, and integrating over $|b| < \Lambda R$ (area $\pi (\Lambda R)^2$) and $v_* \in \R^3$ proves~\eqref{eq:bilinear-volterra}. For~\eqref{eq:W-volterra}, energy conservation gives $\vbr{v}^2 \le \vbr{v'_R}^2 + \vbr{v'_{*,R}}^2$, and integrating identically completes the proof.
\end{proof}

\begin{proposition}[Fixed-$R$ local existence, nonnegativity, decay, and $C^1_{t,x,v}$ regularity]\label{prop:local-classical}
Let $p > 2$, $\omega > 0$, $R \ge 1$, and $M > 0$. Set $\tilde\gamma(t) := 2\beta - \kappa_1 t$ with $\kappa_1 := \frac{\beta}{2T}$ and $\beta_0(t) := \beta - \kappa_1 t$ on $[0, T]$, so $\frac{3\beta}{2} \le \tilde\gamma(t) \le 2\beta < \gamma(t)$ and $\frac{\beta}{2} \le \beta_0(t) \le \beta$ on $[0, T]$. There exists a step size $\Delta t = \Delta t(R, \Lambda, \omega, M, \beta, \delta_0, T) \in (0, \min(T, 1/4)]$ with the following property. Let $t_0 \in [0, T)$ and $t_1 := \min(T, t_0 + \Delta t)$. Suppose $g_{\mathrm{in}} \in C^1(\R^3 \times \R^3)$ is nonnegative and satisfies
\begin{align*}
\|g_{\mathrm{in}}\|_{\infty, \gamma(t_0)} &\le \tfrac{3}{2} M, \qquad
B_{\mathrm{in}} := \|\vbr{v}^2 e^{\gamma(t_0)|v|^2} g_{\mathrm{in}}\|_\infty < \infty, \\
D_{\mathrm{in}} &:= \|\nabla_x g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} + \|\nabla_v g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} < \infty.
\end{align*}
Then the Cauchy problem
\begin{equation}\label{eq:local-cauchy}
(\partial_t + v \cdot \nabla_x) g = \omega\, Q_R(g, g) \quad \text{on } [t_0, t_1] \times \R^3 \times \R^3, \qquad g|_{t = t_0} = g_{\mathrm{in}},
\end{equation}
admits a unique nonnegative classical solution $g \in C^1([t_0, t_1] \times \R^3 \times \R^3)$ satisfying
\begin{align}
\sup_{t \in [t_0, t_1]} \|g(t)\|_{\infty, \gamma(t)} &\le 2 M, \qquad
\sup_{t \in [t_0, t_1]} \|\vbr{v}^2 e^{\gamma(t)|v|^2} g(t)\|_\infty \le 2 B_{\mathrm{in}}, \label{eq:local-g-W} \\
\sup_{t \in [t_0, t_1]} \Big(\|\nabla_x g(t)\|_{\infty, \tilde\gamma(t)} &+ \|\nabla_v g(t)\|_{\infty, \tilde\gamma(t)}\Big) \le 4 D_{\mathrm{in}}. \label{eq:local-C1}
\end{align}
Moreover, if $L_{\mathrm{in}} := \iint_{\R^3\times\R^3} e^{\beta_0(t_0)|v|^2} g_{\mathrm{in}}(x, v)\dd x\dd v < \infty$, then
\begin{equation}\label{eq:local-L1-exp}
\sup_{t \in [t_0, t_1]} \iint_{\R^3 \times \R^3} e^{\beta_0(t)|v|^2} g(t, x, v)\dd x\dd v \le 2 L_{\mathrm{in}}.
\end{equation}
\end{proposition}

\begin{proof}
Let $C_{\mathrm{V}}$ be the maximum of the Volterra constants in Lemma~\ref{lem:bilinear-volterra} for $(\gamma, \kappa_0)$ and $(\tilde\gamma, \kappa_1)$ on $[0, T]$, enlarged if needed so that $C_{\mathrm{V}} \ge 2\pi \big((2 e \kappa_1)^{-1/2} + T^{1/2}\big) \int_{\R^3} (1 + |v_*|) e^{-\beta|v_*|^2}\dd v_*$, and choose $\Delta t \in (0, \min(T, 1/4)]$ such that
\begin{equation}\label{eq:dt-small}
32\, C_{\mathrm{V}}\, \omega (\Lambda R)^2 M \sqrt{\Delta t} \le \frac{1}{2}.
\end{equation}
Define the damped Picard iterates $g^{(0)}(t) := S(t - t_0) g_{\mathrm{in}}$ and, for $n \ge 0$, let $g^{(n+1)}$ solve
\begin{equation}\label{eq:picard-pde}
(\partial_t + v \cdot \nabla_x) g^{(n+1)} + \omega \nu_R[g^{(n)}] g^{(n+1)} = \omega Q_R^+(g^{(n)}, g^{(n)}), \qquad g^{(n+1)}(t_0) = g_{\mathrm{in}},
\end{equation}
explicitly along characteristics with damping factor $\mathcal{E}_n(s, t; x, v) := \exp(-\omega \int_s^t \nu_R[g^{(n)}](\tau, x - (t-\tau)v, v)\dd\tau) \in (0, 1]$, where $\nu_R[q](v) = \pi(\Lambda R)^2 \int_{\R^3} |v - v_*| q(v_*)\dd v_*$.

We verify inductively that $g^{(n)} \ge 0$ is $C^0$ on $[t_0, t_1] \times \R^6$ with continuous gradients $D_x^{(n)} = \nabla_x g^{(n)}$, $D_v^{(n)} = \nabla_v g^{(n)}$ satisfying $\|g^{(n)}(t)\|_{\infty, \gamma(t)} \le 2M$, $\|W(t) g^{(n)}(t)\|_\infty \le 2 B_{\mathrm{in}}$, $\|D_x^{(n)}(t)\|_{\infty, \tilde\gamma(t)} \le 2 D_x^{\mathrm{in}}$, and $\|D_v^{(n)}(t)\|_{\infty, \tilde\gamma(t)} \le 2 D_{\mathrm{in}}$ (where $D_x^{\mathrm{in}} := \|\nabla_x g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)}$). At $n = 0$ this is immediate from $\Delta t \le \frac{1}{4}$. Given the step-$n$ bounds, $g^{(n)} \ge 0$ gives $g^{(n+1)} \ge 0$, and Lemma~\ref{lem:bilinear-volterra} with~\eqref{eq:dt-small} propagates $\|g^{(n+1)}(t)\|_{\infty, \gamma(t)} \le 2M$ and $\|W(t) g^{(n+1)}(t)\|_\infty \le 2 B_{\mathrm{in}}$. To differentiate $\nu_R[g^{(n)}]$ and $Q_R^+(g^{(n)}, g^{(n)})$ in $(x, v)$ without differentiating the scattering angle $\theta_R$, shift the integration variable to $z := v - v_*$:
\begin{align*}
\nu_R[g^{(n)}](\tau, y, v) &= \pi(\Lambda R)^2 \int_{\R^3} |z|\, g^{(n)}(\tau, y, v - z)\dd z, \\
Q_R^+(g^{(n)}, g^{(n)})(s, y, v) &= \int_{\R^3} \int_{\substack{b \in z^\perp \\ |b| < \Lambda R}} |z|\, g^{(n)}\big(s, y, v + \hat v_R(z, b)\big) \\
&\qquad\qquad\qquad \times g^{(n)}\big(s, y, v - z - \hat v_R(z, b)\big)\dd^2 b \dd z,
\end{align*}
where $\hat v_R(z, b) = \frac{1}{2}(z'_R(z, b) - z)$ is completely independent of $(y, v)$. By energy conservation $|v + \hat v_R|^2 + |v - z - \hat v_R|^2 = |v|^2 + |v - z|^2$ and Gaussian decay at exponent $\tilde\gamma \ge \frac{3\beta}{2}$, dominated convergence justifies differentiation under the integral sign on compact sets, giving $\nabla_\xi \nu_R[g^{(n)}] = \nu_R[D_\xi^{(n)}]$ and $\nabla_\xi Q_R^+(g^{(n)}, g^{(n)}) = Q_R^+(D_\xi^{(n)}, g^{(n)}) + Q_R^+(g^{(n)}, D_\xi^{(n)})$ for $\xi \in \{x, v\}$. Hence $D_x^{(n+1)}$ and $D_v^{(n+1)}$ are continuous and obey the differentiated characteristic equations (understood in their integrated form along trajectories, without assuming mixed classical second derivatives)
\begin{align*}
(\partial_t + v \cdot \nabla_x) D_x^{(n+1)} + \omega \nu_R[g^{(n)}] D_x^{(n+1)}
&= \omega \Big( Q_R^+(D_x^{(n)}, g^{(n)}) + Q_R^+(g^{(n)}, D_x^{(n)}) - \nu_R[D_x^{(n)}] g^{(n+1)} \Big), \\
(\partial_t + v \cdot \nabla_x) D_v^{(n+1)} + \omega \nu_R[g^{(n)}] D_v^{(n+1)}
&= -D_x^{(n+1)} + \omega \Big( Q_R^+(D_v^{(n)}, g^{(n)}) + Q_R^+(g^{(n)}, D_v^{(n)}) \\
&\qquad\qquad\qquad\qquad\qquad\qquad - \nu_R[D_v^{(n)}] g^{(n+1)} \Big).
\end{align*}
Applying Lemma~\ref{lem:bilinear-volterra} at exponent $\tilde\gamma$ and~\eqref{eq:dt-small} closes $\|D_x^{(n+1)}(t)\|_{\infty, \tilde\gamma(t)} \allowbreak\le 2 D_x^{\mathrm{in}}$ and $\|D_v^{(n+1)}(t)\|_{\infty, \tilde\gamma(t)} \allowbreak\le 2 D_{\mathrm{in}}$.

Subtracting~\eqref{eq:picard-pde} for consecutive iterates $u^{(n)} := g^{(n+1)} - g^{(n)}$ and setting $d_n := \sup_{[t_0, t_1]} \|u^{(n)}\|_{\infty, \gamma}$ gives, by Lemma~\ref{lem:bilinear-volterra} and~\eqref{eq:dt-small}, $d_n \le \frac{1}{2} d_{n-1}$, so $g^{(n)}$ converges geometrically to a nonnegative continuous limit $g$ satisfying~\eqref{eq:local-g-W}. Likewise, setting $D_n := \sup_{[t_0, t_1]} (\|D_x^{(n+1)} - D_x^{(n)}\|_{\infty, \tilde\gamma} + \|D_v^{(n+1)} - D_v^{(n)}\|_{\infty, \tilde\gamma})$ and subtracting the differentiated characteristic equations yields $D_n \le \frac{1}{2} D_{n-1} + C(d_n + d_{n-1})$ for a finite constant $C$ independent of $n$ (using the uniform bounds on $g^{(n)}, D_x^{(n)}, D_v^{(n)}$, Lemma~\ref{lem:bilinear-volterra} at exponent $\tilde\gamma$, and~\eqref{eq:dt-small}). Since $\sum_n d_n < \infty$, summing yields $\sum_n D_n < \infty$, giving continuous gradients $\nabla_x g, \nabla_v g$ obeying~\eqref{eq:local-C1}. Passing to the limit in the unweighted Duhamel form shows $(\partial_t + v\cdot\nabla_x) g = \omega Q_R(g, g)$ everywhere with continuous right-hand side, so $g \in C^1([t_0, t_1] \times \R^3 \times \R^3)$. Uniqueness among nonnegative classical solutions with $\|g\|_{\infty, \gamma} \le 2M$ follows from the same $\frac{1}{2}$-contraction.

Finally, assume $L_{\mathrm{in}} < \infty$. First note the explicit measure-preserving elastic involution $\mathcal{I}_R : (v, v_*, b) \mapsto (v'_R, v'_{*,R}, \tilde b')$ on $\{(v, v_*, b) \in \R^3 \times \R^3 \times \R^3 : v \neq v_*,\; b \in (v - v_*)^\perp \setminus \{0\},\; |b| < \Lambda R\}$ (distinct from the fixed-$v$ diffeomorphism of Lemma~\ref{lem:outgoing-diffeo}): keeping the center of mass $\frac{v + v_*}{2}$, the relative speed $r = |v - v_*|$, and the impact modulus $\impb = |b|$ fixed, form the incoming orthonormal pair $(n, a) := (z/r, b/\impb)$ (completed by $n \times a$) and define the outgoing orthonormal pair by the planar reflection
\begin{equation}\label{eq:elastic-involution}
n' := (\cos\theta_R)\, n + (\sin\theta_R)\, a, \qquad a' := (\sin\theta_R)\, n - (\cos\theta_R)\, a,
\end{equation}
completed by $n' \times a' = -(n \times a)$, setting $z' := r n' = z'_R$, $v'_R := \frac{v + v_*}{2} + \frac{1}{2} z'$, $v'_{*,R} := \frac{v + v_*}{2} - \frac{1}{2} z'$, and $\tilde b' := \impb a' \in (z')^\perp$. Because the $2 \times 2$ reflection matrix in~\eqref{eq:elastic-involution} is orthogonal, squares to the identity, and preserves $(v + v_*, r, \impb)$ (hence $\theta_R(\impb, 4/r^2)$), the map $\mathcal{I}_R$ is an involution preserving the orthonormal frame Haar measure and therefore the full collision measure $|v - v_*|\dd^2 b \dd v_* \dd v$. Since $0 \le \mathcal{E}_n \le 1$, each iterate satisfies $0 \le g^{(n+1)}(t) \le S(t - t_0) g_{\mathrm{in}} + \omega \int_{t_0}^t S(t - s) Q_R^+(g^{(n)}(s), g^{(n)}(s))\dd s$. At $n = 0$, $x$-translation invariance and $\beta_0(t) \le \beta_0(t_0)$ give $\iint e^{\beta_0(t)|v|^2} g^{(0)}(t)\dd x\dd v \le L_{\mathrm{in}}$. Inductively, for $s \in [t_0, t)$ and $\tau = t - s$, spatial translation invariance and the measure-preserving involution $\mathcal{I}_R$ (for which $|v'_R|^2 \le |v|^2 + |v_*|^2$ and $\gamma(s) - \beta_0(t) \ge \beta$) yield
\begin{align*}
\iint_{\R^6} e^{\beta_0(t)|v|^2} Q_R^+(g^{(n)}(s), g^{(n)}(s))\dd x\dd v
&\le \pi(\Lambda R)^2 \iiint e^{-\kappa_1\tau |v|^2} e^{\beta_0(s)|v|^2} g^{(n)}(s, x, v) \\
&\qquad\qquad\qquad \times |v - v_*|\cdot 2M e^{-\beta|v_*|^2}\dd v_*\dd v\dd x \\
&\le C_{\mathrm{V}} (\Lambda R)^2 M \tau^{-1/2} \iint_{\R^6} e^{\beta_0(s)|v|^2} g^{(n)}(s, x, v)\dd x\dd v.
\end{align*}
Integrating over $s \in [t_0, t]$ and using~\eqref{eq:dt-small} propagates $\sup_{t \in [t_0, t_1]} \iint e^{\beta_0(t)|v|^2} g^{(n)}(t)\dd x\dd v \le 2 L_{\mathrm{in}}$ for all $n \ge 0$, and Fatou's lemma as $n \to \infty$ proves~\eqref{eq:local-L1-exp}.
\end{proof}

Combining Proposition~\ref{prop:local-classical} with the perturbed stability theorem (Theorem~\ref{thm:gronwall-perturbed}) gives global continuation on $[0, T]$.

\begin{theorem}[Perturbed global classical continuation and cutoff removal]\label{thm:cutoff-res}
Let $p > 2$, $\chi$ satisfy Assumption~\ref{ass:cutoff}, and $\beta, \delta_0, T, \omega > 0$. Suppose $\widetilde F \in C^1([0, T] \times \R^3 \times \R^3)$ solves
\begin{equation}\label{eq:cutoff-res-F}
(\partial_t + v \cdot \nabla_x) \widetilde F = \omega\, \Qnc(\widetilde F, \widetilde F) + \Res, \qquad \widetilde F|_{t = 0} = \widetilde F_0,
\end{equation}
with nonnegative initial datum $\widetilde F_0 \ge 0$ (without assuming $\widetilde F(t) \ge 0$ for $t > 0$) and
\begin{align*}
\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F(t)\|_{\infty, 2\beta + \delta_0} &\le M_F < \infty, \qquad
\|\nabla_x \widetilde F_0\|_{\infty, 2\beta} < \infty, \\
\eps_{\mathrm{res}} &:= \sup_{t \in [0, T]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty.
\end{align*}
Let $\Lambda_*^{\mathrm{eff}} = \Lambda_*^{\mathrm{eff}}(p, \chi, \beta, \delta_0, T, \omega, 3 M_F) \ge 0$ and $C_R = C_R(p, \chi, \beta, \delta_0)$ be the $R$-independent constants of Theorem~\ref{thm:gronwall-perturbed} with $A = 2 M_F$ (interpreting $(e^{\Lambda_*^{\mathrm{eff}} T} - 1)/\Lambda_*^{\mathrm{eff}}$ as $T$ when $\Lambda_*^{\mathrm{eff}} = 0$). Whenever $R \ge R_0$ (with $R_0$ from Theorem~\ref{thm:gronwall-perturbed}) and $\eps_{\mathrm{res}}$ satisfy
\begin{equation}\label{eq:small-total-err}
\frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_R M_F^2 R^{2 - p} + \eps_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\end{equation}
the truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:cutoff-res-gR}
(\partial_t + v \cdot \nabla_x) g_R = \omega\, Q_R(g_R, g_R) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad g_R|_{t = 0} = \widetilde F_0,
\end{equation}
admits a nonnegative classical solution $g_R \in C^1([0, T] \times \R^3 \times \R^3)$, unique in the Gaussian-bounded classical class $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\beta} < \infty$, satisfying $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, \gamma(t)} \le 2 M_F$ and
\begin{equation}\label{eq:cutoff-res-err}
\sup_{t \in [0, T]} \|g_R(t) - \widetilde F(t)\|_{\infty, 2\beta + \delta_0/4} \le \frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_R M_F^2 R^{2 - p} + \eps_{\mathrm{res}} \Big).
\end{equation}
Moreover, whenever $\iint_{\R^3 \times \R^3} e^{\beta |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty$ (in particular, whenever $\|\widetilde F_0\|_{\Bol_{2\beta}} < \infty$), the solution obeys
\[
\sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\beta}{2}|v|^2} g_R(t, x, v)\dd x\dd v < \infty
\]
and conserves total mass and kinetic energy:
\begin{equation}\label{eq:mass-energy-cons}
\begin{aligned}
\iint_{\R^3 \times \R^3} g_R(t, x, v)\dd x\dd v &= \iint_{\R^3 \times \R^3} \widetilde F_0(x, v)\dd x\dd v, \\
\iint_{\R^3 \times \R^3} |v|^2 g_R(t, x, v)\dd x\dd v &= \iint_{\R^3 \times \R^3} |v|^2 \widetilde F_0(x, v)\dd x\dd v
\end{aligned}
\end{equation}
for all $t \in [0, T]$.
\end{theorem}

\begin{proof}
The case $M_F = 0$ is trivial ($g_R \equiv 0$); assume $M_F > 0$. Fix $R \ge R_0$ obeying~\eqref{eq:small-total-err}, let $\Delta t > 0$ be the fixed step size from Proposition~\ref{prop:local-classical} with $M = M_F$, and partition $[0, T]$ by $t_k := \min(T, k\Delta t)$ for $k = 0, \dots, N_{\mathrm{step}} := \lceil T/\Delta t \rceil$. At $k = 0$, $\widetilde F_0$ satisfies $\|\widetilde F_0\|_{\infty, \gamma(0)} \le M_F \le \frac{3}{2} M_F$, $\|\vbr{v}^2 e^{\gamma(0)|v|^2} \widetilde F_0\|_\infty \le C(\delta_0) M_F < \infty$, and $\|\nabla_x \widetilde F_0\|_{\infty, 2\beta} + \|\nabla_v \widetilde F_0\|_{\infty, 2\beta} < \infty$. Inductively, given $g_R \in C^1([0, t_k] \times \R^6)$ with $\|g_R(t_k)\|_{\infty, \gamma(t_k)} \le \frac{3}{2} M_F$, Proposition~\ref{prop:local-classical} extends $g_R$ uniquely to $[t_k, t_{k+1}]$ (with matching left/right time derivatives at $t_k$), satisfying $\sup_{[0, t_{k+1}]} \|g_R\|_{\infty, \gamma} \le 2 M_F$ and $\sup_{[0, t_{k+1}]} \|\vbr{v}^2 e^{\gamma|v|^2} g_R\|_\infty < \infty$. Applying Theorem~\ref{thm:gronwall-perturbed} on $[0, t_{k+1}]$ with $A = 2 M_F$ and $g_R(0) - \widetilde F(0) = 0$ (which requires nonnegativity only for $g_R$, not for $\widetilde F$) yields
\[
\sup_{t \in [0, t_{k+1}]} \|g_R(t) - \widetilde F(t)\|_{\infty, \gamma(t)} \le \frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_R M_F^2 R^{2 - p} + \eps_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\]
resetting $\|g_R(t_{k+1})\|_{\infty, \gamma(t_{k+1})} \le \frac{3}{2} M_F$. Induction constructs $g_R \in C^1([0, T] \times \R^6)$ obeying~\eqref{eq:cutoff-res-err}. Uniqueness in the stated Gaussian-bounded classical class ($\widetilde A := \sup_{[0, T]} \|\tilde g\|_{\infty, 2\beta} < \infty$) follows by marching across $[0, T]$ with Lemma~\ref{lem:bilinear-volterra} at $\hat\gamma(t) = 2\beta - \frac{\beta}{2T} t$.

Finally, suppose $\iint_{\R^3\times\R^3} e^{\beta |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty$ (note that partitioning $\R^3$ into unit cubes $k + [-\frac{1}{2}, \frac{1}{2})^3 \subset \{|x - k| \le \sqrt{3}\}$ yields $\iint e^{\beta|v|^2} \widetilde F_0\dd x\dd v \le (\pi/\beta)^{3/2} \|\widetilde F_0\|_{\Bol_{2\beta}}$). Iterating~\eqref{eq:local-L1-exp} across the $N_{\mathrm{step}}$ steps of Proposition~\ref{prop:local-classical} gives
\[
\sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} e^{\frac{\beta}{2}|v|^2} g_R(t, x, v)\dd x\dd v \le 2^{N_{\mathrm{step}}} \iint_{\R^3 \times \R^3} e^{\beta |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty,
\]
whence $\sup_{t \in [0, T]} \iint \vbr{v}^4 g_R(t, x, v)\dd x\dd v < \infty$. Multiplying~\eqref{eq:cutoff-res-gR} by $\zeta(x/\tilde R)\zeta(v/V)\psi(v)$ ($\psi \in \{1, |v|^2\}$, $\zeta \in C^\infty_c(B_2)$ with $\zeta \equiv 1$ on $B_1$), integrating in $(x, v)$ and over $[0, t]$, integrating the transport term $v \cdot \nabla_x g_R$ by parts in $x$ while $V < \infty$ is fixed (leaving the boundary flux $-\int_0^t \iint \tilde R^{-1} (v \cdot \nabla\zeta(x/\tilde R))\zeta(v/V)\psi(v) g_R\dd x\dd v\dd s$), then sending $V \to \infty$ by dominated convergence (using $\sup_{[0, T]} \iint \vbr{v}^4 g_R\dd x\dd v < \infty$ and $\sup_{[0, T]} \|g_R\|_{\infty, \gamma} \le 2 M_F$), noting $\int \psi(v) Q_R(g_R, g_R)\dd v = 0$ by absolute integrability and the measure-preserving elastic involution $\mathcal{I}_R$ of~\eqref{eq:elastic-involution} (together with $v \leftrightarrow v_*$ symmetry), and finally sending $\tilde R \to \infty$ establishes~\eqref{eq:mass-energy-cons}.
\end{proof}

\begin{lemma}[Uniform-in-time $L^1$ convergence via Scheff\'e tightness]\label{lem:scheffe-L1}
Let $f \in C([0, T] \times \R^3 \times \R^3)$ be nonnegative with $\iint f(t)\dd x\dd v = 1$ for all $t \in [0, T]$. Let $(g_n)_{n \ge 1}$ be nonnegative measurable functions on $[0, T] \times \R^6$ with $\iint g_n(t)\dd x\dd v = 1$ for all $t \in [0, T]$ and $\sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} \to 0$ for some $\gamma_* > 0$. Then
\begin{equation}\label{eq:scheffe-L1}
\lim_{n \to \infty} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{lemma}

\begin{proof}
By Scheff\'e's lemma, $t \mapsto f(t)$ is continuous from compact $[0, T]$ into $L^1(\R^6)$. Given $\eta > 0$, compactness of $\{f(t) : t \in [0, T]\}$ in $L^1(\R^6)$ yields $R' > 0$ such that $\sup_{t \in [0, T]} \iint_{|x| > R'} f(t)\dd x\dd v < 2\eta$. Since $g_n(t), f(t) \ge 0$ have unit mass, $\|g_n(t) - f(t)\|_{L^1} = 2\iint (f(t) - g_n(t))_+ \dd x\dd v \le 2\cdot\frac{4\pi}{3}(R')^3(\pi/\gamma_*)^{3/2} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} + 4\eta$. Letting $n \to \infty$ and $\eta \downarrow 0$ proves~\eqref{eq:scheffe-L1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff-stability}]
Apply Theorem~\ref{thm:cutoff-res} with $\omega = 1$, $\widetilde F = f$, and $\Res = 0$. Since $p > 2$, $R^{2-p} \to 0$ as $R \to \infty$, so~\eqref{eq:small-total-err} holds for all $R \ge R_1 = R_1(p, \chi, \beta, \delta_0, T, M_f)$, proving~(i) and~(ii). Under the additional probability-density hypotheses of~(iii), $\|f_0\|_{\Bol_{2\beta}} < \infty$ implies $\iint e^{\beta|v|^2} f_0\dd x\dd v < \infty$, so Theorem~\ref{thm:cutoff-res} yields exact mass and kinetic energy conservation~\eqref{eq:mass-energy-cons}, and Lemma~\ref{lem:scheffe-L1} with $\gamma_* = 2\beta + \frac{\delta_0}{4}$ proves~\eqref{eq:thm-stab-L1}.
\end{proof}

\subsection{Exact \texorpdfstring{$\Lambda R$}{Lambda R}-rescaling to Deng--Jiang--Wu and proof of Theorem~\ref{thm:noncutoff-newton}}

\begin{proof}[Proof of Theorem~\ref{thm:noncutoff-newton}]
Fix $R \ge R_1$ (with $R_1$ from Theorem~\ref{thm:cutoff-stability}) and let $g_R \in C^1([0, T] \times \R^3 \times \R^3)$ be the unique nonnegative classical probability-density solution of $(\partial_t + v\cdot\nabla_x) g_R = Q_R(g_R, g_R)$, $g_R|_{t = 0} = f_0$, given by Theorem~\ref{thm:cutoff-stability}.

\emph{Step 1: Exact $\Lambda R$-rescaling to unit interaction range.}
Define the rescaled unit-range potential $\tilde\Phi_R(q) := \phi_R(\Lambda R |q|) = (\Lambda R)^{-p} |q|^{-p} \chi(\Lambda |q|)$ (supported in $\{|q| \le 1\}$), the rescaled time horizon $\widetilde T_R := (\Lambda R)^{-1} T$, and the rescaled phase-space density
\begin{equation}\label{eq:LambdaR-rescale}
\tilde g_R(S, Y, v) := (\Lambda R)^3 g_R(\Lambda R S,\, \Lambda R Y,\, v), \qquad \tilde f_{0, R}(Y, v) := (\Lambda R)^3 f_0(\Lambda R Y,\, v),
\end{equation}
for $(S, Y, v) \in [0, \widetilde T_R] \times \R^3 \times \R^3$. We verify every hypothesis of Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} (in $d = 3$):
\begin{enumerate}[label=(\alph*)]
\item \emph{Potential assumptions (\cite[Assumptions~1.5--1.7]{DJW2026}):} Writing $u = |q| \in (0, 1)$ and $t = \Lambda u \in (0, \Lambda)$, Assumption~\ref{ass:cutoff}(i) implies that $\tilde\Phi_R$ is radial, nonnegative, nonincreasing, supported in $\{|q| \le 1\}$, $C^2$ on $\{0 < |q| < 1\}$, unbounded as $q \to 0$ (since $p > 2 > 0$), vanishes to $C^2$ order at $|q| = 1$, and obeys $\tilde\Phi_R'(u) = (\Lambda R)^{-p} u^{-p-1}\big(-p\chi(\Lambda u) + \Lambda u \chi'(\Lambda u)\big) < 0$ everywhere on $(0, 1)$, verifying~\cite[Assumption~1.5]{DJW2026}. Direct differentiation gives
\[
u \tilde\Phi_R''(u) + 2\tilde\Phi_R'(u) = (\Lambda R)^{-p} u^{-p - 1}\Big(p(p - 1)\chi(t) - (2p - 2)t\chi'(t) + t^2\chi''(t)\Big) \ge 0 \qquad \forall u \in (0, 1)
\]
by Assumption~\ref{ass:cutoff}(ii), verifying~\cite[Assumption~1.6]{DJW2026}. Finally, for $0 < \eta \le \min(\eta_\chi, \frac{1}{2})$, Assumption~\ref{ass:cutoff}(iii) gives $|\tilde\Phi_R'(1 - \eta)| \ge (\Lambda R)^{-p} \Lambda |\chi'(\Lambda(1 - \eta))| \ge (\Lambda R)^{-p} \Lambda c_\chi \eta^{C^0_\Phi}$ with $C^0_\Phi \ge 3 = d$, verifying~\cite[Assumption~1.7]{DJW2026}.
\item \emph{Boltzmann equation and normalization:} Changing variables $x = \Lambda R Y$ yields the unit-mass normalization $\iint \tilde g_R(S, Y, v)\dd Y\dd v = \iint g_R(\Lambda R S, x, v)\dd x\dd v = 1$. In two-body scattering, the deflection angle of $\phi_R$ at impact parameter $b$ ($|b| < \Lambda R$) equals the deflection angle of $\tilde\Phi_R$ at $\tilde b := b / (\Lambda R)$ ($|\tilde b| < 1$), because $\phi_R(\xi) = \tilde\Phi_R(\xi/(\Lambda R))$. Changing variables $b = \Lambda R \tilde b$ ($\dd^2 b = (\Lambda R)^2 \dd^2\tilde b$) therefore gives
\begin{align*}
(\partial_S + v \cdot \nabla_Y) \tilde g_R(S, Y, v)
&= (\Lambda R)^4 (\partial_t + v \cdot \nabla_x) g_R(\Lambda R S, \Lambda R Y, v) \\
&= (\Lambda R)^4 Q_R(g_R, g_R)(\Lambda R S, \Lambda R Y, v) \\
&= (\Lambda R)^6 \int_{\R^3} \int_{\substack{\tilde b \in (v - v_*)^\perp \\ |\tilde b| < 1}} |v - v_*|\,\Big(g_R' g_{R*}' - g_R g_{R*}\Big)\dd^2\tilde b\dd v_* \\
&= Q_{\tilde\Phi_R}(\tilde g_R, \tilde g_R)(S, Y, v),
\end{align*}
matching~\cite[Eq.~(1.13)]{DJW2026} (since $|v - v_*|\dd^2\tilde b = ((v - v_*)\cdot\nu)_+\dd\nu$ on $\Sphere^2$).
\item \emph{Gaussian and spatially summable envelopes:} By Theorem~\ref{thm:cutoff-stability}(i),
\[
\sup_{0 \le S \le \widetilde T_R} \sup_{Y, v} e^{2\beta |v|^2} \tilde g_R(S, Y, v) \le 2 (\Lambda R)^3 M_f < \infty.
\]
Since $\Lambda R \ge 1$, every rescaled cube-ball $\{|x - \Lambda R k| \le \sqrt{3}\Lambda R\}$ ($k \in \Z^3$) is covered by lattice balls $\{|x - \ell| \le \sqrt{3}\}$ ($\ell \in \Z^3$) with $|\ell - \Lambda R k| \le \sqrt{3}(\Lambda R + 1)$, and each $\ell \in \Z^3$ belongs to at most $C_3$ such neighborhoods ($C_3$ an absolute geometric constant). Hence
\[
\|\tilde f_{0, R}\|_{\Bol_{2\beta}} \le C_3 (\Lambda R)^3 \|f_0\|_{\Bol_{2\beta}} < \infty, \qquad
\|\nabla_Y \tilde f_{0, R}\|_{\Bol_{2\beta}} \le C_3 (\Lambda R)^4 \|\nabla_x f_0\|_{\Bol_{2\beta}} < \infty.
\]
\end{enumerate}

\emph{Step 2: Microscopic coordinate correspondence and exact $L^1$ isometry.}
For any $\eps > 0$, consider the unit-range grand-canonical Newtonian system of~\cite[Definitions~1.1 and~1.3]{DJW2026} in $d = 3$ with pair potential $\tilde\Phi_R$, interaction range $\eps$, activity $\mu = \eps^{-2}$, initial exclusion $|Y_i - Y_j| \ge \eps$, and initial probability density $\tilde f_{0, R}$, evolving trajectories $(Y_i(S), V_i(S))_{i = 1}^N$ on $S \in [0, \widetilde T_R]$ with rescaled factorial correlation functions $\widetilde F_k^{\eps, R}(S, Y_k, V_k)$. Define the physical coordinates
\begin{equation}\label{eq:micro-rescale}
X_i(t) := \Lambda R\, Y_i\big((\Lambda R)^{-1} t\big), \qquad v_i(t) := V_i\big((\Lambda R)^{-1} t\big), \qquad t \in [0, T].
\end{equation}
Because $\nabla\tilde\Phi_R(q) = \Lambda R (\nabla\Phi_R)(\Lambda R q)$, differentiation gives $\dot X_i(t) = v_i(t)$ and
\[
\dot v_i(t) = \frac{1}{\Lambda R} \dot V_i\big((\Lambda R)^{-1} t\big) = -\frac{1}{\Lambda R \eps} \sum_{j \neq i} \Lambda R (\nabla\Phi_R)\!\left(\frac{\Lambda R(Y_i - Y_j)}{\eps}\right) = -\frac{1}{\eps} \sum_{j \neq i} (\nabla\Phi_R)\!\left(\frac{X_i(t) - X_j(t)}{\eps}\right),
\]
which is identically~\eqref{eq:newton-intro}. Moreover, $|Y_i - Y_j| \ge \eps \iff |X_i - X_j| \ge \Lambda R \eps$, $\tilde f_{0, R}(Y, v)\dd Y\dd v = f_0(X, v)\dd X\dd v$, and the activity $\mu = \eps^{-2}$ is completely unmodified. Comparing~\eqref{eq:factorial-marginal} with~\cite[Eq.~(1.11)]{DJW2026} yields $F_k^{\eps, R}(t, X_k, V_k) = (\Lambda R)^{-3k} \widetilde F_k^{\eps, R}((\Lambda R)^{-1} t, (\Lambda R)^{-1} X_k, V_k)$. Changing variables $Y_k = (\Lambda R)^{-1} X_k$ (Jacobian $(\Lambda R)^{-3k}$) gives the exact $L^1$ isometry
\begin{equation}\label{eq:L1-isometry}
\begin{aligned}
&\big\| F_k^{\eps, R}(t) - g_R(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \\
&\qquad = \big\| \widetilde F_k^{\eps, R}((\Lambda R)^{-1} t) - \tilde g_R((\Lambda R)^{-1} t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}
\end{aligned}
\end{equation}
for every $t \in [0, T]$ and every integer $k \ge 1$.

\emph{Step 3: Application of~\cite[Theorem~1.8]{DJW2026}, diagonal threshold $\eps_*(R)$, and empirical observables.}
By Step~1, at each fixed $R \ge R_1$, Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} furnishes a universal exponent $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(3, C^0_\Phi) > 0$ (independent of $R$, and independent of $p$ whenever $C^0_\Phi$ is fixed independently of $p$, as for the universal cutoff $\chi_0$ with $C^0_\Phi = 3$) and a threshold $\eps_0(R) > 0$ such that for every $0 < \eps \le \eps_0(R)$ and every integer $1 \le k \le |\log\eps|$,
\begin{equation}\label{eq:djw-bound}
\sup_{0 \le t \le T} \big\| F_k^{\eps, R}(t) - g_R(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \eps^{\theta_{\mathrm{DJW}}}.
\end{equation}
Set $\eps_*(R) := \min\big(\eps_0(R),\, (\Lambda R)^{-4}\big) > 0$ on $[R_1, \infty)$ (noting $(\Lambda R)^3 \eps_*(R) \le (\Lambda R)^{-1} \to 0$ as $R \to \infty$). By the triangle inequality and the $L^1$ tensor-power telescoping bound $\|g_R(t)^{\otimes k} - f(t)^{\otimes k}\|_{L^1} \le k \|g_R(t) - f(t)\|_{L^1}$ (valid since both are probability densities), for all $0 < \eps \le \eps_*(R)$ and all $1 \le k \le |\log\eps|$,
\[
\sup_{0 \le t \le T} \big\| F_k^{\eps, R}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \eps^{\theta_{\mathrm{DJW}}} + k \sup_{0 \le t \le T} \|g_R(t) - f(t)\|_{L^1(\R^3 \times \R^3)}.
\]
By Theorem~\ref{thm:cutoff-stability}(iii), the right-hand side vanishes as $(\eps, R) \to (0, \infty)$ with $0 < \eps \le \eps_*(R)$ for every fixed $k \ge 1$ and along any growing $1 \le k \le K(\eps, R) \le |\log\eps|$ with $K(\eps, R) \sup_{[0, T]} \|g_R - f\|_{L^1} \to 0$, proving~(i).

Finally, from the grand-canonical formula~\eqref{eq:gc-law}--\eqref{eq:factorial-marginal}, the inequality $\mathbf{1}_{D^{\Lambda R\eps}_{1+n}}(z_1, z_{2:1+n}) \le \mathbf{1}_{D^{\Lambda R\eps}_n}(z_{2:1+n})$ gives $0 \le F_1^{\eps, R}(0, z) \le f_0(z)$ pointwise, and conservation of particle number $N$ gives $\iint F_1^{\eps, R}(t, z)\dd z = \iint F_1^{\eps, R}(0, z)\dd z \le \iint f_0(z)\dd z = 1$. Expanding the mean square error of $\eps^2 \sum_{i=1}^N a(z_i(t)) - \iint a(z) f(t, z)\dd z$ via~\eqref{eq:factorial-marginal} for $k = 1, 2$ yields
\begin{align*}
&\sup_{0 \le t \le T} \E\!\left[\left(\eps^2 \sum_{i=1}^N a(z_i(t)) - \iint a(z) f(t, z)\dd z\right)^2\right] \\
&\quad \le \|a\|_\infty^2 \left(\sup_{0 \le t \le T} \|F_2^{\eps, R}(t) - f(t)^{\otimes 2}\|_{L^1} + 2\sup_{0 \le t \le T} \|F_1^{\eps, R}(t) - f(t)\|_{L^1} + \eps^2\right) \to 0,
\end{align*}
and Chebyshev's inequality proves~(ii).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global-kinetic}(b) (Global near-vacuum flows for all \texorpdfstring{$p > 2$}{p > 2})}

\begin{proof}[Proof of Theorem~\ref{thm:global-kinetic}(b)]
By Proposition~\ref{prop:product-kernel}, the exact inverse-power cross-section $B_p$ has $s_p = 1/p \in (0, 1/2) \subset (0, 1)$ and $\gamma_p + 2 s_p = 1 - 2/p \in (0, 1) \subset (0, 2)$, satisfying all kernel hypotheses of Chaturvedi~\cite[Section~1, p.~2]{Chaturvedi2021}. Applying~\cite[Theorem~1.1]{Chaturvedi2021} on $[0, T + 1)$ with $\delta := \min\big\{\frac{1 - s_p}{4},\, \frac{1}{10},\, \frac{\gamma_p + 2 s_p}{8}\big\}$ yields a global nonnegative solution $f$ of~\eqref{eq:noncutoff-intro} on $[0, \infty) \times \R^3 \times \R^3$ such that the exponentially weighted unknown $h(t, x, v) := e^{d(t)(1 + |v|^2)} f(t, x, v)$ (with $d(t) := d_0(1 + (1 + t)^{-\delta}) > d_0$) belongs to $E_{T + 1} \cap C^0([0, T]; Y_{x, v})$ and is unique in the energy space $E_{T + 1}^4 \cap C^0([0, T + 1); Y_{x, v}^4)$ of~\cite[Theorem~1.1]{Chaturvedi2021} for every $T > 0$, where $E_{T + 1}$ controls $\sum_{|\alpha|+|\beta| \le 10} \|\vbr{x - (t+1)v}^2 \partial_x^\alpha \partial_v^\beta h\|_{L^\infty([0, T + 1]; L^2_{x,v})}$.

Fix $T > 0$ and pick $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < d_0$. By Sobolev embedding $H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow L^\infty(\R^3_x \times \R^3_v)$, every derivative $\partial_x^\alpha \partial_v^\beta h$ of order $|\alpha| + |\beta| \le 6$ is bounded and continuous on $[0, T] \times \R^6$. Since $d(t) > d_0 > 2\beta + \delta_0$, it follows that $\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu f(t)\|_{\infty, 2\beta + \delta_0} < \infty$, $\nabla_x f \in C^0([0, T] \times \R^6)$ with $\|\nabla_x f_0\|_{\infty, 2\beta} < \infty$, and by Lemma~\ref{lem:Qnc-bilinear} (and dominated convergence via Proposition~\ref{prop:consistency}), $\Qnc(f, f)$ is continuous on $[0, T] \times \R^6$; hence $\partial_t f = -v\cdot\nabla_x f + \Qnc(f, f)$ is continuous and $f \in C^1([0, T] \times \R^6)$. At $t = 0$, note that $\vbr{x}^2 \le 2\vbr{x - v}^2 \vbr{v}^2$, where the extra factor $\vbr{v}^2$ (and any polynomial factors from $\partial_v^\beta$) are absorbed by the Gaussian gap $d_0 > 2\beta$, so both $u_0(x, v) := \vbr{x}^2 e^{2\beta |v|^2} f_{\mathrm{in}}(x, v)$ and $u_1(x, v) := \vbr{x}^2 e^{2\beta |v|^2} \nabla_x f_{\mathrm{in}}(x, v)$ belong to $H^2(\R^3_x; H^2(\R^3_v))$ (in fact $H^4(\R^6)$). Applying the local Sobolev embedding $H^2(B(k, \sqrt{3}); H^2(\R^3_v)) \hookrightarrow L^\infty(B(k, \sqrt{3}) \times \R^3_v)$ on each lattice ball $B(k, \sqrt{3})$ ($k \in \Z^3$), dividing by $\inf_{x \in B(k, \sqrt{3})} \vbr{x}^2 \asymp \vbr{k}^2$, and using finite ball overlap together with Cauchy--Schwarz against $\sum_{k \in \Z^3} \vbr{k}^{-4} < \infty$ yields $\|f_{\mathrm{in}}\|_{\Bol_{2\beta}} + \|\nabla_x f_{\mathrm{in}}\|_{\Bol_{2\beta}} < \infty$. Similarly, on $[0, T]$, $\sup_{t \in [0, T]} \iint \vbr{v}^2 f(t, x, v)\dd x\dd v < \infty$, and multiplying~\eqref{eq:noncutoff-intro} by $\zeta(x/\tilde R)$ (using $\int \Qnc(f, f)\dd v = \lim_{R \to \infty} \int Q_R(f, f)\dd v = 0$ via Proposition~\ref{prop:consistency} and dominated convergence) gives exact mass conservation $\iint f(t, x, v)\dd x\dd v = M_0 := \iint f_{\mathrm{in}}\dd x\dd v > 0$ for all $t \in [0, T]$.

Now rescale to unit total mass by setting
\[
\hat f(s, y, v) := M_0^{1/2} f\big(M_0^{1/2} s,\; M_0^{1/2} y,\; v\big), \qquad (s, y, v) \in [0, M_0^{-1/2} T] \times \R^3 \times \R^3.
\]
Direct computation shows $\iint \hat f(s, y, v)\dd y\dd v = M_0^{-1} \iint f\dd x\dd v = 1$ and $(\partial_s + v\cdot\nabla_y)\hat f = M_0(\partial_t + v\cdot\nabla_x) f = M_0 \Qnc(f, f) = \Qnc(\hat f, \hat f)$, and $\hat f$ inherits all hypotheses of Theorem~\ref{thm:noncutoff-newton} on $[0, M_0^{-1/2} T]$. Under the microscopic coordinate map $x_i(t) = M_0^{1/2} y_i(M_0^{-1/2} t)$, $v_i(t) = \tilde v_i(M_0^{-1/2} t)$, and $\tilde\eps := M_0^{-1/2} \eps$, the Newtonian system~\eqref{eq:newton-intro} with interaction scale $\eps$, exclusion $|x_i - x_j| \ge \Lambda R \eps$, initial probability density $M_0^{-1} f_{\mathrm{in}}$, and activity $\mu = M_0 \eps^{-2} = \tilde\eps^{-2}$ maps identically to the unit-mass system of Theorem~\ref{thm:noncutoff-newton} with scale $\tilde\eps$ and initial probability density $\hat f(0)$, with exact marginal relation $F_k^{\eps, R}(t, X_k, V_k) = M_0^{-3k/2} \hat F_k^{\tilde\eps, R}(M_0^{-1/2} t, M_0^{-1/2} X_k, V_k)$, whence $M_0^k F_k^{\eps, R}(t, X_k, V_k) = M_0^{-k/2} \hat F_k^{\tilde\eps, R}(M_0^{-1/2} t, M_0^{-1/2} X_k, V_k)$ while $f(t, X_k, V_k)^{\otimes k} = M_0^{-k/2} \hat f(M_0^{-1/2} t, M_0^{-1/2} X_k, V_k)^{\otimes k}$. Changing variables $Y_k = M_0^{-1/2} X_k$ ($\dd X_k = M_0^{3k/2}\dd Y_k$) gives
\[
\big\|M_0^k F_k^{\eps, R}(t) - f(t)^{\otimes k}\big\|_{L^1} = M_0^k \big\|\hat F_k^{\tilde\eps, R}(M_0^{-1/2} t) - \hat f(M_0^{-1/2} t)^{\otimes k}\big\|_{L^1},
\]
and applying Theorem~\ref{thm:noncutoff-newton}(i) to $\hat f$ on $[0, M_0^{-1/2} T]$ (letting $\tilde R_1 \ge 1$ be its cutoff threshold and setting $\tilde\eps_*(R) := M_0^{1/2} \eps_*(R)$ on $[\tilde R_1, \infty)$) yields~\eqref{eq:thm-global-vac}. Moreover, for any $a \in C^\infty_c(\R^3 \times \R^3; \R)$, setting $\hat a(y, v) := a(M_0^{1/2} y, v)$ gives
\begin{align*}
\eps^2 \sum_{i = 1}^N a\big(z_i(t)\big) &= M_0\,\tilde\eps^2 \sum_{i = 1}^N \hat a\big(y_i(M_0^{-1/2} t),\, \tilde v_i(M_0^{-1/2} t)\big), \\
\iint_{\R^3 \times \R^3} a(z) f(t, z)\dd z &= M_0 \iint_{\R^3 \times \R^3} \hat a(y, v) \hat f(M_0^{-1/2} t, y, v)\dd y\dd v,
\end{align*}
so Theorem~\ref{thm:noncutoff-newton}(ii) immediately yields the uniform-in-$t$ empirical-observable convergence in probability.
\end{proof}

\section{Expanding-ball spatial localization and global near-Maxwellian flows}\label{sec:localization}

Non-cutoff Boltzmann solutions relaxing to the normalized global Maxwellian equilibrium $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ as $|x| \to \infty$ carry infinite total mass on $\R^3 \times \R^3$, so they cannot be fed directly into the finite-mass grand-canonical ensemble~\eqref{eq:gc-law}. In this section we build a general expanding-ball spatial localization and exact Newtonian rescaling bridge (Proposition~\ref{prop:localization}) valid simultaneously for unscaled kinetic flows ($\sigma = 0$, $\Kn = 1$) and diffusive hydrodynamic flows ($\sigma = 1$, $\Kn \in (0, 1]$), relying exclusively on Theorem~\ref{thm:cutoff-res}, Lemma~\ref{lem:Qnc-bilinear}, and Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026}. We then establish a regularity bridge (Lemma~\ref{lem:H7-to-loc}) and a local nonnegative $H^7_\ell(\R^6)$ construction and top-order energy-testing lemma (Lemma~\ref{lem:local-H7-nonneg}) valid for every $p > 2$, $\ell > \frac{3}{2} + 1 - \frac{2}{p}$, and $\Kn \in (0, 1]$, and prove Theorem~\ref{thm:global-kinetic}(a).

Throughout Sections~\ref{sec:localization} and~\ref{sec:nsf}, fix $p > 2$ and an admissible cutoff $\chi$ satisfying Assumption~\ref{ass:cutoff} (with support parameter $\Lambda \ge 2$ and boundary exponent $C^0_\Phi \ge 3$). For $\beta, \delta_0 > 0$ and $T > 0$, recall the linearly decreasing Gaussian exponent
\begin{equation}\label{eq:sec5-gamma}
\gamma(t) := 2\beta + \frac{\delta_0}{2} - \frac{\delta_0}{4 T} t \in \left[2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2}\right], \qquad t \in [0, T].
\end{equation}

\subsection{Expanding-ball spatial localization and exact \texorpdfstring{$\Lambda R$}{Lambda R}-rescaling}\label{subsec:localization-bridge}

Fix a smooth radial cutoff $\zeta \in C^\infty_c(\R^3)$ such that $0 \le \zeta \le 1$, $\zeta(x) = 1$ for $|x| \le 1$, and $\zeta(x) = 0$ for $|x| \ge 2$. For each spatial radius $\Rball \ge 1$, set $\zeta_{\Rball}(x) := \zeta(x/\Rball)$, so that $\supp(\zeta_{\Rball}) \subset B_{2\Rball}$, $\zeta_{\Rball} \equiv 1$ on $B_{\Rball}$, and $\|\nabla_x \zeta_{\Rball}\|_\infty \le C_\zeta / \Rball$ with $C_\zeta := \|\nabla \zeta\|_\infty$.

For $\sigma \in \{0, 1\}$, $\Kn > 0$, and $T > 0$, consider a nonnegative classical solution $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ of the scaled non-cutoff Boltzmann equation
\begin{equation}\label{eq:boltz-scaled}
\partial_t F^{\Kn} + \Kn^{-\sigma} v \cdot \nabla_x F^{\Kn} = \Kn^{-(1 + \sigma)} \Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, T] \times \R^3 \times \R^3.
\end{equation}
Define the spatially localized profile and its total mass by
\begin{equation}\label{eq:Ftilde-Rball-def}
\widetilde F_{\Rball}(t, x, v) := \zeta_{\Rball}(x) F^{\Kn}(t, x, v), \qquad M_{\Kn, \Rball} := \iint_{\R^3 \times \R^3} \zeta_{\Rball}(x) F^{\Kn}(0, x, v)\dd x\dd v.
\end{equation}
Because $\Qnc$ acts solely in the velocity variable and is bilinear, $\Qnc(\widetilde F_{\Rball}, \widetilde F_{\Rball}) = \zeta_{\Rball}^2 \Qnc(F^{\Kn}, F^{\Kn})$. Multiplying~\eqref{eq:boltz-scaled} by $\zeta_{\Rball}(x)$ therefore shows that $\widetilde F_{\Rball}$ satisfies the forced non-cutoff equation
\begin{equation}\label{eq:Ftilde-Rball-pde}
\partial_t \widetilde F_{\Rball} + \Kn^{-\sigma} v \cdot \nabla_x \widetilde F_{\Rball} = \Kn^{-(1 + \sigma)} \Qnc(\widetilde F_{\Rball}, \widetilde F_{\Rball}) + \Res_{\Rball}^{(\sigma)},
\end{equation}
with explicit localization residual
\begin{equation}\label{eq:Res-Rball-def}
\begin{aligned}
\Res_{\Rball}^{(\sigma)}(t, x, v) &:= \Kn^{-(1 + \sigma)} \zeta_{\Rball}(x)\big(1 - \zeta_{\Rball}(x)\big)\,\Qnc(F^{\Kn}, F^{\Kn})(t, x, v) \\
&\quad + \Kn^{-\sigma} \big(v \cdot \nabla_x \zeta_{\Rball}(x)\big) F^{\Kn}(t, x, v).
\end{aligned}
\end{equation}

\begin{proposition}[Expanding-ball localization, cutoff approximation, and Newtonian rescaling]\label{prop:localization}
Let $p > 2$, let $\chi$ satisfy Assumption~\ref{ass:cutoff}, and let $\sigma \in \{0, 1\}$, $\Kn > 0$, $T > 0$, and $\beta, \delta_0 > 0$ satisfy $2\beta + \delta_0 < \frac{1}{4}$. Suppose $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ is a nonnegative solution of~\eqref{eq:boltz-scaled} satisfying:
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform weighted $C^1_v$ regularity:}
\begin{equation}\label{eq:loc-hyp-C1v}
\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F < \infty, \qquad \|\nabla_x F^{\Kn}(0)\|_{\infty, 2\beta + \delta_0} < \infty;
\end{equation}
\item \emph{Uniform asymptotic relaxation to $M$:}
\begin{equation}\label{eq:loc-hyp-asymp}
\lim_{\Rball \to \infty} \sup_{t \in [0, T]} \sup_{|x| \ge \Rball} \sum_{|\nu| \le 1} \sup_{v \in \R^3} e^{(2\beta + \delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - M(v)\big)\big| = 0;
\end{equation}
\item \emph{Positive localized mass:} $M_{\Kn, \Rball} > 0$ for all $\Rball \ge 1$.
\end{enumerate}
Then the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform residual decay:} For every $\Rball \ge 1$, $\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$, and
\begin{equation}\label{eq:Res-Rball-vanish}
\lim_{\Rball \to \infty} \sup_{t \in [0, T]} \|\Res_{\Rball}^{(\sigma)}(t)\|_{\infty, \gamma(t)} = 0.
\end{equation}
\item \emph{Cutoff-removal Boltzmann approximation:} There exist constants $C(\Kn, T) < \infty$ (depending on $\Kn, T, p, \chi, \beta, \delta_0, M_F$, but completely independent of $\Rball$ and $R$), $\Rball_0 = \Rball_0(\Kn, T) \ge 1$, and $R_0 = R_0(\Kn, T) \ge 1$ such that for every $\Rball \ge \Rball_0$ and every $R \ge R_0$, the truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:gRR-pde}
\partial_t g_{R, \Rball} + \Kn^{-\sigma} v \cdot \nabla_x g_{R, \Rball} = \Kn^{-(1 + \sigma)} Q_R(g_{R, \Rball}, g_{R, \Rball}), \qquad g_{R, \Rball}(0, x, v) = \zeta_{\Rball}(x) F^{\Kn}(0, x, v),
\end{equation}
admits a unique nonnegative classical solution $g_{R, \Rball} \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying $\sup_{t \in [0, T]} \|g_{R, \Rball}(t)\|_{\infty, \gamma(t)} \le 2 M_F$, $\sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}(t, x, v)\dd x\dd v < \infty$, exact mass and kinetic energy conservation
\begin{equation}\label{eq:gRR-cons}
\iint_{\R^3 \times \R^3} g_{R, \Rball}(t)\dd x\dd v = M_{\Kn, \Rball}, \qquad \iint_{\R^3 \times \R^3} |v|^2 g_{R, \Rball}(t)\dd x\dd v = \iint_{\R^3 \times \R^3} |v|^2 \zeta_{\Rball} F^{\Kn}(0)\dd x\dd v,
\end{equation}
and the quantitative approximation bound
\begin{equation}\label{eq:gRR-err}
\sup_{t \in [0, T]} \|g_{R, \Rball}(t) - \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0/4} \le C(\Kn, T) \left( R^{2 - p} + \sup_{t \in [0, T]} \|\Res_{\Rball}^{(\sigma)}(t)\|_{\infty, \gamma(t)} \right).
\end{equation}
\item \emph{Exact Newtonian rescaling, uniform marginal convergence, and energy-weighted one-particle convergence:} Fix $(\Kn, \Rball, R)$ as in~(2), and define
\begin{equation}\label{eq:loc-rescaling}
\begin{aligned}
L &:= \frac{1}{\Lambda R}\sqrt{\frac{\Kn}{M_{\Kn, \Rball}}}, & y &:= L x, \\
s_{\mathrm{kin}} &:= L \Kn^{-\sigma} t, & \hat g(s_{\mathrm{kin}}, y, v) &:= \frac{1}{M_{\Kn, \Rball} L^3} g_{R, \Rball}(t, x, v).
\end{aligned}
\end{equation}
For each $\eps > 0$, set $\tilde\eps := \Lambda R L \eps = \eps \sqrt{\Kn / M_{\Kn, \Rball}}$, and consider the Newtonian particle system~\eqref{eq:newton-intro} with truncated pair potential $\phi_R(|x|/\eps)$ (range $\Lambda R \eps$), started from the grand-canonical law~\eqref{eq:gc-law} with initial probability density $f_{0, \Rball} := M_{\Kn, \Rball}^{-1} \zeta_{\Rball} F^{\Kn}(0)$, initial exclusion $|x_i - x_j| \ge \Lambda R \eps$, and activity
\begin{equation}\label{eq:loc-activity}
\mu_{\Kn, \Rball, \eps} := \frac{M_{\Kn, \Rball}}{\Kn\,\eps^2}.
\end{equation}
Let $F_k^{(\Rball)}(t, X_k, V_k) := M_{\Kn, \Rball}^k F_k^{\eps, R}(\Kn^{-\sigma} t, X_k, V_k)$ ($k \ge 1$) be its density-normalized $k$-particle factorial marginal evaluated at kinetic time $t_{\mathrm{kin}} = \Kn^{-\sigma} t$, characterized for bounded measurable $a$ on $(\R^3 \times \R^3)^k$ by
\begin{equation}\label{eq:loc-Fk-def}
\int_{(\R^3 \times \R^3)^k} a(Z_k)\, F_k^{(\Rball)}(t, Z_k)\dd Z_k = (\Kn\,\eps^2)^k\,\E\Bigg[\sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(\Kn^{-\sigma} t), \dots, z_{i_k}(\Kn^{-\sigma} t)\big)\Bigg].
\end{equation}
Then $F_k^{(\Rball)}(t, X_k, V_k) = M_{\Kn, \Rball}^k L^{3k} \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}, L X_k, V_k)$, where $\hat F_k^{\tilde\eps}$ is the rescaled correlation function of~\cite[Definition~1.3]{DJW2026} for the unit-range potential $\tilde\Phi_R(q) := \phi_R(\Lambda R |q|)$ and initial probability density $\hat g(0)$. Consequently, there exist a universal exponent $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(3, C^0_\Phi) > 0$ and a threshold $\eps_0(\Kn, \Rball, R, T) > 0$ such that for every $0 < \eps \le \eps_0(\Kn, \Rball, R, T)$ and every integer $1 \le k \le |\log\tilde\eps|$,
\begin{equation}\label{eq:loc-Fk-L1}
\begin{aligned}
&\sup_{t \in [0, T]} \big\| F_k^{(\Rball)}(t) - g_{R, \Rball}(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \\
&\quad = M_{\Kn, \Rball}^k \sup_{s_{\mathrm{kin}} \in [0, L T / \Kn^\sigma]} \big\| \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}
\le M_{\Kn, \Rball}^k \tilde\eps^{\theta_{\mathrm{DJW}}}.
\end{aligned}
\end{equation}
Moreover, the one-particle marginal satisfies the energy-weighted $L^1$ convergence
\begin{equation}\label{eq:loc-F1-weighted}
\lim_{\eps \downarrow 0} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(\Rball)}(t, x, v) - g_{R, \Rball}(t, x, v)\big|\dd x\dd v = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Proof of~(1).}
Since $\zeta_{\Rball}(x)$ depends only on $x$ and $0 \le \zeta_{\Rball} \le 1$, differentiating $\widetilde F_{\Rball} = \zeta_{\Rball} F^{\Kn}$ in $v$ yields $\sup_{t \in [0, T]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$ uniformly in $\Rball \ge 1$. For the transport cutoff error in~\eqref{eq:Res-Rball-def}, since $\gamma(t) \le 2\beta + \frac{\delta_0}{2}$ on $[0, T]$, we have $|v| e^{(\gamma(t) - 2\beta - \delta_0)|v|^2} \le |v| e^{-\frac{\delta_0}{2}|v|^2} \le C(\delta_0)$, whence
\begin{equation}\label{eq:loc-Res-trans}
\sup_{t \in [0, T]} \big\|\Kn^{-\sigma} (v \cdot \nabla_x \zeta_{\Rball}) F^{\Kn}(t)\big\|_{\infty, \gamma(t)} \le \frac{C_\zeta C(\delta_0) M_F}{\Kn^\sigma \Rball} \xrightarrow{\;\Rball \to \infty\;} 0.
\end{equation}
For the annulus collision error in~\eqref{eq:Res-Rball-def}, set $\eta^{\Kn} := F^{\Kn} - M$. Because $\Qnc(M, M) = 0$ and $\Qnc$ is bilinear,
\[
\Qnc(F^{\Kn}, F^{\Kn}) = \Qnc(M, \eta^{\Kn}) + \Qnc(\eta^{\Kn}, M) + \Qnc(\eta^{\Kn}, \eta^{\Kn}).
\]
Since $2\beta + \delta_0 < \frac{1}{4}$, the global Maxwellian $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ satisfies $\|M\|_{C^1_{v, 2\beta + \delta_0}} \le C_{\beta, \delta_0} < \infty$. Because $\gamma(t) + \frac{\delta_0}{2} \le 2\beta + \delta_0$ on $[0, T]$ and $\zeta_{\Rball}(x)(1 - \zeta_{\Rball}(x))$ is supported in the annulus $\Rball \le |x| \le 2\Rball$ and bounded by $\frac{1}{4}$, applying Lemma~\ref{lem:Qnc-bilinear} (with $\tilde\delta_0 = \frac{\delta_0}{2}$) pointwise in $(t, x)$ over $\Rball \le |x| \le 2\Rball$ yields
\begin{align*}
&\sup_{t \in [0, T]} \left\| \Kn^{-(1 + \sigma)} \zeta_{\Rball}(1 - \zeta_{\Rball}) \Qnc(F^{\Kn}, F^{\Kn})(t) \right\|_{\infty, \gamma(t)} \\
&\quad \le \frac{C_{\mathrm{nc}}}{4 \Kn^{1 + \sigma}} \big(2 C_{\beta, \delta_0} + M_F + C_{\beta, \delta_0}\big) \sup_{t \in [0, T]} \sup_{|x| \ge \Rball} \|\eta^{\Kn}(t, x, \cdot)\|_{C^1_{v, 2\beta + \delta_0}} \xrightarrow{\;\Rball \to \infty\;} 0
\end{align*}
by~\eqref{eq:loc-hyp-asymp}. Combining this with~\eqref{eq:loc-Res-trans} proves~\eqref{eq:Res-Rball-vanish}.

\medskip
\noindent\emph{Step 2: Proof of~(2).}
Pass to the kinetic time variable $\tau := \Kn^{-\sigma} t \in [0, \tau_{\max}]$ with $\tau_{\max} := T / \Kn^\sigma$. Setting $\widetilde F_{\Rball}^{\mathrm{kin}}(\tau, x, v) := \widetilde F_{\Rball}(\Kn^\sigma \tau, x, v)$ and $g_{R, \Rball}^{\mathrm{kin}}(\tau, x, v) := g_{R, \Rball}(\Kn^\sigma \tau, x, v)$, equations~\eqref{eq:Ftilde-Rball-pde} and~\eqref{eq:gRR-pde} take the exact canonical form of Theorem~\ref{thm:cutoff-res}:
\begin{align*}
(\partial_\tau + v \cdot \nabla_x) \widetilde F_{\Rball}^{\mathrm{kin}} &= \omega\, \Qnc(\widetilde F_{\Rball}^{\mathrm{kin}}, \widetilde F_{\Rball}^{\mathrm{kin}}) + \Kn^\sigma \Res_{\Rball}^{(\sigma)}(\Kn^\sigma \tau, x, v), \\
(\partial_\tau + v \cdot \nabla_x) g_{R, \Rball}^{\mathrm{kin}} &= \omega\, Q_R(g_{R, \Rball}^{\mathrm{kin}}, g_{R, \Rball}^{\mathrm{kin}}), \qquad g_{R, \Rball}^{\mathrm{kin}}|_{\tau = 0} = \zeta_{\Rball} F^{\Kn}(0),
\end{align*}
with $\omega := \Kn^{-1}$ and linearly decreasing exponent $\gamma^{\mathrm{kin}}(\tau) = 2\beta + \frac{\delta_0}{2} - \frac{\delta_0}{4\tau_{\max}} \tau = \gamma(t)$. By~(1), the uniform bound $\sup_{\tau \in [0, \tau_{\max}]} \sum_{|\nu| \le 1} \|\partial_v^\nu \widetilde F_{\Rball}^{\mathrm{kin}}(\tau)\|_{\infty, 2\beta + \delta_0} \le M_F$ is independent of $\Rball$, while $\sup_{\tau \in [0, \tau_{\max}]} \|\Kn^\sigma \Res_{\Rball}^{(\sigma)}(\Kn^\sigma \tau)\|_{\infty, \gamma^{\mathrm{kin}}(\tau)} \to 0$ as $\Rball \to \infty$. Moreover, because $\zeta_{\Rball} F^{\Kn}(0)$ is supported in $B_{2\Rball}$ (intersecting only finitely many unit-lattice balls) and obeys~\eqref{eq:loc-hyp-C1v}, we have
\[
\|\zeta_{\Rball} F^{\Kn}(0)\|_{\Bol_{2\beta}} + \|\nabla_x(\zeta_{\Rball} F^{\Kn}(0))\|_{\Bol_{2\beta}} < \infty.
\]
Applying Theorem~\ref{thm:cutoff-res} on $[0, \tau_{\max}]$ with rate $\omega = \Kn^{-1}$ (whose constants $\Lambda_*^{\mathrm{eff}}, C_R$ depend only on $p, \chi, \beta, \delta_0, \Kn, T, M_F$, and are completely independent of $\Rball$ and $R$) yields $\Rball_0(\Kn, T) \ge 1$ and $R_0(\Kn, T) \ge 1$ such that for all $\Rball \ge \Rball_0$ and $R \ge R_0$, condition~\eqref{eq:small-total-err} holds and~\eqref{eq:gRR-pde} admits a unique nonnegative classical solution $g_{R, \Rball} \in C^1([0, T] \times \R^3 \times \R^3)$ obeying $\sup_{[0, T]} \|g_{R, \Rball}\|_{\infty, \gamma} \le 2 M_F$, $\sup_{[0, T]} \iint e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}\dd x\dd v < \infty$, \eqref{eq:gRR-cons}, and~\eqref{eq:gRR-err}.

\medskip
\noindent\emph{Step 3: Proof of~(3).}
Fix $(\Kn, \Rball, R)$ as in~(2) and define $L, y, s_{\mathrm{kin}}, \hat g$ by~\eqref{eq:loc-rescaling}. Changing variables $y = L x$ ($\dd y = L^3 \dd x$) gives $\iint \hat g(s_{\mathrm{kin}}, y, v)\dd y\dd v = M_{\Kn, \Rball}^{-1} \iint g_{R, \Rball}(t, x, v)\dd x\dd v = 1$. As verified in Section~\ref{sec:newton-derivation} (Step~1(b) of the proof of Theorem~\ref{thm:noncutoff-newton}), the unit-range potential $\tilde\Phi_R(q) := \phi_R(\Lambda R |q|)$ obeys $Q_R(h, h) = (\Lambda R)^2 Q_{\tilde\Phi_R}(h, h)$, so~\eqref{eq:gRR-pde} and $L^2 = \Kn / ((\Lambda R)^2 M_{\Kn, \Rball})$ yield
\begin{align*}
(\partial_{s_{\mathrm{kin}}} + v \cdot \nabla_y)\hat g(s_{\mathrm{kin}}, y, v)
&= \frac{\Kn^\sigma}{L} \big(\partial_t + \Kn^{-\sigma} v \cdot \nabla_x\big)\frac{g_{R, \Rball}(t, x, v)}{M_{\Kn, \Rball} L^3} \\
&= \frac{(\Lambda R)^2}{\Kn\, M_{\Kn, \Rball} L^4}\, Q_{\tilde\Phi_R}(g_{R, \Rball}, g_{R, \Rball})(t, x, v) \\
&= \frac{(\Lambda R)^2 M_{\Kn, \Rball} L^2}{\Kn}\, Q_{\tilde\Phi_R}(\hat g, \hat g)(s_{\mathrm{kin}}, y, v)
= Q_{\tilde\Phi_R}(\hat g, \hat g)(s_{\mathrm{kin}}, y, v)
\end{align*}
on $[0, s_{\max}]$ with $s_{\max} := L T / \Kn^\sigma$. Furthermore:
\begin{itemize}
\item By Assumption~\ref{ass:cutoff} (as verified in Section~\ref{sec:newton-derivation}), $\tilde\Phi_R$ satisfies~\cite[Assumptions~1.5--1.7]{DJW2026} with boundary exponent $C^0_\Phi \ge 3 = d$.
\item Since $\hat g(0, y, v) = (M_{\Kn, \Rball} L^3)^{-1} \zeta_{\Rball}(y/L) F^{\Kn}(0, y/L, v)$ is compactly supported in $y \in B_{2 L \Rball}$ and satisfies~\eqref{eq:loc-hyp-C1v}, both $\|\hat g(0)\|_{\Bol_{2\beta}}$ and $\|\nabla_y \hat g(0)\|_{\Bol_{2\beta}}$ are finite.
\item By~(2), $\sup_{s_{\mathrm{kin}} \in [0, s_{\max}]} \|\hat g(s_{\mathrm{kin}})\|_{\infty, 2\beta} \le 2 M_F / (M_{\Kn, \Rball} L^3) < \infty$.
\end{itemize}

Under the microscopic coordinate transformation $y_i(s_{\mathrm{kin}}) = L x_i(t_{\mathrm{kin}})$, $v_i(s_{\mathrm{kin}}) = v_i(t_{\mathrm{kin}})$, $s_{\mathrm{kin}} = L t_{\mathrm{kin}} = L \Kn^{-\sigma} t$, and $\tilde\eps = \Lambda R L \eps = \eps \sqrt{\Kn / M_{\Kn, \Rball}}$, using $\nabla\tilde\Phi_R(q) = \Lambda R (\nabla\Phi_R)(\Lambda R q)$ transforms the physical Newton equations~\eqref{eq:newton-intro} identically into
\[
\frac{\dd y_i}{\dd s_{\mathrm{kin}}} = v_i, \qquad \frac{\dd v_i}{\dd s_{\mathrm{kin}}} = -\frac{1}{\tilde\eps} \sum_{j \neq i} (\nabla\tilde\Phi_R)\!\left(\frac{y_i - y_j}{\tilde\eps}\right),
\]
the initial exclusion $|x_i - x_j| \ge \Lambda R \eps$ matches $|y_i - y_j| \ge \tilde\eps$, the initial probability density transforms as $f_{0, \Rball}(x, v)\dd x\dd v = \hat g(0, y, v)\dd y\dd v$, and the activity~\eqref{eq:loc-activity} matches $\mu_{\Kn, \Rball, \eps} = M_{\Kn, \Rball} / (\Kn\,\eps^2) = \tilde\eps^{-2}$ identically. Thus $\{(y_i(s_{\mathrm{kin}}), v_i(s_{\mathrm{kin}}))\}_{i = 1}^N$ is identically the grand-canonical Newtonian process of~\cite[Definitions~1.1 and~1.3]{DJW2026} with unit-range potential $\tilde\Phi_R$, scale $\tilde\eps$, and initial probability density $\hat g(0)$. Comparing~\eqref{eq:loc-Fk-def} with~\cite[Eq.~(1.11)]{DJW2026} via $\Kn\,\eps^2 = M_{\Kn, \Rball} \tilde\eps^2$ and $\dd X_k = L^{-3k} \dd Y_k$ yields $F_k^{(\Rball)}(t, X_k, V_k) = M_{\Kn, \Rball}^k L^{3k} \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}, L X_k, V_k)$. Changing variables $Y_k = L X_k$ in $L^1$ and applying~\cite[Theorem~1.8]{DJW2026} proves~\eqref{eq:loc-Fk-L1}.

Finally, to prove~\eqref{eq:loc-F1-weighted}, observe that both the initial exclusion $|y_i(0) - y_j(0)| \ge \tilde\eps$ (ensuring zero initial potential energy) and repulsiveness $\tilde\Phi_R \ge 0$ at all later times $s_{\mathrm{kin}} \ge 0$, together with conservation of total microscopic energy~\cite[Eq.~(1.3)]{DJW2026}, yield the kinetic-energy upper comparison
\[
\frac{1}{2} \sum_{i = 1}^N |v_i(s_{\mathrm{kin}})|^2 \le E_N\big(Y_N(s_{\mathrm{kin}}), V_N(s_{\mathrm{kin}})\big) = E_N\big(Y_N(0), V_N(0)\big) = \frac{1}{2} \sum_{i = 1}^N |v_i(0)|^2.
\]
Directly from the grand-canonical formula~\cite[Eqs.~(1.7)--(1.11)]{DJW2026}, the elementary indicator bound $\mathbf{1}_{D^0_{1 + n}}(z_1, z_{2:1+n}) \le \mathbf{1}_{D^0_n}(z_{2:1+n})$ yields the pointwise inequality $0 \le \hat F_1^{\tilde\eps}(0, y, v) \le \hat g(0, y, v)$. Taking expectations of the kinetic energy inequality, multiplying by $\tilde\eps^2$, and using conservation of kinetic energy~\eqref{eq:gRR-cons} for $\hat g$ gives, for every $s_{\mathrm{kin}} \in [0, s_{\max}]$,
\[
\iint_{\R^3 \times \R^3} |v|^2 \hat F_1^{\tilde\eps}(s_{\mathrm{kin}}, y, v)\dd y\dd v \le \iint_{\R^3 \times \R^3} |v|^2 \hat g(0, y, v)\dd y\dd v = \iint_{\R^3 \times \R^3} |v|^2 \hat g(s_{\mathrm{kin}}, y, v)\dd y\dd v.
\]
Splitting at $|v| \le V$ versus $|v| > V$ for any $V \ge 1$ yields
\begin{align*}
\iint_{|v| > V} |v|^2 \hat F_1^{\tilde\eps}(s_{\mathrm{kin}})\dd y\dd v
&\le \iint_{\R^3 \times \R^3} |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v - \iint_{|v| \le V} |v|^2 \hat F_1^{\tilde\eps}(s_{\mathrm{kin}})\dd y\dd v \\
&\le \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v + V^2 \big\|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1(\R^3 \times \R^3)},
\end{align*}
whence
\begin{align*}
&\iint_{\R^3 \times \R^3} (1 + |v|^2)\big|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big|\dd y\dd v \\
&\quad \le (1 + 2 V^2) \big\|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1} + 2 \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v.
\end{align*}
Since $\sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}(t, x, v)\dd x\dd v < \infty$ from~(2) implies
\begin{align*}
&\sup_{s_{\mathrm{kin}} \in [0, s_{\max}]} \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}}, y, v)\dd y\dd v \\
&\quad \le \frac{1}{M_{\Kn, \Rball}} \left(\sup_{|v| > V} |v|^2 e^{-\frac{\beta}{2}|v|^2}\right) \sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\beta}{2}|v|^2} g_{R, \Rball}(t)\dd x\dd v \xrightarrow{\;V \to \infty\;} 0,
\end{align*}
letting $\eps \downarrow 0$ via~\eqref{eq:loc-Fk-L1} (with $k = 1$), then sending $V \to \infty$, and scaling back by multiplying by $M_{\Kn, \Rball}$ proves~\eqref{eq:loc-F1-weighted}.
\end{proof}

\subsection{Weighted spaces, hemisphere-folded perturbative operators, and proof of Theorem~\ref{thm:global-kinetic}(a)}\label{subsec:global-maxwellian}

From this point through Section~\ref{sec:nsf}, we work with the weighted Sobolev and non-isotropic dissipation spaces of~\cite{AMUXY2012Soft, AMUXY2011Hard} and the hemisphere-folded (symmetrized) star-first bilinear collision operator $\Qncsym$ of Proposition~\ref{prop:product-kernel}:
\[
\Qncsym(f, g)(v) := \int_{\R^3} \int_{\Sphere^2} \widetilde B_p(|v - v_*|, \cos\theta)\,\big(f(v'_*) g(v') - f(v_*) g(v)\big)\dd\sigma\dd v_*,
\]
with $\widetilde B_p(r, \cos\theta) := r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta) = r^{\gamma_p}\big(b_p(\cos\theta) + b_p(-\cos\theta)\big)\mathbf{1}_{\cos\theta \ge 0}$, $s_p = \frac{1}{p} \in (0, \frac{1}{2})$, $\gamma_p = 1 - \frac{4}{p} \in (-1, 1)$, and $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1)$. For $W_\ell(v) := \vbr{v}^\ell$, $k \in \N_0$, and $\ell \in \R$, define the weighted Sobolev norms
\begin{align*}
\|h\|_{H^k_\ell(\R^6)}^2 &:= \sum_{|\alpha| + |\beta| \le k} \|W_\ell \partial_x^\alpha \partial_v^\beta h\|_{L^2(\R^6)}^2, \\
\|h\|_{B^k_\ell(\R^6)}^2 &:= \sum_{|\alpha| + |\beta| \le k} \int_{\R^3} |||W_\ell \partial_x^\alpha \partial_v^\beta h(x, \cdot)|||_{\Phi_{\gamma_p}}^2 \dd x,
\end{align*}
(note that for integer $k \ge 0$, $\|h\|_{H^k_\ell(\R^6)}$ is equivalent to $\|W_\ell h\|_{H^k(\R^6)}$ in~\cite{AMUXY2011Qual} since $W_\ell^{-1}\partial_v^\sigma W_\ell \in C^\infty_b(\R^3_v)$, with the equivalence constant absorbed into $\eps_0$), where $|||\cdot|||_{\Phi_{\gamma_p}}$ is the non-isotropic triple norm of~\cite[Eq.~(2.1)]{AMUXY2012Soft} and~\cite[Section~2]{AMUXY2011Hard} associated with the folded kernel $\widetilde B_p$:
\begin{equation}\label{eq:amuxy-triple-norm}
\begin{aligned}
|||h|||_{\Phi_{\gamma_p}}^2 &:= \iiint \widetilde B_p(|v - v_*|, \cos\theta)\, M(v_*)\big(h(v') - h(v)\big)^2 \dd\sigma\dd v_*\dd v \\
&\quad + \iiint \widetilde B_p(|v - v_*|, \cos\theta)\, h(v_*)^2\big(M(v')^{1/2} - M(v)^{1/2}\big)^2 \dd\sigma\dd v_*\dd v.
\end{aligned}
\end{equation}
Define the folded perturbative bilinear and linearized collision operators by
\begin{equation}\label{eq:Gamma-L-folded}
\Gamma_p(h_1, h_2) := M^{-1/2} \Qncsym(M^{1/2} h_1, M^{1/2} h_2), \qquad
L_{1, p} h := -\Gamma_p(M^{1/2}, h), \qquad
L_{2, p} h := -\Gamma_p(h, M^{1/2}),
\end{equation}
and $L_p := L_{1, p} + L_{2, p}$. Because folding the backward hemisphere exchanges $(v', v'_*) \leftrightarrow (v'_*, v')$, the full and folded operators agree identically on equal inputs ($\Qncsym(F, F) = \Qnc(F, F)$) and, by polarization, on their symmetric sum ($\Qncsym(F, G) + \Qncsym(G, F) = \Qnc(F, G) + \Qnc(G, F)$). Thus the total linearized operator $L_p$ and the nonlinear equation~\eqref{eq:boltz-scaled} for $F^{\Kn} = M + \Kn^\sigma M^{1/2} g^{\Kn}$ are unchanged, while $\Gamma_p$, $L_{1, p}$, $L_{2, p}$, and every mixed linear iteration match the exact star-first half-angle convention of~\cite{AMUXY2012Soft, AMUXY2011Hard, AMUXY2011Qual, JXZ2018}.

We first record the regularity bridge upgrading $L^\infty([0, T]; H^7_\ell(\R^6))$ solutions of~\eqref{eq:boltz-scaled} to classical $C^1([0, T] \times \R^3 \times \R^3)$ solutions satisfying the regularity and decay hypotheses of Proposition~\ref{prop:localization}.

\begin{lemma}[From weighted $H^7_\ell(\R^6)$ bounds to Proposition~\ref{prop:localization}]\label{lem:H7-to-loc}
Let $p > 2$, $\sigma \in \{0, 1\}$, $\Kn \in (0, 1]$, $T > 0$, and $\ell > \frac{3}{2} + 1 - \frac{2}{p}$. Suppose $F^{\Kn} = M + \Kn^\sigma M^{1/2} g^{\Kn}$ is a (not a priori nonnegative) distributional solution of~\eqref{eq:boltz-scaled} on $[0, T] \times \R^3 \times \R^3$ such that
\begin{equation}\label{eq:H7-hyp}
\|g^{\Kn}\|_{L^\infty([0, T];\, H^7_\ell(\R^6))} \le K_0 < \infty.
\end{equation}
Then $g^{\Kn}$ admits a unique representative in $C([0, T]; H^6(\R^6))$ obeying $\sup_{t \in [0, T]} \|g^{\Kn}(t)\|_{H^7_\ell(\R^6)} \le K_0$, $F^{\Kn}$ admits a unique classical representative $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$, and for every $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$:
\begin{enumerate}[label=(\arabic*)]
\item $F^{\Kn}$ satisfies hypothesis~\emph{(i)} of Proposition~\ref{prop:localization} (in fact with uniform weighted $C^2_v$ bound $\sup_{t \in [0, T]} \sum_{|\nu| \le 2} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F$, where $M_F$ depends only on $\beta, \delta_0, K_0$ and is independent of $\Kn \in (0, 1]$);
\item $F^{\Kn}$ satisfies the uniform-in-$t$ asymptotic equilibrium decay~\eqref{eq:loc-hyp-asymp} (even up to $|\nu| \le 2$);
\item if in addition $F^{\Kn}(0) \ge 0$ and $\inf_{x \in \R^3} \int_{\R^3} F^{\Kn}(0, x, v)\dd v > 0$ (the latter positive lower bound holds automatically whenever $\Kn^\sigma \|g^{\Kn}(0)\|_{H^7_\ell(\R^6)}$ is sufficiently small, while pointwise nonnegativity $F^{\Kn}(0) \ge 0$ is verified separately), then $M_{\Kn, \Rball} > 0$ for all $\Rball \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $g := g^{\Kn}$. Using~\eqref{eq:Gamma-L-folded} and $\Qncsym(F^{\Kn}, F^{\Kn}) = \Qnc(F^{\Kn}, F^{\Kn})$, equation~\eqref{eq:boltz-scaled} reads
\begin{equation}\label{eq:g-scaled-lem}
\partial_t g = -\Kn^{-\sigma} v \cdot \nabla_x g - \Kn^{-(1 + \sigma)} L_p g + \Kn^{-1} \Gamma_p(g, g).
\end{equation}
For any test function $\varphi \in \mathcal{S}(\R^6)$ with $\|\varphi\|_{H^1_1(\R^6)} \le 1$, Proposition~\ref{prop:product-kernel} and~\cite[Proposition~2.2]{AMUXY2012Soft} (applied to the folded kernel $\widetilde B_p$, noting that $\|W_1 \varphi\|_{H^1(\R^6)} \asymp \|\varphi\|_{H^1_1(\R^6)}$) give $\|\varphi\|_{B^0_0(\R^6)} \lesssim \|\varphi\|_{L^2(\R^3_x; H^{s_p}_{s_p + \gamma_p/2}(\R^3_v))} \lesssim \|\varphi\|_{H^1_1(\R^6)} \le 1$ (since $s_p < \frac{1}{2} < 1$ and $s_p + \frac{\gamma_p}{2} = \frac{1}{2} - \frac{1}{p} < \frac{1}{2} < 1$). Pairing~\eqref{eq:g-scaled-lem} with $\varphi$ at a.e.\ $t \in [0, T]$: by symmetry and nonnegativity of $L_p$ with Cauchy--Schwarz and~\cite[Proposition~2.1]{AMUXY2012Soft}, $|\langle L_p g, \varphi \rangle| \le \langle L_p g, g \rangle^{1/2} \langle L_p \varphi, \varphi \rangle^{1/2} \lesssim \|g\|_{B^0_0} \|\varphi\|_{B^0_0} \lesssim \|g\|_{H^1_1} \|\varphi\|_{H^1_1}$; by~\cite[Proposition~3.4]{AMUXY2012Soft} (equivalently~\cite[Proposition~2.3]{AMUXY2011Hard}, valid since $\gamma_p + 3 s_p = 1 - \frac{1}{p} > 0$, absorbing the extra minimum term of~\cite[Theorem~1.2]{AMUXY2012Soft} via~\cite[Proposition~2.2]{AMUXY2012Soft}) combined with~\cite[Proposition~2.2]{AMUXY2012Soft} and $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$,
\[
|\langle \Gamma_p(g, g), \varphi \rangle_{L^2(\R^6)}| \lesssim \|g\|_{L^\infty_x L^2_{s_p + \gamma_p/2}} \|g\|_{B^0_0} \|\varphi\|_{B^0_0} \lesssim \|g\|_{H^3_1(\R^6)}^2 \|\varphi\|_{H^1_1(\R^6)};
\]
and $|\langle v \cdot \nabla_x g, \varphi \rangle| \le \|g\|_{H^1_1} \|\varphi\|_{L^2}$. Hence
\[
\|\partial_t g\|_{L^\infty([0, T];\, H^{-1}_{-1}(\R^6))} \le C(\Kn, K_0) < \infty,
\]
where $H^{-1}_{-1}(\R^6) := (H^1_1(\R^6))^*$.

Consequently, $g$ admits a unique time-continuous representative in $C([0, T]; H^{-1}_{-1}(\R^6))$ (still denoted $g$), which is Lipschitz in $H^{-1}_{-1}(\R^6)$ with constant $C(\Kn, K_0)$. For every $t \in [0, T]$, choosing a sequence $t_m \to t$ from the full-measure subset where $\|g(t_m)\|_{H^7_\ell(\R^6)} \le K_0$, weak compactness in $H^7_\ell(\R^6)$ and weak lower semicontinuity of the $H^7_\ell(\R^6)$ norm imply $\|g(t)\|_{H^7_\ell(\R^6)} \le K_0$ at \emph{every} $t \in [0, T]$.

Now fix arbitrary $t_1, t_2 \in [0, T]$ and set $u := g(t_1) - g(t_2)$. For any velocity cutoff radius $V \ge 1$, pick $\chi_V(v) := \zeta(v/V)$ ($\chi_V \equiv 1$ on $B_V$, $\chi_V \equiv 0$ outside $B_{2V}$). Splitting $u = \chi_V u + (1 - \chi_V) u$ gives:
\begin{itemize}
\item On $|v| \ge V$: $\|(1 - \chi_V) u\|_{L^2(\R^6)} \le V^{-\ell} \|W_\ell u\|_{L^2(\R^6)} \le 2 K_0 V^{-\ell}$.
\item On $|v| \le 2V$: because multiplication by $\chi_V$ maps $H^1(\R^6) \to H^1_1(\R^6)$ with norm $\lesssim V$, duality and standard $H^1$--$H^{-1}$ interpolation give
\begin{align*}
\|\chi_V u\|_{L^2(\R^6)} &\le \|\chi_V u\|_{H^1(\R^6)}^{1/2} \|\chi_V u\|_{H^{-1}(\R^6)}^{1/2} \\
&\le C K_0^{1/2} V^{1/2} \|u\|_{H^{-1}_{-1}(\R^6)}^{1/2} \le C(\Kn, K_0) V^{1/2} |t_1 - t_2|^{1/2}.
\end{align*}
\end{itemize}
Optimizing $V = \max(1, |t_1 - t_2|^{-\frac{1}{2\ell + 1}})$ yields $\|g(t_1) - g(t_2)\|_{L^2(\R^6)} \le C'(\Kn, K_0) |t_1 - t_2|^{\frac{\ell}{2\ell + 1}}$. Interpolating $H^6(\R^6)$ between $L^2(\R^6)$ and $H^7(\R^6)$ then gives
\[
\|g(t_1) - g(t_2)\|_{H^6(\R^6)} \le \|g(t_1) - g(t_2)\|_{L^2(\R^6)}^{1/7} (2 K_0)^{6/7} \le C''(\Kn, K_0) |t_1 - t_2|^{\frac{\ell}{7(2\ell + 1)}},
\]
so $g \in C([0, T]; H^6(\R^6))$.

By Sobolev embedding $H^6(\R^6) \hookrightarrow C^2_b(\R^6)$ (since $6 > 3 + 2$), $g \in C([0, T]; C^2_b(\R^6))$ with $\sup_{t \in [0, T]} \|g(t)\|_{C^2_b(\R^6)} \le C K_0$. Since $2\beta + \delta_0 < \frac{1}{4}$, the weighted Gaussian factor
\[
e^{(2\beta + \delta_0)|v|^2} M(v)^{1/2} = (2\pi)^{-3/4} e^{-(\frac{1}{4} - 2\beta - \delta_0)|v|^2}
\]
is bounded together with all its $v$-derivatives. Leibniz's rule on $F^{\Kn} = M + \Kn^\sigma M^{1/2} g$ therefore gives both
\[
\sup_{t \in [0, T]} \sum_{|\nu| \le 2} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F(\beta, \delta_0, K_0)
\]
(independent of $\Kn \in (0, 1]$) and $\|\nabla_x F^{\Kn}(0)\|_{\infty, 2\beta + \delta_0} \le C(\beta, \delta_0) K_0 < \infty$, proving~(1).

To verify $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$, observe that $F^{\Kn} \in C([0, T]; C^2_b(\R^6))$ implies $v \cdot \nabla_x F^{\Kn} \in C([0, T] \times \R^6)$. At each fixed $R \ge 1$, dominated convergence on the finite impact disk $|b| < \Lambda R$ (using the uniform Gaussian envelope $M_F e^{-(2\beta + \delta_0)|v|^2}$) shows that $(t, x, v) \mapsto Q_R(F^{\Kn}, F^{\Kn})(t, x, v)$ is continuous on $[0, T] \times \R^6$. By Proposition~\ref{prop:consistency},
\[
\sup_{t \in [0, T]} \big\|Q_R(F^{\Kn}(t), F^{\Kn}(t)) - \Qnc(F^{\Kn}(t), F^{\Kn}(t))\big\|_{\infty, 2\beta + \delta_0/2} \le C M_F^2 R^{2 - p} \xrightarrow{\;R \to \infty\;} 0,
\]
so $\Qnc(F^{\Kn}, F^{\Kn})$ is a uniform limit of continuous functions and therefore belongs to $C([0, T] \times \R^6)$. Consequently $\partial_t F^{\Kn} = -\Kn^{-\sigma} v \cdot \nabla_x F^{\Kn} + \Kn^{-(1 + \sigma)} \Qnc(F^{\Kn}, F^{\Kn}) \in C([0, T] \times \R^6)$, so $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ is a classical solution.

For~(2), because $[0, T]$ is compact and $t \mapsto g(t)$ is continuous from $[0, T]$ into $H^6(\R^6)$, the continuous time image $\{g(t) : t \in [0, T]\}$ is compact in $H^6(\R^6)$ (this relies on compactness of the trajectory image, not on any uniform spatial tail over a Sobolev ball). Consequently, setting $\eta_{\Rball}(x) := 1 - \zeta(2x/\Rball)$ (which satisfies $\eta_{\Rball} \equiv 1$ on $|x| \ge \Rball$ and $\eta_{\Rball} \equiv 0$ on $|x| \le \Rball/2$, with bounded derivatives uniformly in $\Rball \ge 1$), covering $\{g(t) : t \in [0, T]\}$ by finitely many $\eta$-balls in $H^6(\R^6)$ yields
\[
\lim_{\Rball \to \infty} \sup_{t \in [0, T]} \|\eta_{\Rball} g(t)\|_{H^6(\R^6)} = 0.
\]
Applying $H^6(\R^6) \hookrightarrow C^2_b(\R^6)$ to $\eta_{\Rball} g(t)$ and multiplying by $e^{(2\beta + \delta_0)|v|^2} M(v)^{1/2}$ immediately yields~(2). Finally, (3) is immediate from $M_{\Kn, \Rball} = \int_{\R^3} \zeta_{\Rball}(x)\big(\int_{\R^3} F^{\Kn}(0, x, v)\dd v\big)\dd x$, since $\int M(v)\dd v = 1$ and $\sup_x |\int M^{1/2} g(0, x, v)\dd v| \le C \|g(0)\|_{H^7_\ell(\R^6)}$.
\end{proof}

We next establish a local nonnegative $H^7_\ell(\R^6)$ construction for the time-rescaled Boltzmann equation together with the top-order transport energy-testing identity (used uniformly in $\Kn \in (0, 1)$ at $\ell = 3$ in Proposition~\ref{prop:nsf-regularity}).

\begin{lemma}[Local nonnegative $H^7_\ell(\R^6)$ existence and top-order energy testing]\label{lem:local-H7-nonneg}
Fix $p > 2$ and $\ell > \frac{3}{2} + 1 - \frac{2}{p} = \frac{3}{2} + 2 s_p + \gamma_p$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Form-space density and Hilbert-triple transport energy identity:} The space $C^\infty_c(\R^6)$ is dense in $B^0_0(\R^6)$ and in $B^7_\ell(\R^6)$ (and $C^\infty_c(\R^3_v)$ is dense in $\mathcal{H}_p := \{h \in L^2(\R^3_v) : |||h|||_{\Phi_{\gamma_p}} < \infty\}$). Moreover, let $T_* > 0$ and $c_v > 0$. Suppose $U \in L^\infty([0, T_*]; L^2(\R^6)) \cap L^2([0, T_*]; B^0_0(\R^6))$ satisfies $(\partial_t + c_v v \cdot \nabla_x) U = \mathcal{F}$ in $\mathcal{D}'((0, T_*) \times \R^6)$, where $\mathcal{F} \in L^2([0, T_*]; (B^0_0(\R^6))^*)$. Then $U$ admits a unique representative in $C([0, T_*]; L^2(\R^6))$ and obeys
\begin{equation}\label{eq:transport-energy-id}
\frac{1}{2}\|U(t_2)\|_{L^2(\R^6)}^2 - \frac{1}{2}\|U(t_1)\|_{L^2(\R^6)}^2 = \int_{t_1}^{t_2} \langle \mathcal{F}(t),\, U(t) \rangle_{(B^0_0)^*, B^0_0}\dd t \qquad \forall\, 0 \le t_1 \le t_2 \le T_*.
\end{equation}
\item \emph{Uniform-in-$\Kn$ local nonnegative $H^7_\ell(\R^6)$ existence:} For any target tolerance $\epsilon_{\max} > 0$, there exist constants $\epsilon_0 \in (0, \epsilon_{\max}]$, $\tau_0 \in (0, 1]$, and $\eta_0 \in (0, \epsilon_0]$, depending only on $(p, \ell, \epsilon_{\max})$ and completely independent of $\Kn \in (0, 1]$, such that for every $\Kn \in (0, 1]$ and every $g_{\mathrm{in}} \in H^7_\ell(\R^6)$ satisfying $\|g_{\mathrm{in}}\|_{H^7_\ell(\R^6)} \le \eta_0$ and $F_{\mathrm{in}} := M + \Kn M^{1/2} g_{\mathrm{in}} \ge 0$, the time-rescaled Cauchy problem
\begin{equation}\label{eq:tau-rescaled-boltz}
\partial_\tau \check g + \Kn\, v \cdot \nabla_x \check g + L_p \check g = \Kn\, \Gamma_p(\check g, \check g) \quad \text{on } [0, \tau_0] \times \R^6, \qquad \check g\big|_{\tau = 0} = g_{\mathrm{in}},
\end{equation}
admits a solution $\check g \in C([0, \tau_0]; H^7_\ell(\R^6)) \cap L^2([0, \tau_0]; B^7_\ell(\R^6))$ satisfying
\begin{equation}\label{eq:local-H7-ball}
\|\check g\|_{L^\infty([0, \tau_0];\, H^7_\ell(\R^6))}^2 + \int_0^{\tau_0} \|\check g(\tau)\|_{B^7_\ell(\R^6)}^2 \dd\tau \le \epsilon_0^2
\end{equation}
and pointwise nonnegativity $\check F(\tau, x, v) := M(v) + \Kn M(v)^{1/2} \check g(\tau, x, v) \ge 0$ everywhere on $[0, \tau_0] \times \R^6$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~(1).}
First note that $B^0_0(\R^6)$ is a Hilbert space continuously and densely embedded in $L^2(\R^6)$ (since $C^\infty_c(\R^6) \subset B^0_0(\R^6)$, $\|u\|_{L^2} \lesssim \|u\|_{B^0_0}$ by~\cite[Proposition~2.2]{AMUXY2012Soft} because $s_p + \frac{\gamma_p}{2} > 0$, and completeness follows from $L^2$ convergence and Fatou's lemma applied to the two nonnegative integrals in~\eqref{eq:amuxy-triple-norm}). For $\delta > 0$ and $R \ge 1$, let $J_\delta^x$ be the spatial Fourier multiplier $\widehat{J_\delta^x u}(\xi, v) := \zeta(\delta\xi)\hat u(\xi, v)$ and let $\chi_R(v) := \zeta(v/R)$. Set $T_{\delta, R} := \chi_R J_\delta^x$ and $U_{\delta, R} := T_{\delta, R} U$.

We verify that $\{T_{\delta, R}\}$ is uniformly bounded on $B^0_0(\R^6)$ and converges strongly to the identity on $B^0_0(\R^6)$ as $\delta \downarrow 0$, $R \to \infty$. By Plancherel in $x$, $J_\delta^x$ is a contraction on $B^0_0(\R^6)$ and $J_\delta^x u \to u$ strongly in $B^0_0(\R^6)$ as $\delta \downarrow 0$. For $\chi_R(v)$ acting on $u \in L^2(\R^3_v)$ with $|||u|||_{\Phi_{\gamma_p}} < \infty$, write $|||\chi_R u|||_{\Phi_{\gamma_p}}^2 = J_1(\chi_R u) + J_2(\chi_R u)$ for the two integrals in~\eqref{eq:amuxy-triple-norm}. Since $0 \le \chi_R \le 1$, $J_2(\chi_R u) \le J_2(u)$ and $J_2((1 - \chi_R) u) \to 0$ as $R \to \infty$ by dominated convergence. In $J_1(\chi_R u)$, writing $(\chi_R u)' - (\chi_R u) = \chi_R(v')(u' - u) + (\chi_R(v') - \chi_R(v)) u$ gives
\[
J_1(\chi_R u) \le 2 J_1(u) + 2 \iiint \widetilde B_p(|v - v_*|, \cos\theta) M(v_*)\big|\chi_R(v') - \chi_R(v)\big|^2 |u(v)|^2 \dd\sigma\dd v_*\dd v.
\]
Because $0 \le \chi_R \le 1$ is $C_\zeta / R$-Lipschitz ($R \ge 1$) and $|v' - v| = |v - v_*|\sin(\theta/2) \le |v - v_*|\theta$, we have $|\chi_R(v') - \chi_R(v)|^2 \le C\min(1, |v - v_*|\theta)^2$ uniformly in $R \ge 1$, while $\chi_R(v') - \chi_R(v) \to 0$ pointwise. Integrating $2\pi b_p^{\mathrm{sym}}(\cos\theta)\min(1, |v - v_*|^2\theta^2)\sin\theta\dd\theta$ over $\theta \in (0, \pi/2]$ (splitting at $\theta = |v - v_*|^{-1}$ when $|v - v_*| > 1$, and using $|v - v_*|^2 \le |v - v_*|^{2 s_p}$ when $|v - v_*| \le 1$) yields at most $C|v - v_*|^{2 s_p}$. Multiplying by $|v - v_*|^{\gamma_p} M(v_*)$ and integrating over $v_* \in \R^3$ gives $\le C\vbr{v}^{\gamma_p + 2 s_p}$ (since $\gamma_p + 2 s_p = 1 - \frac{2}{p} > 0$), whence the extra integral is bounded by $C\|u\|_{L^2_{s_p + \gamma_p/2}}^2 \le C'|||u|||_{\Phi_{\gamma_p}}^2$ by~\cite[Proposition~2.2]{AMUXY2012Soft} and vanishes as $R \to \infty$ by dominated convergence. Thus $T_{\delta, R}$ is uniformly bounded on $B^0_0(\R^6)$, and $T_{\delta, R} u \to u$ strongly in $L^2([0, T_*]; B^0_0(\R^6))$ as $\delta \downarrow 0$, $R \to \infty$.

Next, we prove that $C^\infty_c(\R^6)$ is dense in $B^0_0(\R^6)$ (and in $B^7_\ell(\R^6)$, as well as $C^\infty_c(\R^3_v)$ in $\mathcal{H}_p$). Given $u \in B^0_0(\R^6)$, the cutoff bound above gives $\chi_R(v) u \to u$ in $B^0_0(\R^6)$ as $R \to \infty$, and for spatial cutoffs $\zeta_{R_x}(x) := \zeta(x/R_x)$, $\|(1 - \zeta_{R_x})\chi_R u\|_{B^0_0(\R^6)} \to 0$ as $R_x \to \infty$ by dominated convergence. Fixing $R, R_x \ge 1$, the function $w := \zeta_{R_x}\chi_R u$ is supported in $B_{2 R_x} \times B_{2 R}$ and belongs to $L^2(\R^3_x; H^{s_p}_{\gamma_p/2}(\R^3_v))$ by the lower bound of~\cite[Proposition~2.2]{AMUXY2012Soft} (whose nonnegative-integral derivation holds directly on the maximal finite-integral form domain), hence to $L^2(\R^3_x; H^{s_p}(\R^3_v))$ (since multiplication by a smooth compactly supported cutoff equal to $1$ on $B_{2 R}$ times $\vbr{v}^{-\gamma_p/2}$ is bounded on $H^{s_p}(\R^3_v)$). Convolving $w$ with a standard smooth compactly supported mollifier $\rho_\eps$ on $\R^6$ ($\eps \in (0, 1)$) produces $w_\eps := \rho_\eps * w \in C^\infty_c(B_{2 R_x + 1} \times B_{2 R + 1})$ converging to $w$ in $L^2(\R^3_x; H^{s_p}(\R^3_v))$ as $\eps \downarrow 0$; since $\supp(w_\eps - w) \subset B_{2 R_x + 1} \times B_{2 R + 1}$ and multiplication by a smooth compactly supported cutoff equal to $1$ on $B_{2 R + 1}$ times $\vbr{v}^{s_p + \gamma_p/2}$ is bounded on $H^{s_p}(\R^3_v)$, the upper bound of~\cite[Proposition~2.2]{AMUXY2012Soft} gives
\[
\|w_\eps - w\|_{B^0_0(\R^6)} \lesssim \|w_\eps - w\|_{L^2(\R^3_x; H^{s_p}_{s_p + \gamma_p/2}(\R^3_v))} \lesssim_R \|w_\eps - w\|_{L^2(\R^3_x; H^{s_p}(\R^3_v))} \xrightarrow{\;\eps \downarrow 0\;} 0,
\]
proving density of $C^\infty_c(\R^6)$ in $B^0_0(\R^6)$. Suppressing $x$ gives density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_p$; similarly, for $u \in B^7_\ell(\R^6)$, Leibniz's rule on $W_\ell \partial_x^\alpha \partial_v^\beta(\zeta_{R_x}\chi_R u)$ (using $|\partial_v^\sigma \chi_R| \lesssim R^{-|\sigma|} \le 1$ and the same $B^0_0$ cutoff and compact-support mollification estimate on each derivative) proves density of $C^\infty_c(\R^6)$ in $B^7_\ell(\R^6)$.

Because $C^\infty_c(\R^6)$ is dense in $B^0_0(\R^6)$ (so $C^\infty_c((0, T_*) \times \R^6)$ is dense in $L^2([0, T_*]; B^0_0(\R^6))$), any functional in $L^2([0, T_*]; (B^0_0(\R^6))^*)$ is uniquely determined by its distributional action on $C^\infty_c((0, T_*) \times \R^6)$. Since $J_\delta^x$ and $\chi_R$ both commute with $\partial_t + c_v v \cdot \nabla_x$ and are self-adjoint on $L^2(\R^6)$, we have $(\partial_t + c_v v \cdot \nabla_x) U_{\delta, R} = T_{\delta, R} \mathcal{F}$ in $\mathcal{D}'((0, T_*) \times \R^6)$ with $T_{\delta, R} \mathcal{F} \in L^2([0, T_*]; (B^0_0(\R^6))^*)$ and $c_v v \cdot \nabla_x U_{\delta, R} \in L^2([0, T_*]; L^2(\R^6)) \hookrightarrow L^2([0, T_*]; (B^0_0(\R^6))^*)$ (as $\chi_R$ restricts $|v| \le 2 R$ and $J_\delta^x$ regularizes in $x$). By density of $C^\infty_c((0, T_*) \times \R^6)$ in $L^2([0, T_*]; B^0_0(\R^6))$, the distributional identity identifies $\partial_t U_{\delta, R} = T_{\delta, R}\mathcal{F} - c_v v \cdot \nabla_x U_{\delta, R}$ in $L^2([0, T_*]; (B^0_0(\R^6))^*)$ with $U_{\delta, R} \in L^2([0, T_*]; B^0_0(\R^6))$. By the Lions--Magenes theorem for the Gelfand triple $B^0_0(\R^6) \hookrightarrow L^2(\R^6) \hookrightarrow (B^0_0(\R^6))^*$ (and $\langle c_v v \cdot \nabla_x U_{\delta, R}, U_{\delta, R}\rangle_{L^2} = 0$), $U_{\delta, R} \in C([0, T_*]; L^2(\R^6))$ satisfies
\[
\frac{1}{2}\|U_{\delta, R}(t_2)\|_{L^2}^2 - \frac{1}{2}\|U_{\delta, R}(t_1)\|_{L^2}^2 = \int_{t_1}^{t_2} \langle \mathcal{F}(t),\, T_{\delta, R} U_{\delta, R}(t) \rangle_{(B^0_0)^*, B^0_0}\dd t.
\]
Applying the same identity to differences $W := (T_{\delta, R} - T_{\delta', R'}) U$ and averaging over $t_1 \in [0, T_*]$ yields
\[
\sup_{t \in [0, T_*]} \|W(t)\|_{L^2(\R^6)}^2 \le \frac{1}{T_*} \|W\|_{L^2([0, T_*];\, L^2(\R^6))}^2 + 2 \|\mathcal{F}\|_{L^2([0, T_*];\, (B^0_0)^*)} \big\|(T_{\delta, R} - T_{\delta', R'})^2 U\big\|_{L^2([0, T_*];\, B^0_0(\R^6))}.
\]
By uniform boundedness and strong $L^2([0, T_*]; B^0_0(\R^6))$ convergence of $T_{\delta, R}$, both right-hand terms vanish as $\delta, \delta' \downarrow 0$ and $R, R' \to \infty$, so $\{U_{\delta, R}\}$ is Cauchy in $C([0, T_*]; L^2(\R^6))$. Passing to the limit $\delta \downarrow 0, R \to \infty$ gives $U \in C([0, T_*]; L^2(\R^6))$ and~\eqref{eq:transport-energy-id}.

\medskip
\noindent\emph{Proof of~(2).}
Write $H := H^7_\ell(\R^6)$ and $B := B^7_\ell(\R^6)$. Fix a small hierarchical parameter $b \in (0, \frac{1}{2})$ (chosen below independently of $\Kn \in (0, 1]$), set $\mu_m := b^m$ for $m = 0, \dots, 7$, and equip $H$ with the equivalent inner product
\[
\langle u, w \rangle_{\widetilde H} := \sum_{m = 0}^7 \mu_m \sum_{|\alpha| + |\beta| = m} \langle W_\ell \partial_x^\alpha \partial_v^\beta u,\, W_\ell \partial_x^\alpha \partial_v^\beta w \rangle_{L^2(\R^6)},
\]
so that $\mu_7 \|u\|_H^2 \le \|u\|_{\widetilde H}^2 \le \|u\|_H^2$.

\emph{Step A: Linearized a priori estimate and Riesz operator surjectivity on $\mathcal{S}(\R^6)$.}
Given $f \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ with $\|f\|_{L^\infty_\tau H}^2 + \|f\|_{L^2_\tau B}^2 \le \epsilon_0^2$, consider the linearized Cauchy problem
\begin{equation}\label{eq:lem-lin-prob}
\partial_\tau h + \Kn\, v \cdot \nabla_x h + L_{1, p} h = \Kn\, \Gamma_p(f, h) - L_{2, p} f, \qquad h\big|_{\tau = 0} = g_{\mathrm{in}}.
\end{equation}
For any smooth $h$ (or Galerkin iterate below), compute $\langle \partial_\tau h + \Kn v\cdot\nabla_x h + L_{1,p} h - \Kn\Gamma_p(f, h) + L_{2,p} f, h \rangle_{\widetilde H} = 0$:
\begin{itemize}
\item For each $|\alpha| + |\beta| = m \le 7$, $\langle \Kn v\cdot\nabla_x(W_\ell \partial_x^\alpha \partial_v^\beta h), W_\ell \partial_x^\alpha \partial_v^\beta h \rangle_{L^2} = 0$, and the transport commutator $\Kn [\partial_v^\beta, v \cdot \nabla_x] h$ carries $\Kn \le 1$ and is bounded by $C \|h\|_{\widetilde H}^2$.
\item By~\cite[Proposition~2.1]{AMUXY2012Soft} and~\cite[Lemma~3.1]{AMUXY2011Hard} (using the homogeneous unsquared projection bound $\|P(W_\ell \partial^\alpha_x \partial^\beta_v h)\|_{B^0_0} \le C_{\ell, \beta} \|\partial^\alpha_x h\|_{L^2}$, proved directly by integrating $v$-derivatives onto the smooth Gaussian basis of $\ker L_p$, which corrects the printed square typo in~\cite[Lemma~3.1]{AMUXY2011Hard}),
\begin{align*}
\langle L_{1,p}(W_\ell \partial^\alpha_x \partial^\beta_v h), W_\ell \partial^\alpha_x \partial^\beta_v h \rangle_{L^2}
&\ge \frac{1}{2}\langle L_p(W_\ell \partial^\alpha_x \partial^\beta_v h), W_\ell \partial^\alpha_x \partial^\beta_v h \rangle_{L^2} \\
&\ge c_0 \|W_\ell \partial^\alpha_x \partial^\beta_v h\|_{B^0_0}^2 - C \|W_\ell \partial^\alpha_x \partial^\beta_v h\|_{L^2}^2.
\end{align*}
\item By the mixed-derivative commutator estimate~\cite[Proposition~3.4]{AMUXY2011Hard}---whose diagonal energy bound needed here also follows directly for $\ell > \frac{3}{2} > 1$ from the weight commutator~\cite[Proposition~3.13, Eq.~(3.6)]{AMUXY2012Soft} applied with $f = M^{1/2}$ (interpolating the top weight $\ell + \frac{\gamma_p}{2}$ between $\ell$ and $\ell + s_p + \frac{\gamma_p}{2}$ when $\gamma_p > 0$), Leibniz's rule on $\partial_v^\beta L_{1, p}$, and~\cite[Propositions~2.2, 3.4, and~4.8]{AMUXY2012Soft}---the $L_{1, p}$-commutator at order $m \ge 1$ is bounded by $\frac{c_0}{8}\|W_\ell \partial^\alpha_x \partial^\beta_v h\|_{B^0_0}^2 + C\|h\|_H^2 + C\|h\|_{B^{m - 1}_\ell}^2$, and at $m = 0$ by $\frac{c_0}{8}\|W_\ell h\|_{B^0_0}^2 + C\|h\|_{L^2_\ell}^2$. Choosing $b \in (0, \frac{1}{2})$ small enough relative to $C$ and the multi-index multiplicities absorbs every lower-order contribution from levels $m > r$ into level $r$'s own dissipation (total relative cost $\le C' \frac{b}{1 - b} \le \frac{c_0}{4}$).
\item By~\cite[Proposition~3.2]{AMUXY2011Hard} (valid since $7 \ge 6$ and $\ell > \frac{3}{2} + 2 s_p + \gamma_p$), the nonlinear pairing $\Kn \langle \Gamma_p(f, h), h \rangle_{\widetilde H}$ is bounded (using $\Kn \le 1$ and $\|f\|_H \le \epsilon_0$) by
\[
C\Kn\big(\|f\|_H \|h\|_B + \|f\|_B \|h\|_H\big)\|h\|_B \le \left(C\epsilon_0 + \frac{c_0 \mu_7}{8}\right)\|h\|_B^2 + C'\|f\|_B^2 \|h\|_{\widetilde H}^2.
\]
\item By~\cite[Proposition~3.3]{AMUXY2011Hard}, the unscaled $L_{2, p} f$ source satisfies $|\langle L_{2, p} f, h \rangle_{\widetilde H}| \le C\|f\|_H \|h\|_H \le C'\|h\|_{\widetilde H}^2 + C'\|f\|_H^2$. (In our $s_p = \frac{1}{p} < \frac{1}{2}$ regime where $\int_0^{\pi/2}\theta\, b_p^{\mathrm{sym}}(\cos\theta)\sin\theta\dd\theta < \infty$ and $\gamma_p > -1 > -\frac{3}{2}$, the mixed-derivative $L_{2, p}$ bound
\begin{align*}
\big|\langle W_\ell \partial_x^\alpha \partial_v^\beta L_{2, p} f, h \rangle_{L^2(\R^6)}\big|
&\le C_{p, \ell, |\beta|} \sum_{|\beta'| \le |\beta|} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} f\|_{L^2(\R^6)} \|M^{1/400} h\|_{L^2(\R^6)} \\
&\le C'_{p, \ell, |\beta|} \|\partial_x^\alpha f\|_{H^{|\beta|}_\ell(\R^6)} \|M^{1/400} h\|_{L^2(\R^6)}
\end{align*}
also follows directly by applying the velocity estimate to $\partial_x^\alpha f$ and integrating in $x$: changing variables $v_* \mapsto w = v'_*$ at fixed $\theta$---rotating the relative direction together with its azimuthal frame and rescaling the relative radius by $c := \cos(\theta/2)$---writes $L_{2, p} f(v) = -\int_{\R^3} f(w) |v - w|^{\gamma_p} K_p(v, w)\dd w$ with gain-minus-loss Gaussian factor $c^{-3 - \gamma_p} M(w + d)^{1/2} M(v + d)^{1/2} - M(w)^{1/2} M(v)^{1/2}$ under the angular integral, where $d := v' - v \perp (w - v)$ obeys $|d| = |w - v|\tan(\theta/2) \le |w - v|$ and $|w + \tau d|^2 + |v + \tau d|^2 \ge \frac{1}{10}(|w|^2 + |v|^2)$ for all $\tau \in [0, 1]$; the prefactor difference is $O(\theta^2)$ while the shift costs $O(\theta |v - w|)$ times Gaussian derivatives, and shifting $w = v + u$ makes $d$ independent of $v$ so $\partial_v^\beta$ acts only on $f(v + u)$ and the smooth Gaussians.)
\end{itemize}
Requiring $C\epsilon_0 \le \frac{c_0 \mu_7}{8}$ yields the $\Kn$-independent differential inequality
\begin{equation}\label{eq:lem-lin-apriori}
\frac{\dd}{\dd\tau}\|h\|_{\widetilde H}^2 + c_1 \|h\|_B^2 \le C_1\big(1 + \|f\|_B^2\big)\|h\|_{\widetilde H}^2 + C_1\|f\|_H^2.
\end{equation}

To construct a distributional solution of~\eqref{eq:lem-lin-prob} by Galerkin approximation in the $\widetilde H$ inner product, consider the associated Riesz differential operator
\[
R_{\widetilde H} \varphi := \sum_{m = 0}^7 \mu_m \sum_{|\alpha| + |\beta| = m} (-1)^m \partial_x^\alpha \partial_v^\beta \big(W_\ell^2 \partial_x^\alpha \partial_v^\beta \varphi\big),
\]
which satisfies $\langle R_{\widetilde H}\varphi, w \rangle_{L^2(\R^6)} = \langle \varphi, w \rangle_{\widetilde H}$ for all $\varphi, w \in \mathcal{S}(\R^6)$. We verify that $R_{\widetilde H} : \mathcal{S}(\R^6) \to \mathcal{S}(\R^6)$ is surjective. Given $\psi \in \mathcal{S}(\R^6)$, Lax--Milgram on the Hilbert space $\widetilde H$ furnishes a unique $\varphi \in \widetilde H$ obeying $\langle \varphi, w \rangle_{\widetilde H} = \langle \psi, w \rangle_{L^2(\R^6)}$ for all $w \in \widetilde H$. Dividing $R_{\widetilde H}\varphi = \psi$ by $W_\ell(v)^2 > 0$ produces $(P_{14} + Q_{\le 13})\varphi = W_\ell^{-2}\psi \in \mathcal{S}(\R^6)$, where $P_{14} := \mu_7 \sum_{|\alpha| + |\beta| = 7} (-\partial_x^2)^\alpha (-\partial_v^2)^\beta$ is a constant-coefficient strictly elliptic operator of order $14$ on $\R^6$ and $Q_{\le 13}$ has order $\le 13$ with coefficients in $C^\infty_b(\R^6)$ (since $W_\ell^{-2}\partial_v^\sigma(W_\ell^2) \in C^\infty_b(\R^3_v)$). Applying $(1 + P_{14})^{-1}$ inductively bootstraps $\varphi \in H^s(\R^6) \implies \varphi \in H^{s + 1}(\R^6)$ for all $s \ge 7$, giving $\varphi \in H^\infty(\R^6)$. Next, we prove $\vbr{(x, v)}^k \varphi \in \widetilde H$ for all integers $k \ge 0$ by induction on $k$ (the base $k = 0$ holds since $\varphi \in \widetilde H$). Assuming $\vbr{(x, v)}^j \varphi \in \widetilde H$ for $0 \le j \le k - 1$, pick any monomial $P_k(x, v)$ of degree $k$ and a fixed smooth radial cutoff $\zeta_6 \in C^\infty_c(\R^6)$ ($0 \le \zeta_6 \le 1$, $\zeta_6 \equiv 1$ on $\{|(x, v)| \le 1\}$, $\zeta_6 \equiv 0$ on $\{|(x, v)| \ge 2\}$), set $\chi_r^{(6)}(x, v) := \zeta_6((x, v)/r)$ ($r \ge 1$) and $m_r := \chi_r^{(6)} P_k \in C^\infty_c(\R^6)$. Testing $\langle \varphi, m_r^2 \varphi \rangle_{\widetilde H} = \langle \psi, m_r^2 \varphi \rangle_{L^2}$ and expanding $\partial^\gamma(m_r^2 \varphi) = m_r^2 \partial^\gamma \varphi + \sum_{0 < \sigma \le \gamma} \binom{\gamma}{\sigma}\big(2 m_r \partial^\sigma m_r + \sum_{0 < \tau < \sigma} \binom{\sigma}{\tau} (\partial^\tau m_r)(\partial^{\sigma - \tau} m_r)\big)\partial^{\gamma - \sigma}\varphi$ for $|\gamma| \le 7$, note that $|\partial^\sigma m_r| \lesssim_k \vbr{(x, v)}^{k - 1}$ for every $|\sigma| \ge 1$ uniformly in $r \ge 1$; moving the single factor $m_r$ in $2 m_r \partial^\sigma m_r$ onto the left slot $W_\ell(m_r \partial^\gamma \varphi)$ and absorbing via Young's inequality (while both factors $\partial^\tau m_r, \partial^{\sigma - \tau} m_r$ in the double-derivative terms have growth $\lesssim_k \vbr{(x, v)}^{k - 1}$) bounds $\sum_{m=0}^7 \mu_m \sum_{|\gamma|=m} \|W_\ell m_r \partial^\gamma \varphi\|_{L^2}^2$, and hence
\[
\|m_r \varphi\|_{\widetilde H}^2 \le C_k\Bigg(\sum_{j = 0}^{k - 1}\|\vbr{(x, v)}^j \varphi\|_{\widetilde H}^2 + \|\vbr{(x, v)}^k \psi\|_{L^2(\R^6)}^2\Bigg)
\]
uniformly in $r \ge 1$. Sending $r \to \infty$ by Fatou's lemma yields $P_k \varphi \in \widetilde H$. Finally, since $(P_{14} + Q_{\le 13})(P_k \varphi) = P_k W_\ell^{-2}\psi + [P_{14} + Q_{\le 13}, P_k]\varphi \in H^\infty(\R^6)$ by induction on $k$, the same global elliptic bootstrap gives $P_k \varphi \in H^\infty(\R^6)$ for every monomial $P_k$, so $\varphi \in \mathcal{S}(\R^6)$.

\emph{Step B: Galerkin existence for~\eqref{eq:lem-lin-prob}.}
Choose a countable $\widetilde H$-orthonormal basis $\{e_j\}_{j \ge 1} \subset \mathcal{S}(\R^6)$ whose finite linear span is dense in $\mathcal{S}(\R^6)$ (for instance, Gram--Schmidt orthonormalization in $\widetilde H$ of the 6D Hermite functions). On $V_K := \operatorname{span}\{e_1, \dots, e_K\}$, the finite-dimensional linear ODE system
\[
\langle \partial_\tau h_K + \Kn\, v \cdot \nabla_x h_K + L_{1, p} h_K, e_j \rangle_{\widetilde H} = \langle \Kn\, \Gamma_p(f, h_K) - L_{2, p} f, e_j \rangle_{\widetilde H} \quad (1 \le j \le K), \quad h_K(0) = \Pi_K^{\widetilde H} g_{\mathrm{in}},
\]
has $L^2([0, \tau_0])$ coefficients and therefore admits a unique absolutely continuous solution $h_K : [0, \tau_0] \to V_K$. Testing against $h_K(\tau) \in V_K$ yields~\eqref{eq:lem-lin-apriori}, and Gr\"onwall's inequality (bounding the endpoint norm and the full dissipation integral separately) gives, uniformly in $K \ge 1$,
\[
\|h_K\|_{L^\infty([0, \tau_0];\, \widetilde H)}^2 + c_1 \int_0^{\tau_0} \|h_K(\tau)\|_B^2 \dd\tau \le 2 e^{C_1(\tau_0 + \epsilon_0^2)}\Big(\|g_{\mathrm{in}}\|_{\widetilde H}^2 + C_1 \tau_0 \epsilon_0^2\Big).
\]
Extracting a subsequence converging weakly-$\star$ in $L^\infty([0, \tau_0]; H)$ and weakly in $L^2([0, \tau_0]; B)$ produces a limit $h \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ satisfying
\begin{equation}\label{eq:lem-lin-bound}
\|h\|_{L^\infty([0, \tau_0];\, H)}^2 + \int_0^{\tau_0} \|h(\tau)\|_B^2 \dd\tau \le C_* e^{C_*(\tau_0 + \epsilon_0^2)}\Big(\|g_{\mathrm{in}}\|_H^2 + \tau_0 \epsilon_0^2\Big)
\end{equation}
for a constant $C_* \ge 1$ depending only on $(p, \ell)$ (independent of $\Kn \in (0, 1]$). For any $\psi \in \mathcal{S}(\R^6)$ and $\eta \in C^\infty([0, \tau_0])$ with $\eta(\tau_0) = 0$, let $\varphi := R_{\widetilde H}^{-1}\psi \in \mathcal{S}(\R^6)$ and choose $\varphi_m \in \bigcup_K V_K$ converging to $\varphi$ in $\mathcal{S}(\R^6)$. Testing the Galerkin ODE against $\eta(\tau)\varphi_m$, integrating by parts in $\tau$ (retaining $-\eta(0)\langle \Pi_K^{\widetilde H} g_{\mathrm{in}}, \varphi_m \rangle_{\widetilde H}$), sending $K \to \infty$ (passing $\int_0^{\tau_0} \eta \langle \Gamma_p(f, h_K), \varphi_m \rangle_{\widetilde H}\dd\tau$ via weak $L^2_\tau B$ and weak-$\star$ $L^\infty_\tau H$ convergence together with~\cite[Proposition~3.2]{AMUXY2011Hard}, noting $\|w\|_H \lesssim \|w\|_B$ by~\cite[Proposition~2.2]{AMUXY2012Soft}), and then sending $m \to \infty$ (using $\varphi_m \to \varphi$ in $\mathcal{S}(\R^6)$ and $\langle \cdot, \varphi \rangle_{\widetilde H} = \langle \cdot, \psi \rangle_{L^2}$) yields the exact distributional weak formulation of~\eqref{eq:lem-lin-prob} with initial trace $h(0) = g_{\mathrm{in}}$.

\emph{Step C: Uniform iteration, contraction, and nonnegativity.}
Initialize $\check g^0 \equiv 0$ (so $\check F^0 \equiv M > 0$) and inductively define $\check g^{n + 1}$ ($n \ge 0$) as the Step~B solution of~\eqref{eq:lem-lin-prob} with $f = \check g^n$:
\begin{equation}\label{eq:lem-iter-pde}
\partial_\tau \check g^{n + 1} + \Kn\, v \cdot \nabla_x \check g^{n + 1} + L_{1, p} \check g^{n + 1} = \Kn\, \Gamma_p(\check g^n, \check g^{n + 1}) - L_{2, p} \check g^n, \qquad \check g^{n + 1}\big|_{\tau = 0} = g_{\mathrm{in}}.
\end{equation}
Shrink $\epsilon_0 \in (0, \epsilon_{\max}]$ so that $C\epsilon_0 \le \frac{c_0 \mu_7}{8}$ (for Step~A) and the contraction requirement below holds; choose $\tau_0 \in (0, 1]$ so that $C_* e^{C_*(\tau_0 + \epsilon_0^2)} \tau_0 \le \frac{1}{2}$ (and the contraction requirement below holds); and set $\eta_0 := \epsilon_0 / \sqrt{2 C_* e^{C_*(\tau_0 + \epsilon_0^2)}}$. Whenever $\|g_{\mathrm{in}}\|_H \le \eta_0$, induction via~\eqref{eq:lem-lin-bound} gives
\[
\|\check g^n\|_{L^\infty([0, \tau_0];\, H)}^2 + \int_0^{\tau_0} \|\check g^n(\tau)\|_B^2 \dd\tau \le \epsilon_0^2 \qquad \forall n \ge 0.
\]

For contraction, set $w^n := \check g^n - \check g^{n - 1}$ for all $n \ge 1$ (so $w^1 = \check g^1 - \check g^0 = \check g^1$). For every $n \ge 1$, $w^{n + 1}$ obeys $w^{n + 1}|_{\tau = 0} = 0$ and
\[
\partial_\tau w^{n + 1} + \Kn\, v \cdot \nabla_x w^{n + 1} + L_{1, p} w^{n + 1} = \Kn\, \Gamma_p(\check g^n, w^{n + 1}) + \Kn\, \Gamma_p(w^n, \check g^n) - L_{2, p} w^n.
\]
By~\cite[Propositions~2.1 and~3.4]{AMUXY2012Soft} and~\cite[Proposition~3.3]{AMUXY2011Hard}, the right-hand side minus $L_{1, p} w^{n + 1}$ belongs to $L^2([0, \tau_0]; (B^0_0(\R^6))^*)$, so part~(1) justifies pairing with $w^{n + 1}$ in $L^2(\R^6)$. Using coercivity $\langle L_{1, p} w^{n + 1}, w^{n + 1} \rangle \ge c_0 \|w^{n + 1}\|_{B^0_0}^2 - C_0\|w^{n + 1}\|_{L^2}^2$ (\cite[Proposition~2.1]{AMUXY2012Soft}, \cite[Lemma~3.1]{AMUXY2011Hard}), $|\langle L_{2, p} w^n, w^{n + 1} \rangle| \le C\|w^n\|_{L^2}\|w^{n + 1}\|_{L^2}$ (\cite[Proposition~3.3]{AMUXY2011Hard}), and~\cite[Proposition~3.4]{AMUXY2012Soft} (equivalently~\cite[Proposition~2.3]{AMUXY2011Hard}, valid since $\gamma_p + 3 s_p = 1 - \frac{1}{p} > 0$) combined with~\cite[Proposition~2.2]{AMUXY2012Soft} and $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$ (which give $\sup_{x \in \R^3} |||\check g^n(\tau, x, \cdot)|||_{\Phi_{\gamma_p}} \lesssim \|\check g^n(\tau)\|_{H^2_x H^1_1} \le \|\check g^n(\tau)\|_H \le \epsilon_0$), we obtain
\begin{align*}
\Kn|\langle \Gamma_p(\check g^n, w^{n + 1}), w^{n + 1} \rangle_{L^2(\R^6)}| &\le C \epsilon_0 \|w^{n + 1}\|_{B^0_0}^2, \\
\Kn|\langle \Gamma_p(w^n, \check g^n), w^{n + 1} \rangle_{L^2(\R^6)}| &\le C \epsilon_0 \|w^n\|_{B^0_0}\|w^{n + 1}\|_{B^0_0}.
\end{align*}
Absorbing $C\epsilon_0 \le \frac{c_0}{4}$ and applying Cauchy--Schwarz yields
\[
\frac{\dd}{\dd\tau}\|w^{n + 1}\|_{L^2}^2 + c_0\|w^{n + 1}\|_{B^0_0}^2 \le C_2 \|w^{n + 1}\|_{L^2}^2 + C_2\|w^n\|_{L^2}^2 + C_2 \epsilon_0^2 \|w^n\|_{B^0_0}^2.
\]
Integrating on $[0, \tau_0]$ with $w^{n + 1}(0) = 0$ via Gr\"onwall gives
\[
\|w^{n + 1}\|_{L^\infty_\tau L^2}^2 + c_0 \|w^{n + 1}\|_{L^2_\tau B^0_0}^2 \le C_2' e^{C_2 \tau_0}(\tau_0 + \epsilon_0^2)\Big(\|w^n\|_{L^\infty_\tau L^2}^2 + c_0 \|w^n\|_{L^2_\tau B^0_0}^2\Big).
\]
Choosing $\epsilon_0, \tau_0$ small enough that $C_2' e^{C_2 \tau_0}(\tau_0 + \epsilon_0^2) \le \frac{1}{4}$, $\{\check g^n\}$ converges strongly in $C([0, \tau_0]; L^2(\R^6)) \cap L^2([0, \tau_0]; B^0_0(\R^6))$ (and weakly-$\star$ in $L^\infty([0, \tau_0]; H)$, weakly in $L^2([0, \tau_0]; B)$) to a limit $\check g \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ obeying~\eqref{eq:local-H7-ball}. Passing to the limit $n \to \infty$ in~\eqref{eq:lem-iter-pde} against any $\psi \in \mathcal{S}(\R^6)$ (using~\cite[Proposition~3.4]{AMUXY2012Soft} and strong $L^2_\tau B^0_0$ convergence for $\Gamma_p(\check g^n, \check g^{n + 1})$) shows that $\check g$ solves~\eqref{eq:tau-rescaled-boltz} with initial trace $\check g(0) = g_{\mathrm{in}}$.

To prove nonnegativity $\check F \ge 0$, note that by~\eqref{eq:Gamma-L-folded}, equation~\eqref{eq:lem-iter-pde} is algebraically equivalent to $\partial_\tau \check F^{n + 1} + \Kn v \cdot \nabla_x \check F^{n + 1} = \Qncsym(\check F^n, \check F^{n + 1})$ with $\check F^n := M + \Kn M^{1/2} \check g^n$, $\check F^0 \equiv M > 0$, and $\check F^{n + 1}|_{\tau = 0} = F_{\mathrm{in}} \ge 0$. Perform the spatial rescaling $\tilde x := x / \Kn$ (at fixed $\Kn \in (0, 1]$) on the already-constructed sequence, setting $\tilde F^n(\tau, \tilde x, v) := \check F^n(\tau, \Kn\tilde x, v)$. Then $\{\tilde F^n\}$ solves the exact unscaled half-angle linear Cauchy problem $\partial_\tau \tilde F^{n + 1} + v \cdot \nabla_{\tilde x} \tilde F^{n + 1} = \Qncsym(\tilde F^n, \tilde F^{n + 1})$ of~\cite[Eq.~(5.2)]{AMUXY2011Qual} with $\tilde F^0 \equiv M > 0$ and $\tilde F^{n + 1}|_{\tau = 0} = F_{\mathrm{in}}(\Kn\tilde x, v) \ge 0$. Taking the spatial supremum \emph{before} rescaling (since the $L^\infty_x$ norm is scale-invariant, whereas $H^2_x$ is not), Sobolev embedding $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$ gives for every $|\beta| \le 4$:
\[
\sup_{\tilde x \in \R^3} \|\partial_v^\beta \check g^n(\tau, \Kn\tilde x, \cdot)\|_{L^2_v} = \sup_{x \in \R^3} \|\partial_v^\beta \check g^n(\tau, x, \cdot)\|_{L^2_v} \lesssim \|\partial_v^\beta \check g^n(\tau)\|_{H^2_x L^2_v} \le \|\check g^n(\tau)\|_{H^6(\R^6)} \le \epsilon_0.
\]
Choosing $\rho = \frac{1}{8}$ yields $e^{\frac{1}{8}\vbr{v}^2} \tilde F^n \in L^\infty([0, \tau_0] \times \R^3_{\tilde x}; H^4(\R^3_v))$ for every $n \ge 0$. Since Proposition~\ref{prop:product-kernel} gives $\max\{-3, -\frac{3}{2} - 2 s_p\} < \gamma_p < 2 - 2 s_p$ for every $p > 2$ and~\cite[Proposition~5.1]{AMUXY2011Qual} requires no smallness condition, induction on $n$ gives $\tilde F^n \ge 0$ on $[0, \tau_0]$ for every $n \ge 0$. Passing to the limit $n \to \infty$ proves $\check F \ge 0$ a.e.\ on $[0, \tau_0] \times \R^6$. Finally, for every multi-index $|\alpha| + |\beta| \le 7$, setting $U := W_\ell \partial_x^\alpha \partial_v^\beta \check g \in L^\infty([0, \tau_0]; L^2(\R^6)) \cap L^2([0, \tau_0]; B^0_0(\R^6))$, the estimates of Step~A (via~\cite[Propositions~3.2--3.4]{AMUXY2011Hard} and~\cite[Proposition~2.1]{AMUXY2012Soft}) show that $(\partial_\tau + \Kn v \cdot \nabla_x) U \in L^2([0, \tau_0]; (B^0_0(\R^6))^*)$; hence part~(1) gives $U \in C([0, \tau_0]; L^2(\R^6))$, upgrading $\check g \in C([0, \tau_0]; H^7_\ell(\R^6)) \hookrightarrow C([0, \tau_0]; C^2_b(\R^6))$. Consequently $\check F \in C([0, \tau_0] \times \R^6)$ obeys $\check F(\tau, x, v) \ge 0$ \emph{everywhere} on $[0, \tau_0] \times \R^6$, with well-defined endpoint trace $\check g(\tau_0) \in H^7_\ell(\R^6)$ and $\check F(\tau_0) \ge 0$ for restarting on subsequent intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global-kinetic}(a)]
Fix $p > 2$ and $\ell > \frac{3}{2} + 1 - \frac{2}{p} = \frac{3}{2} + 2 s_p + \gamma_p$. By Proposition~\ref{prop:product-kernel}, the folded cross-section $\widetilde B_p$ satisfies~\cite[Eq.~(1.2)]{AMUXY2011Hard} with $s_p = \frac{1}{p} \in (0, \frac{1}{2})$ and $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (0, 1) > 0$. By~\cite[Theorem~1.1]{AMUXY2011Hard} (applied at order $7 \ge 6$ and any $\ell > \frac{3}{2} + 2 s_p + \gamma_p$, using the equivalence of $\|h\|_{H^7_\ell(\R^6)}$ and $\|W_\ell h\|_{H^7(\R^6)}$ noted above), there exists $\eps_0 = \eps_0(p, \ell) > 0$ (shrunk if needed so that $\sup_{x \in \R^3} \int_{\R^3} M(v)^{1/2} |g_0(x, v)|\dd v \le \frac{1}{2}$ whenever $\|g_0\|_{H^7_\ell(\R^6)} \le \eps_0$) such that for every $g_0 \in H^7_\ell(\R^6)$ with $\|g_0\|_{H^7_\ell(\R^6)} \le \eps_0$ and $f_0 = M + M^{1/2} g_0 \ge 0$, the Cauchy problem~\eqref{eq:noncutoff-intro} admits a global solution $f = M + M^{1/2} g$ with $g \in L^\infty([0, \infty); H^7_\ell(\R^6))$ and $\|g\|_{L^\infty([0, \infty);\, H^7_\ell(\R^6))} \le K_0 < \infty$ (for \emph{every} $\ell > \frac{3}{2} + 1 - \frac{2}{p}$, including $2 < p < \frac{8}{3}$).

Fix any finite $T > 0$ and choose $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$. Applying Lemma~\ref{lem:H7-to-loc} (with $\sigma = 0$, $\Kn = 1$, which does not assume $f(t) \ge 0$ for $t > 0$) yields a unique classical representative $f \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} on $[0, T]$, with $M_{\Rball} := M_{1, \Rball} = \iint \zeta_{\Rball} f_0 \dd x\dd v > 0$ for every $\Rball \ge 1$ (since $\int f_0(x, v)\dd v \ge \frac{1}{2}$ everywhere). To prove nonnegativity $f(t, x, v) \ge 0$ on $[0, T] \times \R^6$, apply Theorem~\ref{thm:cutoff-res} directly to $\widetilde F := f$ with $\omega = 1$, $\Res \equiv 0$, and nonnegative initial datum $\widetilde F_0 = f_0 \ge 0$ (requiring nonnegativity only at $t = 0$, not for $t > 0$, and requiring no finite-mass assumption for~\eqref{eq:cutoff-res-gR}--\eqref{eq:cutoff-res-err}): for all sufficiently large $R$, the truncated equation~\eqref{eq:cutoff-res-gR} admits a nonnegative classical solution $g_R \ge 0$ on $[0, T] \times \R^6$ obeying $\sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{\infty, 2\beta + \delta_0/4} \le C R^{2 - p} \to 0$ as $R \to \infty$. Passing to the pointwise limit $R \to \infty$ immediately proves $f(t, x, v) \ge 0$ everywhere on $[0, T] \times \R^6$ (hence globally on $[0, \infty) \times \R^6$, as $T > 0$ was arbitrary). With nonnegativity established, since $\max\{-3, -\frac{3}{2} - 2 s_p\} < \gamma_p < 2 - 2 s_p$ and $f = M + M^{1/2} g \ge 0$ with $g \in C([0, T]; H^6(\R^6))$, uniqueness of $f$ among nonnegative solutions in $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ (and in particular uniqueness of the perturbation $g$ in $L^\infty([0, T]; H^7_\ell(\R^6))$ for $f = M + M^{1/2} g \ge 0$ on every $[0, T]$) follows from~\cite[Theorem~1.2]{AMUXY2011Qual} (and independently in the Gaussian-bounded $C^1_v$ classical class of Theorem~\ref{thm:cutoff-stability} as the unique $R \to \infty$ limit of $g_R$). Let $C(1, T)$, $\Rball_0(1, T)$, and $R_0(1, T)$ be the constants from Proposition~\ref{prop:localization}(2).

We construct a strictly monotone diagonal sequence $(\Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and vanishing physical interaction range $\Lambda R_m \eps_m \to 0$ inductively. For each integer $m \ge 1$ (imposing $\Rball_m > \Rball_{m - 1}$, $R_m > R_{m - 1}$, and $\eps_m < \eps_{m - 1}$ when $m \ge 2$):
\begin{enumerate}
\item Using~\eqref{eq:Res-Rball-vanish}, choose $\Rball_m \ge \max(m, \Rball_0(1, T))$ large enough that
\[
C(1, T) \sup_{t \in [0, T]} \|\Res_{\Rball_m}^{(0)}(t)\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\]
\item Since $p > 2$, choose $R_m \ge \max(m, R_0(1, T))$ large enough that $C(1, T)\, R_m^{2 - p} \le \frac{1}{m}$. By Proposition~\ref{prop:localization}(2), the truncated solution $g_m := g_{R_m, \Rball_m} \in C^1([0, T] \times \R^3 \times \R^3)$ satisfies
\begin{equation}\label{eq:global-max-gm}
\sup_{t \in [0, T]} \|g_m(t) - \zeta_{\Rball_m} f(t)\|_{\infty, 2\beta + \delta_0/4} \le \frac{2}{m}.
\end{equation}
\item With $(\Rball_m, R_m)$ fixed, apply Proposition~\ref{prop:localization}(3) (with $\sigma = 0$, $\Kn = 1$, activity $\mu_m = M_{\Rball_m} \eps_m^{-2}$, and $\tilde\eps_m = \eps_m M_{\Rball_m}^{-1/2}$). Choose $\eps_m \in (0, \min(1/m, (\Lambda R_m m)^{-1}, \eps_0(1, \Rball_m, R_m, T)))$ small enough that $|\log\tilde\eps_m| \ge \max(2, m)$ (so the $k = 2$ estimate applies already at $m = 1$), $\Lambda R_m \eps_m < \frac{1}{m}$,
\begin{equation}\label{eq:global-max-eps}
M_{\Rball_m}^k \tilde\eps_m^{\theta_{\mathrm{DJW}}} \le \frac{1}{m} \quad \text{for all } 1 \le k \le \max(2, m), \qquad \text{and} \qquad M_{\Rball_m} \eps_m^2 \le \frac{1}{m}.
\end{equation}
\end{enumerate}

Fix any compact set $K \subset \R^3$ and any integer $k \ge 1$, and pick $R_K \ge 1$ with $K \subset B_{R_K}$. For every $m \ge \max(k, \lceil R_K \rceil)$, we have $\Rball_m \ge R_K$, hence $\zeta_{\Rball_m} \equiv 1$ on $K$. Integrating~\eqref{eq:global-max-gm} over $K \times \R^3$ gives
\[
\sup_{t \in [0, T]} \|g_m(t) - f(t)\|_{L^1(K \times \R^3)} \le |K|\left(\frac{\pi}{2\beta}\right)^{3/2} \frac{2}{m} =: \frac{2 C_{K, \beta}}{m},
\]
and therefore $\|g_m(t)\|_{L^1(K \times \R^3)} \le \|f(t)\|_{L^1(K \times \R^3)} + 2 C_{K, \beta} \le C'_{K, \beta}$ uniformly in $t \in [0, T]$ and $m \ge \lceil R_K \rceil$. By the triangle inequality, the tensor-power telescoping estimate $\|g_m^{\otimes k} - f^{\otimes k}\|_{L^1((K\times\R^3)^k)} \le k (C'_{K,\beta})^{k - 1} \|g_m - f\|_{L^1(K\times\R^3)}$,~\eqref{eq:loc-Fk-L1}, and~\eqref{eq:global-max-eps},
\[
\sup_{t \in [0, T]} \big\| M_{\Rball_m}^k F_k^{\eps_m, R_m}(t) - f(t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} \le \frac{1}{m} + \frac{2 k (C'_{K, \beta})^{k - 1} C_{K, \beta}}{m} \xrightarrow{\;m \to \infty\;} 0,
\]
proving~\eqref{eq:thm-global-max}. Finally, for any localized observable $a \in C^\infty_c(\R^3 \times \R^3; \R)$ supported in $K \times \R^3$, setting $S_m(t) := \eps_m^2 \sum_{i = 1}^N a(z_i(t))$ and $\bar S(t) := \iint a(z) f(t, z)\dd z$, expanding $\E[(S_m(t) - \bar S(t))^2]$ via~\eqref{eq:loc-Fk-def} for $k = 1, 2$ and using $\iint M_{\Rball_m} F_1^{\eps_m, R_m}(t)\dd z \le M_{\Rball_m}$ yields
\begin{align*}
\sup_{t \in [0, T]} \E\big[(S_m(t) - \bar S(t))^2\big]
&\le \|a\|_\infty^2 \sup_{t \in [0, T]} \Big( \big\|M_{\Rball_m}^2 F_2^{\eps_m, R_m}(t) - f(t)^{\otimes 2}\big\|_{L^1((K\times\R^3)^2)} \\
&\qquad + 2 C_{K, f} \big\|M_{\Rball_m} F_1^{\eps_m, R_m}(t) - f(t)\big\|_{L^1(K\times\R^3)} + M_{\Rball_m} \eps_m^2 \Big) \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
where $C_{K, f} := \sup_{t \in [0, T]} \|f(t)\|_{L^1(K \times \R^3)}$, and Chebyshev's inequality gives convergence in probability uniformly over deterministic times $t \in [0, T]$.
\end{proof}

\section{Incompressible Navier--Stokes--Fourier limit from Newton's laws}\label{sec:nsf}

In this section we prove Theorem~\ref{thm:nsf-newton}, deriving the incompressible Navier--Stokes--Fourier system~\eqref{eq:nsf-intro} with the exact inverse-power non-cutoff viscosity $\nu_p > 0$ and thermal conductivity $\kappa_p > 0$ directly from deterministic Newtonian particle dynamics for every $p > 2$. The global uniform-in-$\Kn$ existence theory of Jiang, Xu, and Zhao~\cite{JXZ2018} works in the purely spatial Sobolev space $H^N(\R^3_x; L^2(\R^3_v))$ without velocity derivatives, velocity weights, or nonnegativity of $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn}$ (and uses sign-indefinite linear initial perturbations). To bridge~\cite{JXZ2018} to Proposition~\ref{prop:localization}, we first establish in Proposition~\ref{prop:nsf-regularity} a uniform-in-$\Kn$ global $H^7_3(\R^6)$ energy closure (building on the global spatial theory of~\cite{JXZ2018} and the weighted non-cutoff estimates of~\cite{AMUXY2012Soft, AMUXY2011Hard, AMUXY2011Qual}), exact nonnegativity $F^{\Kn} \ge 0$ via Lemma~\ref{lem:local-H7-nonneg} and~\cite[Proposition~5.1]{AMUXY2011Qual} from strictly positive local-Maxwellian initial data, and a direct verification of the exact Chapman--Enskog transport coefficients~\eqref{eq:intro-nu-kappa} and incompressible Navier--Stokes--Fourier limit~\eqref{eq:nsf-intro}. Combining Proposition~\ref{prop:nsf-regularity}, Lemma~\ref{lem:H7-to-loc}, and Proposition~\ref{prop:localization} along a diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)$ then proves Theorem~\ref{thm:nsf-newton}.

\subsection{Uniform-in-\texorpdfstring{$\Kn$}{Kn} weighted regularity, nonnegativity, and exact transport coefficients}\label{subsec:nsf-regularity}

Consider the diffusive-scaled non-cutoff Boltzmann equation (corresponding to~\eqref{eq:boltz-scaled} with $\sigma = 1$):
\begin{equation}\label{eq:nsf-boltz}
\partial_t F^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x F^{\Kn} = \frac{1}{\Kn^2} \Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, \infty) \times \R^3 \times \R^3.
\end{equation}
Writing $F^{\Kn}(t, x, v) = M(v) + \Kn M(v)^{1/2} g^{\Kn}(t, x, v)$ with $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ and using the hemisphere-folded star-first operators $\Gamma_p, L_{1, p}, L_{2, p}, L_p$ of~\eqref{eq:Gamma-L-folded} (since $\Qncsym(F^{\Kn}, F^{\Kn}) = \Qnc(F^{\Kn}, F^{\Kn})$), equation~\eqref{eq:nsf-boltz} is equivalent to
\begin{equation}\label{eq:nsf-g-pde}
\partial_t g^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x g^{\Kn} + \frac{1}{\Kn^2} L_p g^{\Kn} = \frac{1}{\Kn} \Gamma_p(g^{\Kn}, g^{\Kn}), \qquad g^{\Kn}\big|_{t = 0} = g_{\Kn, 0}.
\end{equation}

We adopt the macro-micro decomposition and non-isotropic norms of~\cite{AMUXY2012Soft, AMUXY2011Hard, JXZ2018}. Let $P : L^2(\R^3_v) \to \ker L_p = \operatorname{span}\{M^{1/2}, v_i M^{1/2}, |v|^2 M^{1/2}\}$ be the $L^2(\R^3_v)$-orthogonal projection, and decompose $g = g_1 + g_2$ with $g_1 := P g$ and $g_2 := (I - P) g$, where
\begin{equation}\label{eq:nsf-macro-decomp}
g_1(t, x, v) = \left(\rho_g(t, x) + u_g(t, x) \cdot v + \theta_g(t, x)\frac{|v|^2 - 3}{2}\right) M(v)^{1/2} = \big(a_g + b_g \cdot v + c_g |v|^2\big) M(v)^{1/2},
\end{equation}
with $A(g) := (a_g, b_g, c_g) = (\rho_g - \frac{3}{2}\theta_g,\, u_g,\, \frac{1}{2}\theta_g)$ and
\begin{equation}\label{eq:nsf-moments-def}
\rho_g := \langle g, M^{1/2} \rangle_{L^2_v}, \qquad u_g := \langle g, v M^{1/2} \rangle_{L^2_v}, \qquad \theta_g := \left\langle g, \left(\frac{|v|^2}{3} - 1\right) M^{1/2} \right\rangle_{L^2_v}.
\end{equation}
Recall the weighted norms $\|h\|_{H^k_\ell(\R^6)}$, $\|h\|_{B^k_\ell(\R^6)}$, and $|||\cdot|||_{\Phi_{\gamma_p}}$ from Subsection~\ref{subsec:global-maxwellian}, and set $\|h\|_{X^N(\R^6)}^2 := \sum_{|\alpha| \le N} \int_{\R^3} |||\partial_x^\alpha h(x, \cdot)|||_{\Phi_{\gamma_p}}^2 \dd x$. Note that~\cite[Eq.~(1.6)]{JXZ2018} writes a triple norm $|||\cdot|||_{\mathrm{JXZ}}$ with $M_*^2$ and $(M' - M)^2$ in place of $M_*$ and $(M'^{1/2} - M^{1/2})^2$ in~\eqref{eq:amuxy-triple-norm}. As established in~\cite[Section~2.3, Eq.~(2.20) and Proposition~2.4]{AMUXY2012Soft} (and recalled in~\cite[p.~11]{AMUXY2011Qual}), replacing $M$ by any positive power $M^\rho$ ($\rho > 0$; here $\rho = 2$, up to the normalization constant $(2\pi)^{-3/2}$) produces an equivalent non-isotropic norm: there exists a constant $C_{\mathrm{JXZ, eq}} = C_{\mathrm{JXZ, eq}}(p) \ge 1$ such that $C_{\mathrm{JXZ, eq}}^{-1} |||h|||_{\Phi_{\gamma_p}}^2 \le |||h|||_{\mathrm{JXZ}}^2 \le C_{\mathrm{JXZ, eq}} |||h|||_{\Phi_{\gamma_p}}^2$. Hence all spatial dissipation functionals of~\cite[Eq.~(1.8)]{JXZ2018},
\begin{equation}\label{eq:jxz-functionals}
E_N(g) := \|g\|_{H^N(\R^3_x; L^2(\R^3_v))}, \qquad C_N(g) := \|\nabla_x A(g)\|_{H^{N - 1}(\R^3_x)}, \qquad D_N(g) := \|g_2\|_{X^N(\R^6)},
\end{equation}
are equivalent under either triple norm (writing $D_N^{\mathrm{JXZ}}(g)$ for the same functional evaluated with $|||\cdot|||_{\mathrm{JXZ}}$, so $C_{\mathrm{JXZ, eq}}^{-1} D_N(g)^2 \le D_N^{\mathrm{JXZ}}(g)^2 \le C_{\mathrm{JXZ, eq}} D_N(g)^2$). For every $p > 2$, $\ell := 3$ satisfies $\ell = 3 > \frac{5}{2} > \frac{3}{2} + 1 - \frac{2}{p} = \frac{3}{2} + 2 s_p + \gamma_p$.

\begin{proposition}[Uniform-in-$\Kn$ global $H^7_3(\R^6)$ closure, nonnegativity, and incompressible NSF limit]\label{prop:nsf-regularity}
Let $p > 2$. There exist constants $\delta_1 = \delta_1(p) > 0$ and $C_p < \infty$ (independent of $\Kn \in (0, 1)$) such that for any initial fluid data $(\rho_0, u_0, \theta_0) \in H^8(\R^3; \R \times \R^3 \times \R)$ obeying $\|(\rho_0, u_0, \theta_0)\|_{H^8(\R^3)} \le \delta_1$, setting the strictly positive local-Maxwellian initial density
\begin{equation}\label{eq:nsf-local-maxwellian}
\begin{aligned}
F^{\Kn}_{\mathrm{in}}(x, v) &:= M\big[1 + \Kn \rho_0(x),\; \Kn u_0(x),\; 1 + \Kn \theta_0(x)\big](v) > 0, \\
g_{\Kn, 0}(x, v) &:= \frac{F^{\Kn}_{\mathrm{in}}(x, v) - M(v)}{\Kn M(v)^{1/2}},
\end{aligned}
\end{equation}
the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform-in-$\Kn$ global nonnegative classical solutions:} For every $\Kn \in (0, 1)$, the Cauchy problem~\eqref{eq:nsf-boltz} with $F^{\Kn}|_{t = 0} = F^{\Kn}_{\mathrm{in}}$ admits a global nonnegative classical solution $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \in C^1([0, \infty) \times \R^3 \times \R^3)$---unique on every $[0, T]$ among nonnegative solutions in the rescaled space $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ of~\cite[Theorem~1.2]{AMUXY2011Qual} (and coinciding with the global $H^8(\R^3_x; L^2(\R^3_v))$ solution of~\cite[Theorems~1.1 and~2.5]{JXZ2018})---satisfying
\begin{equation}\label{eq:nsf-global-bound}
\begin{aligned}
&\sup_{t \ge 0} \Big(\|g^{\Kn}(t)\|_{H^8(\R^3_x; L^2(\R^3_v))}^2 + \|g^{\Kn}(t)\|_{H^7_3(\R^6)}^2\Big) \\
&\quad + \int_0^\infty \left(\frac{1}{\Kn^2} \|(I - P) g^{\Kn}(t)\|_{B^7_3(\R^6)}^2 + \frac{1}{\Kn^2} D_8(g^{\Kn}(t))^2 + C_8(g^{\Kn}(t))^2\right)\dd t \le C_p\,\delta_1^2.
\end{aligned}
\end{equation}
In particular, on every finite interval $[0, T]$ and for every $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$, $F^{\Kn}$ satisfies all hypotheses~\emph{(i)}--\emph{(iii)} of Proposition~\ref{prop:localization} (with $M_F$ independent of $\Kn \in (0, 1)$).
\item \emph{Exact transport coefficients and incompressible NSF limit:} The linearized operator $L_p$ admits unique inverse profiles $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2} \in (\ker L_p)^\perp$ solving $L_p(\hat A_{ij} M^{1/2}) = A_{ij} M^{1/2}$ and $L_p(\hat B_i M^{1/2}) = B_i M^{1/2}$, with strictly positive viscosity and thermal conductivity $\nu_p, \kappa_p > 0$ given by~\eqref{eq:intro-nu-kappa}. Moreover, the incompressible Navier--Stokes--Fourier system~\eqref{eq:nsf-intro} admits a unique global classical solution $(u, \theta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$, and writing $\rho^{\Kn} := \rho_{g^{\Kn}}$, $u^{\Kn} := u_{g^{\Kn}}$, $\theta^{\Kn} := \theta_{g^{\Kn}}$, and $\tilde\theta^{\Kn} := \frac{3}{5}\theta^{\Kn} - \frac{2}{5}\rho^{\Kn}$, one has for every finite $T > 0$, every bounded ball $B_R \subset \R^3$, and every $\eta > 0$:
\begin{equation}\label{eq:nsf-hydro-conv}
\lim_{\Kn \downarrow 0} \sup_{t \in [0, T]} \Big(\big\|\Leray u^{\Kn}(t) - u(t)\big\|_{H^{7 - \eta}(B_R)} + \big\|\tilde\theta^{\Kn}(t) - \theta(t)\big\|_{H^{7 - \eta}(B_R)}\Big) = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We establish~(1) and~(2) in five steps. Throughout, $C > 0$ denotes a generic constant depending only on $p$, never on $\Kn \in (0, 1)$.

\medskip
\noindent\emph{Step 1: Strictly positive local-Maxwellian initial data.}
By Sobolev embedding $H^8(\R^3) \hookrightarrow L^\infty(\R^3)$, choosing $\delta_1 \in (0, 1]$ small enough ensures $\|(\rho_0, u_0, \theta_0)\|_{L^\infty(\R^3)} \le \frac{1}{4}$. Then for every $\Kn \in (0, 1)$ and $x \in \R^3$, $1 + \Kn \rho_0(x) \ge \frac{3}{4} > 0$, $\frac{3}{4} \le 1 + \Kn \theta_0(x) \le \frac{5}{4} < 2$, and $|\Kn u_0(x)| \le \frac{1}{4}$, so $F^{\Kn}_{\mathrm{in}} > 0$ everywhere and
\[
\frac{1}{2(1 + s\Kn \theta_0(x))} - \frac{1}{4} \ge \frac{2}{5} - \frac{1}{4} = \frac{3}{20} > 0 \qquad \forall s \in [0, 1].
\]
Writing $U_0 := (\rho_0, u_0, \theta_0)$ and $\mathcal{M}(U, v) := M[1 + \rho, u, 1 + \theta](v)$, the first- and second-order Taylor integral identities give
\begin{align*}
g_{\Kn, 0}(x, v) &= \int_0^1 \big(D_U \mathcal{M}\big)\big(s\Kn U_0(x), v\big) \cdot U_0(x)\, M(v)^{-1/2} \dd s \\
&= \left(\rho_0(x) + u_0(x) \cdot v + \theta_0(x)\frac{|v|^2 - 3}{2}\right) M(v)^{1/2} + \Kn\, r_{\Kn, 0}(x, v),
\end{align*}
with second-order remainder
\[
r_{\Kn, 0}(x, v) := \int_0^1 (1 - s)\,\big(D_U^2 \mathcal{M}\big)\big(s\Kn U_0(x), v\big)\big[U_0(x), U_0(x)\big]\, M(v)^{-1/2} \dd s.
\]
Completing the square in the Gaussian exponent shows that the smooth parameter family $\mathcal{M}(U, v) M(v)^{-1/2}$ satisfies $\sup_{|U| \le 1/4} |D_U^\gamma \partial_v^\beta (\mathcal{M}(U, v) M(v)^{-1/2})| \le C_{\gamma, \beta} e^{-|v|^2/10}$ for every multi-index of order $|\gamma| + |\beta| \le 10$ (providing the two extra parameter derivatives needed when differentiating $r_{\Kn, 0}$ up to eight times in $x$ while differentiating $U_0$ at most eight times). Because $H^8(\R^3)$ is a Banach algebra, standard Moser composition estimates yield
\begin{equation}\label{eq:init-max-bound}
\|g_{\Kn, 0}\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|g_{\Kn, 0}\|_{H^7_3(\R^6)} \le C_0 \|U_0\|_{H^8(\R^3)} \le C_0 \delta_1,
\end{equation}
and
\begin{equation}\label{eq:init-max-expand}
\|r_{\Kn, 0}\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|r_{\Kn, 0}\|_{H^7_3(\R^6)} \le C_0 \delta_1^2
\end{equation}
uniformly in $\Kn \in (0, 1)$.

\medskip
\noindent\emph{Step 2: Velocity-weight and derivative interpolation for all $p > 2$.}
Because $s_p + \frac{\gamma_p}{2} = \frac{1}{2} - \frac{1}{p} > 0$ for every $p > 2$ (even when $\gamma_p = 1 - \frac{4}{p} < 0$ for soft potentials $2 < p < 4$), \cite[Proposition~2.2]{AMUXY2012Soft} (restated in~\cite[Proposition~2.2]{AMUXY2011Hard}) gives $\|u\|_{H^{s_p}_{\gamma_p/2}(\R^3_v)}^2 + \|u\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)}^2 \le C_p' |||u|||_{\Phi_{\gamma_p}}^2$. We claim that for every $\delta > 0$, every $\ell \ge 0$, and every multi-index $(\alpha, \beta)$:
\begin{align}
\|W_\ell \partial_x^\alpha h\|_{L^2(\R^6)}^2 &\le \delta \|W_\ell \partial_x^\alpha h\|_{B^0_0(\R^6)}^2 + C_{\delta, \ell} \|\partial_x^\alpha h\|_{L^2(\R^6)}^2 && (\beta = 0), \label{eq:interp-beta0} \\
\|W_\ell \partial_x^\alpha \partial_v^\beta h\|_{L^2(\R^6)}^2 &\le \delta \|W_\ell \partial_x^\alpha \partial_v^\beta h\|_{B^0_0(\R^6)}^2 + C_{\delta, \ell} \sum_{|\beta'| = |\beta| - 1} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} h\|_{L^2(\R^6)}^2 && (|\beta| \ge 1). \label{eq:interp-beta1}
\end{align}
Indeed, for~\eqref{eq:interp-beta0}, splitting $v \in \R^3$ at $|v| \le R_0$ versus $|v| > R_0$ gives
\[
\|W_\ell \partial_x^\alpha h\|_{L^2_v}^2 \le \vbr{R_0}^{2\ell} \|\partial_x^\alpha h\|_{L^2_v}^2 + \vbr{R_0}^{-(2 s_p + \gamma_p)} \|W_\ell \partial_x^\alpha h\|_{L^2_{s_p + \gamma_p/2}}^2,
\]
and choosing $R_0$ so that $C_p' \vbr{R_0}^{-(2 s_p + \gamma_p)} \le \delta$ and integrating in $x$ proves~\eqref{eq:interp-beta0}. For~\eqref{eq:interp-beta1}, set $u := W_\ell \partial_x^\alpha \partial_v^\beta h$ and choose a smooth radial cutoff $\chi_{R_0} \in C^\infty_c(B_{2 R_0})$ with $0 \le \chi_{R_0} \le 1$ and $\chi_{R_0} \equiv 1$ on $B_{R_0}$, so $\|u\|_{L^2_v}^2 \le 2\|\chi_{R_0} u\|_{L^2_v}^2 + 2\|(1 - \chi_{R_0}) u\|_{L^2_v}^2$. Choosing $R_0 = R_0(\delta)$ large enough gives $\|(1 - \chi_{R_0}) u\|_{L^2_v}^2 \le C_p' \vbr{R_0}^{-(2 s_p + \gamma_p)} |||u|||_{\Phi_{\gamma_p}}^2 \le \frac{\delta}{4} |||u|||_{\Phi_{\gamma_p}}^2$. On $|v| \le 2 R_0$, multiplication by the smooth compactly supported factor $\chi_{R_0}(v)\vbr{v}^{-\gamma_p/2} \in C^\infty_c(\R^3_v)$ is a bounded fractional Sobolev multiplier on $H^{s_p}(\R^3_v)$, giving $\|\chi_{R_0} u\|_{H^{s_p}_v}^2 \le C(R_0) \|u\|_{H^{s_p}_{\gamma_p/2}}^2 \le C'(R_0) |||u|||_{\Phi_{\gamma_p}}^2$. Interpolating $L^2(\R^3_v)$ between $H^{s_p}(\R^3_v)$ and $H^{-1}(\R^3_v)$ therefore yields for any $\delta_2 > 0$:
\[
\|\chi_{R_0} u\|_{L^2_v}^2 \le \delta_2 \|\chi_{R_0} u\|_{H^{s_p}_v}^2 + C_{\delta_2} \|\chi_{R_0} u\|_{H^{-1}_v}^2 \le \delta_2 C'(R_0) |||u|||_{\Phi_{\gamma_p}}^2 + C_{\delta_2, R_0, \ell} \sum_{|\beta'| = |\beta| - 1} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} h\|_{L^2_v}^2,
\]
where the last step writes $\beta = \beta' + e_j$ and uses $\|\chi_{R_0} W_\ell \partial_{v_j} f\|_{H^{-1}_v} \lesssim_{R_0, \ell} \|W_\ell f\|_{L^2_v}$. Choosing $\delta_2 C'(R_0) \le \frac{\delta}{4}$, multiplying by $2$, summing the two squared terms, and integrating in $x$ proves~\eqref{eq:interp-beta1}.

\medskip
\noindent\emph{Step 3: Uniform-in-$\Kn$ global $H^7_3(\R^6)$ a priori closure.}
Let $g^{\Kn}$ solve~\eqref{eq:nsf-g-pde} on an interval $[0, T_*]$ with $g^{\Kn} \in L^\infty([0, T_*]; H^8(\R^3_x; L^2(\R^3_v)) \cap H^7_3(\R^6))$, $D_8(g^{\Kn}) \in L^2([0, T_*])$, and $g_2 = (I - P) g^{\Kn} \in L^2([0, T_*]; B^7_3(\R^6))$. Fix $\ell = 3$, and for every multi-index $(\alpha, \beta)$ with $|\alpha| + |\beta| \le 7$, apply $W_\ell \partial_x^\alpha \partial_v^\beta (I - P)$ to~\eqref{eq:nsf-g-pde}:
\[
\partial_t(W_\ell \partial_x^\alpha \partial_v^\beta g_2) + \frac{1}{\Kn} v \cdot \nabla_x(W_\ell \partial_x^\alpha \partial_v^\beta g_2) + \frac{1}{\Kn^2} L_{1, p}(W_\ell \partial_x^\alpha \partial_v^\beta g_2) = \sum_{j = 1}^5 \mathcal{M}_j^{\alpha, \beta},
\]
where
\begin{align*}
\mathcal{M}_1^{\alpha, \beta} &:= \frac{1}{\Kn} W_\ell \partial_x^\alpha \partial_v^\beta \Gamma_p(g^{\Kn}, g^{\Kn}), &
\mathcal{M}_2^{\alpha, \beta} &:= \frac{1}{\Kn} W_\ell \partial_x^\alpha \partial_v^\beta [P, v \cdot \nabla_x] g^{\Kn}, \\
\mathcal{M}_3^{\alpha, \beta} &:= -\frac{1}{\Kn} \sum_{i : \beta_i \ge 1} \beta_i \partial_{x_i}\big(W_\ell \partial_x^\alpha \partial_v^{\beta - e_i} g_2\big), &
\mathcal{M}_4^{\alpha, \beta} &:= -\frac{1}{\Kn^2} [W_\ell \partial_x^\alpha \partial_v^\beta, L_{1, p}] g_2,
\end{align*}
and $\mathcal{M}_5^{\alpha, \beta} := -\frac{1}{\Kn^2} W_\ell \partial_x^\alpha \partial_v^\beta L_{2, p} g_2$. By the estimates below, each $\mathcal{M}_j^{\alpha, \beta}$ and $L_{1, p}(W_\ell \partial_x^\alpha \partial_v^\beta g_2)$ lie in $L^2([0, T_*]; (B^0_0(\R^6))^*)$, so Lemma~\ref{lem:local-H7-nonneg}(1) rigorously justifies the integrated $L^2(\R^6)$ pairing with $U := W_\ell \partial_x^\alpha \partial_v^\beta g_2$ (written in differential form for brevity). Applying~\cite[Proposition~2.1]{AMUXY2012Soft} and~\cite[Lemma~3.1]{AMUXY2011Hard} (as in~\cite[Eq.~(4.8)]{AMUXY2011Hard}, using the homogeneous unsquared projection bound $\|P(W_\ell \partial_x^\alpha \partial_v^\beta g_2)\|_{B^0_0} \le C \|\partial_x^\alpha g_2\|_{L^2(\R^6)} \le C D_8(g^{\Kn})$ obtained by integrating $v$-derivatives onto the smooth Gaussian basis of $\ker L_p$, which corrects the printed square typo in~\cite[Lemma~3.1]{AMUXY2011Hard}, since $|\alpha| \le 7 < 8$ and $\gamma_p + 2 s_p > 0$) yields
\begin{equation}\label{eq:nsf-micro-base}
\frac{1}{2} \frac{\dd}{\dd t} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{L^2(\R^6)}^2 + \frac{c_0}{\Kn^2} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0(\R^6)}^2 \le \frac{C}{\Kn^2} D_8(g^{\Kn})^2 + \sum_{j = 1}^5 |M_j^{\alpha, \beta}|,
\end{equation}
where $M_j^{\alpha, \beta} := \langle \mathcal{M}_j^{\alpha, \beta}, W_\ell \partial_x^\alpha \partial_v^\beta g_2 \rangle_{L^2(\R^6)}$. We estimate each $M_j^{\alpha, \beta}$ with exact $\Kn$ powers (letting $\delta > 0$ be an arbitrary small absorption constant):
\begin{itemize}
\item \emph{Term $M_1^{\alpha, \beta}$ (nonlinear collision):} Splitting $g^{\Kn} = g_1 + g_2$ into $M_{111} + M_{112} + M_{121} + M_{122}$ exactly as in~\cite[Section~4.2]{AMUXY2011Hard} (using~\cite[Propositions~2.3, 2.5, and~3.2]{AMUXY2011Hard} with $k = 7 \ge 6$ and $\ell = 3 > \frac{3}{2} + 2 s_p + \gamma_p$---note that for $\ell = 3 \ge 1$,~\cite[Proposition~2.5]{AMUXY2011Hard} follows from~\cite[Proposition~3.13, Eq.~(3.6)]{AMUXY2012Soft}, using $\gamma_p + 2 s_p > 0$ to absorb the extra minimum terms---together with~\cite[Lemma~2.1]{JXZ2018} for $\|\partial_x^\alpha(A^2)\|_{L^2(\R^3)} \lesssim \|\nabla_x A\|_{H^6(\R^3)}\|A\|_{H^7(\R^3)}$, which holds also at $\alpha = 0$ via $\|A\|_{L^4}^2 \le \|A\|_{L^2}^{1/2}\|A\|_{L^6}^{3/2} \lesssim \|A\|_{L^2}^{1/2}\|\nabla_x A\|_{L^2}^{3/2} \le \|A\|_{H^1}\|\nabla_x A\|_{L^2}$):
\begin{align*}
|M_{111}| &\le \frac{C}{\Kn} \|\nabla_x A(g^{\Kn})\|_{H^6(\R^3)} \|A(g^{\Kn})\|_{H^7(\R^3)} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0} \\
&\le \frac{\delta}{\Kn^2} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0}^2 + C_\delta E_8(g^{\Kn})^2 C_8(g^{\Kn})^2, \\
|M_{112}| + |M_{121}| &\le \frac{C}{\Kn} \|A(g^{\Kn})\|_{H^7(\R^3)} \|g_2\|_{B^7_\ell(\R^6)}^2 \le \frac{C}{\Kn} E_8(g^{\Kn}) \|g_2\|_{B^7_\ell(\R^6)}^2, \\
|M_{122}| &\le \frac{C}{\Kn} \|g_2\|_{H^7_\ell(\R^6)} \|g_2\|_{B^7_\ell(\R^6)}^2.
\end{align*}
\item \emph{Term $M_2^{\alpha, \beta}$ (macro-micro transport commutator):} Since $[P, v \cdot \nabla_x] g^{\Kn} = P(v \cdot \nabla_x g_2) - (I - P)(v \cdot \nabla_x g_1)$ is a finite linear combination of smooth Gaussian functions of $v$ multiplied by $\nabla_x A(g^{\Kn})$ or $\langle v \cdot \nabla_x g_2, \psi M^{1/2}\rangle_{L^2_v}$, we have $\|W_\ell \partial_x^\alpha \partial_v^\beta [P, v \cdot \nabla_x] g^{\Kn}\|_{L^2(\R^6)} \le C\big(\|\nabla_x \partial_x^\alpha A(g^{\Kn})\|_{L^2(\R^3)} + \|\nabla_x \partial_x^\alpha g_2\|_{L^2(\R^6)}\big)$. Because $|\alpha| \le 7 \implies |\alpha| + 1 \le 8 = N$, this is bounded by $C\big(C_8(g^{\Kn}) + D_8(g^{\Kn})\big)$ with \emph{zero derivative loss}. Cauchy--Schwarz gives
\[
|M_2^{\alpha, \beta}| \le \frac{\delta}{\Kn^2} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0(\R^6)}^2 + C_\delta\big(C_8(g^{\Kn})^2 + D_8(g^{\Kn})^2\big).
\]
\item \emph{Term $M_3^{\alpha, \beta}$ (velocity-transport commutator, $|\beta| \ge 1$):} By Cauchy--Schwarz and $\|u\|_{L^2} \lesssim \|u\|_{B^0_0}$ ($\gamma_p + 2 s_p > 0$),
\[
|M_3^{\alpha, \beta}| \le \frac{\delta}{\Kn^2} \|W_\ell \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0}^2 + C_\delta \sum_{i : \beta_i \ge 1} \|W_\ell \partial_x^{\alpha + e_i} \partial_v^{\beta - e_i} g_2\|_{B^0_0}^2,
\]
where each right-hand multi-index satisfies $|\alpha + e_i| + |\beta - e_i| = |\alpha| + |\beta| \le 7$, strictly lower velocity order $|\beta - e_i| = |\beta| - 1$, and $C_\delta \le C_\delta \Kn^{-2}$ (since $\Kn \le 1$).
\item \emph{Term $M_4^{\alpha, \beta}$ ($L_{1, p}$-commutator):} Since $\partial_x^\alpha$ commutes with $L_{1, p}$, note that the purely velocity version of~\cite[Proposition~3.4]{AMUXY2011Hard} (which for $\ell = 3 \ge 1$ also follows directly from~\cite[Proposition~3.13, Eq.~(3.6)]{AMUXY2012Soft} and~\cite[Proposition~4.8]{AMUXY2012Soft}, as noted in Step~A of the proof of Lemma~\ref{lem:local-H7-nonneg}(2)) follows directly by testing on a broad normalized spatial cutoff $R^{-3/2}\zeta(x/R)$ times a velocity function and letting $R \to \infty$ (sending spatial derivatives to $0$). Applying this estimate pointwise in $x$ to $\partial_x^\alpha g_2(x, \cdot)$, integrating in $x$, and invoking~\eqref{eq:interp-beta0}--\eqref{eq:interp-beta1} (on every top-order velocity derivative $|\beta'| = |\beta|$ when $|\beta| \ge 1$) yields:
\begin{align*}
|M_4^{\alpha, 0}| &\le \frac{2\delta}{\Kn^2} \|W_\ell \partial_x^\alpha g_2\|_{B^0_0}^2 + \frac{C_\delta}{\Kn^2} D_8(g^{\Kn})^2 && (\beta = 0), \\
|M_4^{\alpha, \beta}| &\le \frac{2\delta}{\Kn^2} \sum_{|\beta'| = |\beta|} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} g_2\|_{B^0_0}^2 + \frac{C_\delta}{\Kn^2} \sum_{|\beta'| \le |\beta| - 1} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} g_2\|_{B^0_0}^2 && (|\beta| \ge 1).
\end{align*}
\item \emph{Term $M_5^{\alpha, \beta}$ (compact part $L_{2, p}$):} Applying the same velocity-only reduction directly to~\cite[Proposition~3.3]{AMUXY2011Hard} (also verified directly for $s_p < \frac{1}{2}$ in Step~A of the proof of Lemma~\ref{lem:local-H7-nonneg}(2)) with weight $0$ on $L_{2, p}$ and test function $h = W_{2\ell} \partial_x^\alpha \partial_v^\beta g_2$ (absorbing the polynomial factor $W_{2\ell}$ into the Gaussian weight $M^{1/10^4}$ via $\|M^{1/10^4} W_{2\ell} u\|_{L^2_v} \le C_\ell \|u\|_{L^2_v}$, after truncating rough tests by density in the weighted pairing) yields $|M_5^{\alpha, \beta}| \le \frac{C}{\Kn^2} \sum_{|\beta'| \le |\beta|} \|\partial_x^\alpha \partial_v^{\beta'} g_2\|_{L^2(\R^6)}^2$. Applying~\eqref{eq:interp-beta1} to every top-order term $|\beta'| = |\beta|$ when $|\beta| \ge 1$ (and $\|\partial_x^\alpha g_2\|_{L^2} \lesssim D_8(g^{\Kn})$ when $\beta = 0$) gives
\begin{align*}
|M_5^{\alpha, 0}| &\le \frac{C}{\Kn^2} D_8(g^{\Kn})^2 && (\beta = 0), \\
|M_5^{\alpha, \beta}| &\le \frac{\delta}{\Kn^2} \sum_{|\beta'| = |\beta|} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} g_2\|_{B^0_0}^2 + \frac{C_\delta}{\Kn^2} \sum_{|\beta'| \le |\beta| - 1} \|W_\ell \partial_x^\alpha \partial_v^{\beta'} g_2\|_{B^0_0}^2 && (|\beta| \ge 1).
\end{align*}
\end{itemize}

Fix $\delta := \frac{c_0}{16 \cdot 36}$ (noting that at most $\binom{j + 2}{2} \le \binom{9}{2} = 36$ velocity multi-indices share a fixed order $|\beta| = j \le 7$, all carrying the same weight $\lambda_j$ below) and define the hierarchically weighted microscopic energy and dissipation functionals
\begin{align*}
\mathcal{H}_{7, 3}(g_2) &:= \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \|W_3 \partial_x^\alpha \partial_v^\beta g_2\|_{L^2(\R^6)}^2, \\
\mathcal{B}_{7, 3}(g_2) &:= \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \|W_3 \partial_x^\alpha \partial_v^\beta g_2\|_{B^0_0(\R^6)}^2,
\end{align*}
with geometric weights $\lambda_j := b^j$ ($j = 0, \dots, 7$). Choosing $b \in (0, \frac{1}{2})$ small relative to all finite lower-order coefficients $C_\delta$ and multi-index multiplicities (completely independent of $\Kn$), for every level $i \in \{0, \dots, 6\}$ the total contribution from all higher levels $j \in \{i + 1, \dots, 7\}$ into level $i$ through $M_3^{\alpha, \beta}, M_4^{\alpha, \beta}, M_5^{\alpha, \beta}$ carries coefficient at most $C_*' \sum_{j = i + 1}^7 b^j \le C_*' \frac{b}{1 - b} \lambda_i \le \frac{c_0}{4} \lambda_i$, and is therefore absorbed directly into $\frac{c_0}{4\Kn^2}$ times level $i$'s own dissipation with zero $\Kn$ loss. Summing~\eqref{eq:nsf-micro-base} with weights $\lambda_j$ yields constants $c_1, C_1, C_2 > 0$ (depending only on $p$, independent of $\Kn \in (0, 1)$) such that whenever $E_8(g^{\Kn}) \le 1$,
\begin{equation}\label{eq:H73-diff-ineq}
\begin{aligned}
\frac{\dd}{\dd t} \mathcal{H}_{7, 3}(g_2) + \frac{c_1}{\Kn^2} \mathcal{B}_{7, 3}(g_2)
&\le C_1 \left(\frac{1}{\Kn^2} D_8(g^{\Kn})^2 + C_8(g^{\Kn})^2\right) \\
&\quad + \frac{C_2}{\Kn} \Big(E_8(g^{\Kn}) + \mathcal{H}_{7, 3}(g_2)^{1/2}\Big) \mathcal{B}_{7, 3}(g_2)
\end{aligned}
\end{equation}
(understood in integrated form on every $[t_1, t_2] \subset [0, T_*]$ via Lemma~\ref{lem:local-H7-nonneg}(1)). Notice that $\frac{1}{\Kn} \le \frac{1}{\Kn^2}$ for all $\Kn \in (0, 1)$; thus the nonlinear factor carries an extra favorable factor of $\Kn$ relative to the $\frac{c_1}{\Kn^2}$ dissipation.

\medskip
\noindent\emph{Step 4: Global spatial solution, local nonnegative $H^7_3$ construction, coincidence, and proof of~(1).}
First, for every $\Kn \in (0, 1)$,~\cite[Theorems~1.1, 2.5, and~3.2]{JXZ2018} apply directly at $N = 8 \ge 2$ (and at $N = 7 \ge 2$). Choosing $\delta_1$ small enough that $C_0 \delta_1 \le \delta_{\mathrm{JXZ}}$ in~\eqref{eq:init-max-bound} yields a global solution $g^{\Kn}_{\mathrm{JXZ}} \in L^\infty([0, \infty); H^8(\R^3_x; L^2(\R^3_v)))$ of~\eqref{eq:nsf-g-pde} for every $\Kn \in (0, 1)$ satisfying
\begin{equation}\label{eq:jxz-global-use}
\sup_{t \ge 0} E_8\big(g^{\Kn}_{\mathrm{JXZ}}(t)\big)^2 + c_{\mathrm{JXZ}} \int_0^\infty \left(\frac{1}{\Kn^2} D_8\big(g^{\Kn}_{\mathrm{JXZ}}(t)\big)^2 + C_8\big(g^{\Kn}_{\mathrm{JXZ}}(t)\big)^2\right)\dd t \le C_{\mathrm{JXZ}} C_0^2 \delta_1^2,
\end{equation}
with $c_{\mathrm{JXZ}}, C_{\mathrm{JXZ}} > 0$ independent of $\Kn \in (0, 1)$ (where~\eqref{eq:jxz-global-use} follows from the modified-energy equivalence $c_1 E_8 \le \mathcal{E}_8 \le c_2 E_8$ and integrated small-data differential inequality of~\cite[Theorem~3.2, Eqs.~(3.20)--(3.23)]{JXZ2018} with general equivalence constants, rather than the literal unit constant printed in~\cite[Eq.~(1.10)]{JXZ2018}, and $c_{\mathrm{JXZ}}$ absorbs the triple-norm equivalence constant $C_{\mathrm{JXZ, eq}}$ converting $D_8^{\mathrm{JXZ}}$ to $D_8$). Observe that for \emph{any} distributional solution $h \in L^\infty([a, b]; H^N(\R^3_x; L^2(\R^3_v)))$ of~\eqref{eq:nsf-g-pde} ($N \in \{7, 8\}$) with $D_N(h) \in L^2([a, b])$ (noting that $\|h\|_{X^N} \le \|P h\|_{X^N} + \|(I - P) h\|_{X^N} \lesssim E_N(h) + D_N(h)$, so $h \in L^2([a, b]; X^N(\R^6))$), pairing~\eqref{eq:nsf-g-pde} with $\varphi \in \mathcal{S}(\R^6)$ ($\|\varphi\|_{H^1_1(\R^6)} \le 1$) via~\cite[Propositions~2.1, 2.2, and~3.4]{AMUXY2012Soft} and $H^2(\R^3_x; \mathcal{H}_p) \hookrightarrow L^\infty(\R^3_x; \mathcal{H}_p)$ bounds $|\langle v \cdot \nabla_x h, \varphi \rangle| \le E_N(h)\|\varphi\|_{H^1_1}$, $|\langle L_p h, \varphi \rangle| \lesssim D_N(h)\|\varphi\|_{H^1_1}$, and $|\langle \Gamma_p(h, h), \varphi \rangle| \lesssim \|h\|_{X^2} \|h\|_{X^0} \|\varphi\|_{B^0_0} \lesssim (E_N(h)^2 + D_N(h)^2)\|\varphi\|_{H^1_1}$, whence $\partial_t h \in L^1([a, b]; H^{-1}_{-1}(\R^6))$. Thus $h$ admits a unique continuous representative in $C([a, b]; H^{-1}_{-1}(\R^6))$, which by weak compactness in the Hilbert space $H^N(\R^3_x; L^2(\R^3_v))$ belongs to $C_w([a, b]; H^N(\R^3_x; L^2(\R^3_v)))$ and obeys $E_N(h(t)) \le \operatorname*{ess\,sup}_{[a, b]} E_N(h)$ at \emph{every} $t \in [a, b]$. In particular, $g^{\Kn}_{\mathrm{JXZ}}(t_0) \in H^8(\R^3_x; L^2(\R^3_v))$ is unambiguously defined at every meeting time $t_0 \ge 0$.

Second, fix $\eta_* > 0$ so that $C_2 \eta_* \le \frac{c_1}{4}$ in~\eqref{eq:H73-diff-ineq}, and let $C_{\mathrm{proj}} \ge 1$ and $C_1' \ge 1$ satisfy $\mathcal{H}_{7, 3}((I - P) h)^{1/2} \le C_{\mathrm{proj}} \|h\|_{H^7_3(\R^6)}$ and $\|P h\|_{H^7_3(\R^6)} \le C_1' E_8(h)$. Let $(\delta_{\mathrm{loc}}^{\mathrm{JXZ}}, T_{\mathrm{loc}}^{\mathrm{JXZ}})$ be the local uniqueness thresholds of~\cite[Theorem~2.5]{JXZ2018} at $N = 7$ (valid directly for all $\Kn \in (0, 1)$, giving uniqueness on $[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]$ inside $\sup_{[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]} E_7^2 + \Kn^{-2}\int_0^{T_{\mathrm{loc}}^{\mathrm{JXZ}}} (D_7^{\mathrm{JXZ}})^2 \dd t \le 4(\delta_{\mathrm{loc}}^{\mathrm{JXZ}})^2$), and let $(\delta_{\mathrm{JXZ}, 7}, c_{\mathrm{JXZ}, 7}, C_{\mathrm{JXZ}, 7})$ be the $\Kn$-independent global existence constants of~\cite[Theorems~1.1 and~3.2]{JXZ2018} at $N = 7$ (in the $D_7^{\mathrm{JXZ}}$ norm). Notice that because $W_{-3}(v) = \vbr{v}^{-3}$ satisfies $0 < W_{-3} \le 1$ and is $C$-Lipschitz on $\R^3_v$, the exact same $J_1, J_2$ estimate as for $\chi_R(v)$ in Lemma~\ref{lem:local-H7-nonneg}(1) yields $|||W_{-3} u|||_{\Phi_{\gamma_p}} \le C |||u|||_{\Phi_{\gamma_p}}$; applying this to $u = W_3 \partial_x^\alpha h$, bounding $|||P\partial_x^\alpha h|||_{\Phi_{\gamma_p}} \lesssim \|\partial_x^\alpha h\|_{L^2_v} \lesssim |||\partial_x^\alpha h|||_{\Phi_{\gamma_p}}$, and multiplying by $C_{\mathrm{JXZ, eq}}$ yields a constant $C_{\mathrm{eq}} = C_{\mathrm{eq}}(p) \ge 1$ such that
\[
D_7^{\mathrm{JXZ}}(h)^2 \le C_{\mathrm{eq}} \|h\|_{B^7_3(\R^6)}^2.
\]
Applying Lemma~\ref{lem:local-H7-nonneg}(2) at $\ell = 3$ with tolerance
\[
\epsilon_{\max} := \min\!\left(\frac{\eta_*}{C_{\mathrm{proj}}},\; \delta_{\mathrm{JXZ}, 7},\; \frac{\delta_{\mathrm{loc}}^{\mathrm{JXZ}}}{\sqrt{1 + C_{\mathrm{eq}} + C_{\mathrm{JXZ}, 7}/\min(1, c_{\mathrm{JXZ}, 7})}}\right)
\]
furnishes $\Kn$-independent constants $(\epsilon_0, \tau_0, \eta_0)$ (shrinking $\tau_0 \le T_{\mathrm{loc}}^{\mathrm{JXZ}}$ if needed) such that from any meeting time $t_0 \ge 0$ where $g^{\Kn}_{\mathrm{JXZ}}(t_0) = g_{\mathrm{in}} \in H^7_3(\R^6)$ satisfies $\|g_{\mathrm{in}}\|_{H^7_3(\R^6)} \le \eta_0$ and $F_{\mathrm{in}} = M + \Kn M^{1/2} g_{\mathrm{in}} \ge 0$, setting $t_1 := t_0 + \tau_0\Kn^2 \le t_0 + T_{\mathrm{loc}}^{\mathrm{JXZ}}$ and $g^{\Kn}(t, x, v) := \check g((t - t_0)/\Kn^2, x, v)$ yields a solution $g^{\Kn} \in C([t_0, t_1]; H^7_3(\R^6)) \cap L^2([t_0, t_1]; B^7_3(\R^6))$ of~\eqref{eq:nsf-g-pde} with $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \ge 0$ everywhere on $[t_0, t_1] \times \R^6$ obeying $\sup_{[t_0, t_1]} \mathcal{H}_{7, 3}(g_2)^{1/2} \le C_{\mathrm{proj}}\epsilon_0 \le \eta_*$ and
\[
\sup_{t \in [t_0, t_1]} E_7(g^{\Kn}(t))^2 + \frac{1}{\Kn^2} \int_{t_0}^{t_1} D_7^{\mathrm{JXZ}}(g^{\Kn}(t))^2 \dd t \le (1 + C_{\mathrm{eq}})\epsilon_0^2
\]
(where $\dd t = \Kn^2 \dd\tau$ cancels $\Kn^{-2}$ identically). To apply~\cite[Theorem~2.5]{JXZ2018} on its \emph{exact} stated interval $[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]$, observe that the continuous endpoint trace satisfies $E_7(g^{\Kn}(t_1)) \le \|g^{\Kn}(t_1)\|_{H^7_3(\R^6)} \le \epsilon_0 \le \delta_{\mathrm{JXZ}, 7}$; thus~\cite[Theorems~1.1 and~3.2]{JXZ2018} at $N = 7$ provide a global solution $\hat g \in C_w([t_1, \infty); H^7(\R^3_x; L^2(\R^3_v))) \cap C([t_1, \infty); H^{-1}_{-1}(\R^6))$ of~\eqref{eq:nsf-g-pde} with $\hat g(t_1) = g^{\Kn}(t_1)$ and
\[
\sup_{t \ge t_1} E_7(\hat g(t))^2 + \frac{1}{\Kn^2} \int_{t_1}^\infty D_7^{\mathrm{JXZ}}(\hat g(t))^2 \dd t \le \frac{C_{\mathrm{JXZ}, 7}}{\min(1, c_{\mathrm{JXZ}, 7})} \epsilon_0^2.
\]
Concatenating $g^{\Kn}$ on $[t_0, t_1]$ with $\hat g$ on $[t_1, t_0 + T_{\mathrm{loc}}^{\mathrm{JXZ}}]$ yields a function $\tilde g^{\Kn}$ whose left and right $C(\cdot; H^{-1}_{-1}(\R^6))$ traces coincide at $t_1$, so $s \mapsto \tilde g^{\Kn}(t_0 + s)$ is a distributional solution of the autonomous Cauchy problem~\eqref{eq:nsf-g-pde} on $[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]$ with initial datum $g_{\mathrm{in}}$ obeying
\begin{align*}
&\sup_{s \in [0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]} E_7\big(\tilde g^{\Kn}(t_0 + s)\big)^2 + \frac{1}{\Kn^2} \int_0^{T_{\mathrm{loc}}^{\mathrm{JXZ}}} D_7^{\mathrm{JXZ}}\big(\tilde g^{\Kn}(t_0 + s)\big)^2 \dd s \\
&\quad \le \left(1 + C_{\mathrm{eq}} + \frac{C_{\mathrm{JXZ}, 7}}{\min(1, c_{\mathrm{JXZ}, 7})}\right)\epsilon_0^2 \le (\delta_{\mathrm{loc}}^{\mathrm{JXZ}})^2.
\end{align*}
Whenever $C_{\mathrm{JXZ}} C_0^2 \delta_1^2 \le \min(1, c_{\mathrm{JXZ}} C_{\mathrm{JXZ, eq}}^{-1})(\delta_{\mathrm{loc}}^{\mathrm{JXZ}})^2$, the shifted global solution $s \mapsto g^{\Kn}_{\mathrm{JXZ}}(t_0 + s)$ satisfies the same Cauchy problem on $[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]$ with $\sup E_7^2 + \Kn^{-2}\int (D_7^{\mathrm{JXZ}})^2 \le 2(\delta_{\mathrm{loc}}^{\mathrm{JXZ}})^2 \le 4(\delta_{\mathrm{loc}}^{\mathrm{JXZ}})^2$, inside the uniqueness ball of~\cite[Theorem~2.5]{JXZ2018} at $N = 7$ (moreover, while the proof in~\cite{JXZ2018} checks Cauchy convergence of the iteration, uniqueness for any two solutions $w := g^{\Kn} - g^{\Kn}_{\mathrm{JXZ}}$ on $[t_0, t_1]$ with $w(t_0) = 0$ also follows directly from Lemma~\ref{lem:local-H7-nonneg}(1) and Gr\"onwall's inequality via the trilinear estimate~\cite[Eq.~(2.3)]{JXZ2018}, since the same trilinear estimate puts the collision source in $L^2([t_0, t_1]; (B^0_0(\R^6))^*)$ and gives $\Kn^{-1}|\langle \Gamma_p(g^{\Kn}, w) + \Gamma_p(w, g^{\Kn}_{\mathrm{JXZ}}), w_2 \rangle_{L^2(\R^6)}| \lesssim \Kn^{-1}(E_2(g^{\Kn}) \|w\|_{B^0_0} + \|w\|_{L^2(\R^6)} \|g^{\Kn}_{\mathrm{JXZ}}\|_{X^2}) \|w_2\|_{B^0_0}$; using $\|w\|_{B^0_0} \lesssim \|w\|_{L^2} + \|w_2\|_{B^0_0}$, absorbing the $E_2(g^{\Kn})\|w_2\|_{B^0_0}^2$ term into the $\Kn^{-2}$ coercivity after shrinking $\epsilon_{\max}$ if needed, and applying Young's inequality leaves $C(E_2(g^{\Kn})^2 + \|g^{\Kn}_{\mathrm{JXZ}}\|_{X^2}^2)\|w\|_{L^2(\R^6)}^2$ with integrable coefficient), forcing $\tilde g^{\Kn}(t_0 + s) \equiv g^{\Kn}_{\mathrm{JXZ}}(t_0 + s)$ on $[0, T_{\mathrm{loc}}^{\mathrm{JXZ}}]$ and hence $g^{\Kn} \equiv g^{\Kn}_{\mathrm{JXZ}}$ on $[t_0, t_1]$.

Third, define the $\Kn$-independent closure constant $\widetilde C_3 > 0$ \emph{before} choosing $\delta_1$ by
\[
\widetilde C_3^2 := C_{\mathrm{proj}}^2 C_0^2 + \frac{C_1 C_{\mathrm{JXZ}}}{c_{\mathrm{JXZ}}} C_0^2,
\]
and now fix $\delta_1 = \delta_1(p) > 0$ small enough that $C_0 \delta_1 \le \min(\delta_{\mathrm{JXZ}}, \eta_0)$, $\widetilde C_3 \delta_1 \le \eta_*$,
\[
C_{\mathrm{JXZ}}^{1/2} C_0 \delta_1 \le \min\!\left(1,\; \frac{c_1}{4 C_2},\; \min\big(1, c_{\mathrm{JXZ}}^{1/2} C_{\mathrm{JXZ, eq}}^{-1/2}\big)\,\delta_{\mathrm{loc}}^{\mathrm{JXZ}}\right), \qquad
\Big(C_1' C_{\mathrm{JXZ}}^{1/2} C_0 + \lambda_7^{-1/2} \widetilde C_3\Big) \delta_1 \le \eta_0.
\]
Inductively, suppose $g^{\Kn} \equiv g^{\Kn}_{\mathrm{JXZ}}$ has been extended to $[0, T_*]$ with $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \ge 0$, $\|g^{\Kn}(T_*)\|_{H^7_3(\R^6)} \le \eta_0$, and $\sup_{[0, T_*]} \mathcal{H}_{7, 3}(g_2)^{1/2} \le \eta_*$. The local step above extends $g^{\Kn} \equiv g^{\Kn}_{\mathrm{JXZ}}$ with $F^{\Kn} \ge 0$ to $[0, T_* + \tau_0 \Kn^2]$ while keeping $\mathcal{H}_{7, 3}(g_2)^{1/2} \le C_{\mathrm{proj}} \epsilon_0 \le \eta_*$ on $[T_*, T_* + \tau_0\Kn^2]$, hence on all of $[0, T_* + \tau_0\Kn^2]$. Inequality~\eqref{eq:H73-diff-ineq} then absorbs its nonlinear term into $\frac{c_1}{2\Kn^2} \mathcal{B}_{7, 3}(g_2)$ (since $C_2(E_8(g^{\Kn}) + \eta_*) \le \frac{c_1}{2}$). Integrating from $0$ to any $t \in [0, T_* + \tau_0\Kn^2]$ via~\eqref{eq:init-max-bound} and~\eqref{eq:jxz-global-use} gives
\[
\mathcal{H}_{7, 3}(g_2(t)) + \frac{c_1}{2\Kn^2} \int_0^t \mathcal{B}_{7, 3}(g_2(s))\dd s \le \mathcal{H}_{7, 3}(g_2(0)) + \frac{C_1 C_{\mathrm{JXZ}}}{c_{\mathrm{JXZ}}} C_0^2 \delta_1^2 \le \widetilde C_3^2 \delta_1^2.
\]
Taking the supremum over $t$ for the first term and evaluating at $t = T_* + \tau_0\Kn^2$ for the second term (each bounded separately by $\widetilde C_3^2 \delta_1^2$) yields
\[
\sup_{t \in [0, T_* + \tau_0\Kn^2]} \mathcal{H}_{7, 3}(g_2(t)) + \frac{c_1}{2\Kn^2} \int_0^{T_* + \tau_0\Kn^2} \mathcal{B}_{7, 3}(g_2(t))\dd t \le 2 \widetilde C_3^2 \delta_1^2.
\]
In particular, $\sup_{[0, T_* + \tau_0\Kn^2]} \mathcal{H}_{7, 3}(g_2)^{1/2} \le \widetilde C_3 \delta_1 \le \eta_*$ and, combining $\|g_2(T_* + \tau_0\Kn^2)\|_{H^7_3} \le \lambda_7^{-1/2}\mathcal{H}_{7, 3}(g_2(T_* + \tau_0\Kn^2))^{1/2} \le \lambda_7^{-1/2} \widetilde C_3 \delta_1$ with $\|g_1(T_* + \tau_0\Kn^2)\|_{H^7_3} \le C_1' E_8(g^{\Kn}_{\mathrm{JXZ}}) \le C_1' C_{\mathrm{JXZ}}^{1/2} C_0 \delta_1$, we reset $\|g^{\Kn}(T_* + \tau_0\Kn^2)\|_{H^7_3(\R^6)} \le \eta_0$ uniformly. Stepping forward by the fixed increment $\tau_0 \Kn^2$ inductively extends the nonnegative density $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \ge 0$ globally to $[0, \infty)$ with~\eqref{eq:nsf-global-bound}. Applying Lemma~\ref{lem:H7-to-loc} (with $\sigma = 1$) on every finite $[0, T]$ gives $F^{\Kn} \in C^1([0, \infty) \times \R^3 \times \R^3)$ and verifies hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} (with $M_F$ independent of $\Kn \in (0, 1)$). Moreover, under the rescaling $\tilde x = x/\Kn$, $\tau = t/\Kn^2$, $F^{\Kn} \ge 0$ satisfies $e^{\frac{1}{8}\vbr{v}^2} F^{\Kn} \in L^\infty([0, T] \times \R^3_x; H^2(\R^3_v))$ (as $g^{\Kn} \in C([0, T]; H^6(\R^6))$), so uniqueness on every $[0, T]$ among nonnegative solutions in the rescaled space $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ follows from~\cite[Theorem~1.2]{AMUXY2011Qual}, completing the proof of~(1).

\medskip
\noindent\emph{Step 5: Exact transport coefficients $\nu_p, \kappa_p > 0$ and incompressible NSF limit~(2).}
Let $\mathcal{H}_p := \{h \in L^2(\R^3_v) : |||h|||_{\Phi_{\gamma_p}} < \infty\}$ and $\mathcal{H}_p^\perp := \{h \in \mathcal{H}_p : P h = 0\}$. Since $|||h|||_{\Phi_{\gamma_p}} \gtrsim \|h\|_{L^2_v}$ (\cite[Proposition~2.2]{AMUXY2012Soft}, as $s_p + \frac{\gamma_p}{2} > 0$), any Cauchy sequence $\{h_m\}$ in $\mathcal{H}_p$ converges in $L^2(\R^3_v)$ (and a.e.\ along a subsequence) to some $h \in L^2(\R^3_v)$, and Fatou's lemma applied to the two nonnegative difference integrals in~\eqref{eq:amuxy-triple-norm} shows $|||h_m - h|||_{\Phi_{\gamma_p}} \to 0$; hence $\mathcal{H}_p$ and its closed subspace $\mathcal{H}_p^\perp$ are Hilbert spaces, with $C^\infty_c(\R^3_v)$ dense in $\mathcal{H}_p$ by Lemma~\ref{lem:local-H7-nonneg}(1). By~\cite[Proposition~2.1]{AMUXY2012Soft}, the symmetric bilinear form $\langle L_p h_1, h_2 \rangle_{L^2_v}$ is bounded and strictly coercive on $\mathcal{H}_p^\perp$: $\langle L_p h, h \rangle_{L^2_v} \asymp |||h|||_{\Phi_{\gamma_p}}^2$. Direct Gaussian integration shows that the Gaussian-weighted Burnett profiles $A_{ij} M^{1/2}$ and $B_i M^{1/2}$ (with $A_{ij}(v) = v_i v_j - \frac{|v|^2}{3}\delta_{ij}$ and $B_i(v) = v_i\big(\frac{|v|^2}{2} - \frac{5}{2}\big)$) belong to $\mathcal{S}(\R^3_v) \cap (\ker L_p)^\perp$ (by trace-freeness for $A_{ij} M^{1/2}$, and by parity together with $\int v_i^2(\frac{|v|^2}{2} - \frac{5}{2}) M\dd v = 0$ for $B_i M^{1/2}$). By the Lax--Milgram theorem, there exist unique $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2} \in \mathcal{H}_p^\perp$ solving $L_p(\hat A_{ij} M^{1/2}) = A_{ij} M^{1/2}$ and $L_p(\hat B_i M^{1/2}) = B_i M^{1/2}$. By coercivity (\cite[Proposition~2.1]{AMUXY2012Soft}),
\begin{align*}
\int_{\R^3} A_{ij} \hat A_{ij} M \dd v &= \langle L_p(\hat A_{ij} M^{1/2}), \hat A_{ij} M^{1/2} \rangle_{L^2_v} > 0, \\
\int_{\R^3} B_i \hat B_i M \dd v &= \langle L_p(\hat B_i M^{1/2}), \hat B_i M^{1/2} \rangle_{L^2_v} > 0,
\end{align*}
so $\nu_p > 0$ and $\kappa_p > 0$ in~\eqref{eq:intro-nu-kappa}. By $O(3)$-equivariance of $L_p$, the isotropic tensor identities
\begin{equation}\label{eq:isotropic-burnett}
\begin{aligned}
\int_{\R^3} A_{ij}(v) \hat A_{kl}(v) M(v)\dd v &= \nu_p\!\left(\delta_{ik}\delta_{jl} + \delta_{il}\delta_{jk} - \frac{2}{3}\delta_{ij}\delta_{kl}\right), \\
\int_{\R^3} B_i(v) \hat B_j(v) M(v)\dd v &= \frac{5}{2}\kappa_p\,\delta_{ij}
\end{aligned}
\end{equation}
hold (since contracting $k = i, l = j$ yields $\sum_{i, j} (\delta_{ii}\delta_{jj} + \delta_{ij}^2 - \frac{2}{3}\delta_{ij}^2) = 9 + 3 - 2 = 10$, and contracting $j = i$ yields $\sum_{i = 1}^3 \frac{5}{2}\delta_{ii} = \frac{15}{2}$; we derive these exact normalized constants directly here rather than relying on the printed viscosity prefactor and unprojected heat vector in~\cite{JXZ2018}).

We now pass to the limit $\Kn \downarrow 0$ directly from~\eqref{eq:nsf-global-bound} (following~\cite[Section~4]{JXZ2018} while recording the exact normalized coefficients and self-contained acoustic cancellation). Pairing~\eqref{eq:nsf-g-pde} with $M^{1/2}$, $v M^{1/2}$, and $\frac{2}{5}\big(\frac{|v|^2}{2} - \frac{5}{2}\big) M^{1/2} = \big(\frac{|v|^2}{5} - 1\big) M^{1/2}$---noting that $\langle g^{\Kn}, (\frac{|v|^2}{5} - 1) M^{1/2} \rangle_{L^2_v} = \tilde\theta^{\Kn}$ and $\langle v_i M^{1/2}, (\frac{|v|^2}{5} - 1) P g^{\Kn}\rangle_{L^2_v} \equiv 0$---yields the exact local conservation laws
\begin{equation}\label{eq:nsf-cons-laws}
\begin{aligned}
\partial_t \rho^{\Kn} + \frac{1}{\Kn} \divx u^{\Kn} &= 0, \\
\partial_t u^{\Kn}_i + \frac{1}{\Kn} \partial_{x_i}(\rho^{\Kn} + \theta^{\Kn}) + \sum_{j = 1}^3 \partial_{x_j} \left\langle A_{ij} M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_v} &= 0, \\
\partial_t \tilde\theta^{\Kn} + \frac{2}{5} \sum_{j = 1}^3 \partial_{x_j} \left\langle B_j M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_v} &= 0.
\end{aligned}
\end{equation}
By~\eqref{eq:nsf-global-bound}, $(\rho^{\Kn}, u^{\Kn}, \theta^{\Kn})$ is uniformly bounded in $L^\infty([0, \infty); H^8(\R^3))$, and $\Kn^{-1} \|g_2^{\Kn}\|_{L^2_t X^8} \le C \delta_1$. From~\eqref{eq:nsf-cons-laws}, both $\partial_t(\Leray u^{\Kn})$ and $\partial_t \tilde\theta^{\Kn}$ are uniformly bounded in $L^2([0, \infty); H^7(\R^3))$. For any sequence $\Kn_n \downarrow 0$, passing to a subsequence yields weak-$\star$ limits $(\rho, u, \theta) \in L^\infty([0, \infty); H^8(\R^3))$ obeying $\divx u = 0$ and $\nabla_x(\rho + \theta) = 0$ (hence $\rho + \theta = 0$ in $H^8(\R^3)$, $\Leray u = u$, and $\frac{3}{5}\theta - \frac{2}{5}\rho = \theta$). By equicontinuity in $H^7(\R^3)$ (from the $L^2_t H^7$ time-derivative bound) and Rellich--Kondrachov on every bounded ball $B_R \subset \R^3$, the pair $(\Leray u^{\Kn_n}, \tilde\theta^{\Kn_n})$ converges strongly to $(u, \theta)$ in $C([0, T]; H^{7 - \eta}(B_R))$ for every $T > 0$ and $\eta > 0$, while the acoustic modes $w^{\Kn_n} := \rho^{\Kn_n} + \theta^{\Kn_n}$ and $q^{\Kn_n} := (I - \Leray) u^{\Kn_n}$ converge weakly-$\star$ to $0$ in $L^\infty([0, \infty); H^8(\R^3))$.

Using $A_{ij} M^{1/2} = L_p(\hat A_{ij} M^{1/2})$, $B_j M^{1/2} = L_p(\hat B_j M^{1/2})$, symmetry of $L_p$ on $\mathcal{H}_p$, and $\frac{1}{\Kn} L_p g_2^{\Kn} = -\Kn \partial_t g^{\Kn} - v \cdot \nabla_x g^{\Kn} + \Gamma_p(g^{\Kn}, g^{\Kn})$ from~\eqref{eq:nsf-g-pde} (with all pairings against $h \in \{\hat A_{ij} M^{1/2}, \hat B_j M^{1/2}\} \subset \mathcal{H}_p^\perp$ justified by $\mathcal{H}_p$--$\mathcal{H}_p^*$ form-space duality and density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_p$ from Lemma~\ref{lem:local-H7-nonneg}(1)), we expand the stress and heat-flux moments in~\eqref{eq:nsf-cons-laws}:
\begin{align}
\left\langle A_{ij} M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_v} &= -\langle \hat A_{ij} M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_v} \nonumber \\
&\quad + \langle \hat A_{ij} M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{L^2_v} + R^{\Kn}_{u, ij}, \label{eq:stress-expand} \\
\left\langle B_j M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_v} &= -\langle \hat B_j M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_v} \nonumber \\
&\quad + \langle \hat B_j M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{L^2_v} + R^{\Kn}_{\theta, j}, \label{eq:heat-expand}
\end{align}
where the remainders decompose explicitly as $R^{\Kn}_{u, ij} = \partial_t U^{\Kn}_{u, ij} + V^{\Kn}_{u, ij}$ and $R^{\Kn}_{\theta, j} = \partial_t U^{\Kn}_{\theta, j} + V^{\Kn}_{\theta, j}$ (for $h \in \{\hat A_{ij} M^{1/2}, \hat B_j M^{1/2}\} \subset \mathcal{H}_p^\perp$), with time-derivative primitive $U^{\Kn} := -\Kn \langle h, g^{\Kn} \rangle_{L^2_v}$ and $L^2$-controlled part $V^{\Kn} := -\langle h, v \cdot \nabla_x g_2^{\Kn} \rangle_{L^2_v} + \langle h, \Gamma_p(g_1^{\Kn}, g_2^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_1^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_2^{\Kn}) \rangle_{L^2_v}$. On every finite window $(0, T)$:
\begin{itemize}
\item The global time-derivative primitives satisfy $\|U^{\Kn}_u, U^{\Kn}_\theta\|_{L^\infty([0, T];\, H^8(\R^3))} = O(\Kn)$ by~\eqref{eq:nsf-global-bound}.
\item For $-\langle h, v \cdot \nabla_x g_2^{\Kn} \rangle_{L^2_v}$, moving $v$ onto the microscopic fluctuation yields $|\langle h, v \cdot \nabla_x g_2^{\Kn} \rangle_{L^2_v}| \le \|h\|_{L^2_v} \|\vbr{v} \nabla_x g_2^{\Kn}\|_{L^2_v}$, whose $L^2((0, T); H^1(\R^3_x))$ norm is at most $C \|g_2^{\Kn}\|_{L^2([0, T]; B^7_3(\R^6))} \le C \Kn \delta_1 = O(\Kn)$ via~\eqref{eq:nsf-global-bound}.
\item For the cross and microscopic collision terms, applying~\cite[Proposition~3.4]{AMUXY2012Soft} (equivalently~\cite[Proposition~2.3]{AMUXY2011Hard}, since $\gamma_p + 3 s_p = 1 - \frac{1}{p} > 0$) and~\cite[Proposition~2.2]{AMUXY2012Soft} pointwise in $(t, x)$ yields
\begin{align*}
&\big|\langle h,\, \Gamma_p(g_1^{\Kn}, g_2^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_1^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_2^{\Kn}) \rangle_{L^2_v}\big| \\
&\quad \lesssim |||h|||_{\Phi_{\gamma_p}}\big(|A(g^{\Kn})| + |||g_2^{\Kn}|||_{\Phi_{\gamma_p}}\big) |||g_2^{\Kn}|||_{\Phi_{\gamma_p}},
\end{align*}
whose $L^2((0, T) \times \R^3_x)$ norm is bounded via~\eqref{eq:nsf-global-bound} by
\[
C\Big(\|A(g^{\Kn})\|_{L^\infty_{t, x}} + \|g_2^{\Kn}\|_{L^\infty_t H^7_3}\Big)\|g_2^{\Kn}\|_{L^2_t X^0} \le C \Kn \delta_1^2 = O(\Kn).
\]
\end{itemize}
Hence $\|V^{\Kn}_u, V^{\Kn}_\theta\|_{L^2((0, T) \times \R^3)} = O(\Kn)$ while $\|U^{\Kn}_u, U^{\Kn}_\theta\|_{L^\infty([0, T];\, H^8(\R^3))} = O(\Kn)$.
For the leading terms in~\eqref{eq:stress-expand}--\eqref{eq:heat-expand}:
\begin{itemize}
\item Since
\[(I - P)(v \cdot \nabla_x g_1^{\Kn}) = \sum_{k, l} (\partial_{x_k} u^{\Kn}_l) A_{kl} M^{1/2} + \sum_k (\partial_{x_k} \theta^{\Kn}) B_k M^{1/2}\] and $\hat A_{ij} M^{1/2}, \hat B_j M^{1/2} \in (\ker L_p)^\perp$ have opposite parities in $v$,~\eqref{eq:isotropic-burnett} gives
\[
-\langle \hat A_{ij} M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_v} = -\nu_p \Sigma_{ij}(u^{\Kn}), \qquad
-\langle \hat B_j M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_v} = -\frac{5}{2} \kappa_p\,\partial_{x_j}\theta^{\Kn},
\]
where $\Sigma_{ij}(u) := \partial_{x_i} u_j + \partial_{x_j} u_i - \frac{2}{3}(\divx u)\delta_{ij}$.
\item Differentiating $\Qncsym(M e^{\tau \phi}, M e^{\tau \phi}) \equiv 0$ twice at $\tau = 0$ (for $\phi := \rho^{\Kn} + u^{\Kn}\cdot v + \theta^{\Kn}\frac{|v|^2 - 3}{2}$) gives the exact Maxwellian identity $\Gamma_p(g_1^{\Kn}, g_1^{\Kn}) = \frac{1}{2} L_p(\phi^2 M^{1/2})$. By symmetry of $L_p$ and Gaussian moment evaluation,
\begin{align*}
\langle \hat A_{ij} M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{L^2_v} &= \frac{1}{2} \int_{\R^3} A_{ij}(v) \phi^2 M(v)\dd v = u^{\Kn}_i u^{\Kn}_j - \frac{|u^{\Kn}|^2}{3} \delta_{ij}, \\
\langle \hat B_j M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{L^2_v} &= \frac{1}{2} \int_{\R^3} B_j(v) \phi^2 M(v)\dd v = \frac{5}{2} u^{\Kn}_j \theta^{\Kn}
\end{align*}
(using $\int v_1^2(\frac{|v|^2}{2} - \frac{5}{2}) M = 0$ and $\int v_1^2(\frac{|v|^2}{2} - \frac{5}{2})(\frac{|v|^2}{2} - \frac{3}{2}) M = \frac{35 - 40 + 15}{4} = \frac{5}{2}$).
\end{itemize}
Substituting~\eqref{eq:stress-expand}--\eqref{eq:heat-expand} into~\eqref{eq:nsf-cons-laws}, the factor $\frac{2}{5}$ in the $\tilde\theta^{\Kn}$ equation cancels $\frac{5}{2}$ identically on \emph{both} the convective term $u^{\Kn}\theta^{\Kn}$ and the diffusive term $\kappa_p \nabla_x \theta^{\Kn}$:
\begin{align*}
\partial_t (\Leray u^{\Kn}) + \Leray \divx(u^{\Kn} \otimes u^{\Kn}) - \nu_p \Delta_x (\Leray u^{\Kn}) &= -\Leray \divx R^{\Kn}_u, \\
\partial_t \tilde\theta^{\Kn} + \divx(u^{\Kn} \theta^{\Kn}) - \kappa_p \Delta_x \theta^{\Kn} &= -\frac{2}{5} \divx R^{\Kn}_\theta.
\end{align*}
To cancel the quadratic acoustic self-interactions without passing local distributions through the nonlocal Leray projector $\Leray$, test the momentum equation against arbitrary $\Phi \in C^\infty_c((0, T) \times \R^3; \R^3)$ with $\divx \Phi = 0$ (so $\Leray \Phi = \Phi$ and $\Leray$ moves onto $\Phi$ by $L^2$-self-adjointness) and test the temperature equation against arbitrary $\Psi \in C^\infty_c((0, T) \times \R^3; \R)$. Write $u^{\Kn} = \Leray u^{\Kn} + q^{\Kn}$ and $\theta^{\Kn} = \tilde\theta^{\Kn} + \frac{2}{5} w^{\Kn}$. From~\eqref{eq:nsf-cons-laws} (and $\theta^{\Kn} = \frac{5}{3}\tilde\theta^{\Kn} + \frac{2}{3}\rho^{\Kn}$), the acoustic modes obey
\[
\partial_t w^{\Kn} + \frac{5}{3\Kn} \divx q^{\Kn} = f_1^{\Kn}, \qquad \partial_t q^{\Kn} + \frac{1}{\Kn} \nabla_x w^{\Kn} = f_2^{\Kn},
\]
with $f_1^{\Kn}, f_2^{\Kn}$ uniformly bounded in $L^2([0, \infty); H^7(\R^3))$. Because $q^{\Kn}$ is curl-free, $\divx(q^{\Kn} \otimes q^{\Kn}) = (\divx q^{\Kn}) q^{\Kn} + \frac{1}{2}\nabla_x |q^{\Kn}|^2$, and substituting $\divx q^{\Kn} = \frac{3\Kn}{5}(f_1^{\Kn} - \partial_t w^{\Kn})$ and $\Kn \partial_t q^{\Kn} = -\nabla_x w^{\Kn} + \Kn f_2^{\Kn}$ yields
\begin{align*}
\divx(q^{\Kn} \otimes q^{\Kn}) &= \nabla_x\!\left(\frac{1}{2}|q^{\Kn}|^2 - \frac{3}{10}(w^{\Kn})^2\right) - \frac{3\Kn}{5}\partial_t(w^{\Kn} q^{\Kn}) + \frac{3\Kn}{5}(f_1^{\Kn} q^{\Kn} + w^{\Kn} f_2^{\Kn}), \\
\frac{2}{5}\divx(q^{\Kn} w^{\Kn}) &= -\frac{\Kn}{5}\partial_t\!\left(\frac{3}{5}(w^{\Kn})^2 + |q^{\Kn}|^2\right) + \frac{2\Kn}{5}\left(\frac{3}{5} f_1^{\Kn} w^{\Kn} + q^{\Kn}\cdot f_2^{\Kn}\right).
\end{align*}
When paired with the divergence-free compactly supported test $\Phi$, the pure gradient vanishes identically, while the time-derivative primitives $\Kn w^{\Kn} q^{\Kn}$ and $\Kn(\frac{3}{5}(w^{\Kn})^2 + |q^{\Kn}|^2)$ and the $O(\Kn)$ source terms all vanish in $L^2((0, T) \times \R^3)$ (since $(w^{\Kn}, q^{\Kn})$ is uniformly bounded in $L^\infty_t H^8(\R^3)$ and $(f_1^{\Kn}, f_2^{\Kn})$ in $L^2_t H^7(\R^3)$). Similarly, integrating by parts in $(t, x)$ eliminates the right-hand sides $-\Leray\divx(\partial_t U^{\Kn}_u + V^{\Kn}_u)$ and $-\frac{2}{5}\divx(\partial_t U^{\Kn}_\theta + V^{\Kn}_\theta)$ via the global $O(\Kn)$ bounds on $U^{\Kn}_u, U^{\Kn}_\theta$ in $L^\infty([0, T]; H^8(\R^3))$ and on $V^{\Kn}_u, V^{\Kn}_\theta$ in $L^2((0, T) \times \R^3)$, every mixed product of strong $(\Leray u^{\Kn_n}, \tilde\theta^{\Kn_n})$ with weak-to-zero $(q^{\Kn_n}, w^{\Kn_n})$ is uniformly bounded in $L^2((0, T) \times \R^3)$ and vanishes against compactly supported $(\Phi, \Psi)$, and $(\Leray u^{\Kn}(0), \tilde\theta^{\Kn}(0)) \to (\Leray u_0, \frac{3}{5}\theta_0 - \frac{2}{5}\rho_0)$ strongly in $H^8(\R^3)$ by~\eqref{eq:init-max-expand}. Passing to the limit $\Kn_n \downarrow 0$ and invoking density of compactly supported divergence-free fields in $\{v \in L^2(\R^3) : \divx v = 0\}$ shows that $(u, \theta) \in L^\infty([0, \infty); H^8(\R^3))$ solves~\eqref{eq:nsf-intro} with exact transport coefficients~\eqref{eq:intro-nu-kappa} and pressure $\pi := -\Delta_x^{-1} \divx\divx(u \otimes u)$; since $H^8(\R^3)$ is an algebra,~\eqref{eq:nsf-intro} yields $(\partial_t u, \partial_t \theta) \in L^\infty([0, \infty); H^6(\R^3))$, whence $H^6$--$H^8$ interpolation gives $(u, \theta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$.

Moreover, if $(u^{(1)}, \theta^{(1)})$ and $(u^{(2)}, \theta^{(2)})$ are two solutions of~\eqref{eq:nsf-intro} in $L^\infty([0, T]; H^8(\R^3))$ with identical initial data, setting $(\bar u, \bar\theta) := (u^{(1)} - u^{(2)}, \theta^{(1)} - \theta^{(2)})$ and taking the $L^2(\R^3)$ energy estimate yields $\frac{1}{2}\frac{\dd}{\dd t}(\|\bar u\|_{L^2}^2 + \|\bar\theta\|_{L^2}^2) \le \|\nabla_x(u^{(2)}, \theta^{(2)})\|_{L^\infty}(\|\bar u\|_{L^2}^2 + \|\bar\theta\|_{L^2}^2)$, so Gr\"onwall's inequality gives uniqueness. Consequently, every subsequence converges to the same unique limit $(u, \theta)$, proving~\eqref{eq:nsf-hydro-conv} for the full family $\Kn \downarrow 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nsf-newton}}\label{subsec:proof-nsf-newton}

\begin{proof}[Proof of Theorem~\ref{thm:nsf-newton}]
Let $\delta_1 = \delta_1(p) > 0$ be given by Proposition~\ref{prop:nsf-regularity}, let $(\rho_0, u_0, \theta_0) \in H^8(\R^3)$ satisfy $\|(\rho_0, u_0, \theta_0)\|_{H^8(\R^3)} \le \delta_1$, and let $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \in C^1([0, \infty) \times \R^3 \times \R^3)$ ($\Kn \in (0, 1)$) and $(u, \theta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$ be the global nonnegative Boltzmann solutions and the unique global incompressible Navier--Stokes--Fourier solution given by Proposition~\ref{prop:nsf-regularity}. Fix any finite $T > 0$ and choose $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$. By Proposition~\ref{prop:nsf-regularity}(1), each $F^{\Kn}$ satisfies hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} on $[0, T]$ with $\sigma = 1$ and $M_F$ independent of $\Kn \in (0, 1)$.

We construct a strictly monotone diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and vanishing physical interaction range $\Lambda R_m \eps_m \to 0$ inductively. For each integer $m \ge 1$ (imposing $\Kn_m < \Kn_{m - 1}$, $\Rball_m > \Rball_{m - 1}$, $R_m > R_{m - 1}$, and $\eps_m < \eps_{m - 1}$ when $m \ge 2$):
\begin{enumerate}
\item Choose $\Kn_m \in (0, \min(\frac{1}{2}, \frac{1}{m})) \subset (0, 1)$, and set the velocity truncation scale
\begin{equation}\label{eq:nsf-Vm-def}
V_m := \max\!\left(1,\; \sqrt{\frac{1}{\beta} \log\frac{m}{\Kn_m}}\right).
\end{equation}
\item With $\Kn = \Kn_m$ fixed, let $C(\Kn_m, T)$, $\Rball_0(\Kn_m, T)$, and $R_0(\Kn_m, T)$ be the constants of Proposition~\ref{prop:localization}(2) ($\sigma = 1$). Using~\eqref{eq:Res-Rball-vanish}, choose $\Rball_m \ge \max(m, \Rball_0(\Kn_m, T))$ large enough that
\[
\frac{C(\Kn_m, T)}{\Kn_m} \sup_{t \in [0, T]} \|\Res_{\Rball_m}^{(1)}(t)\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\]
\item Since $p > 2$, choose $R_m \ge \max(m, R_0(\Kn_m, T))$ large enough that $\frac{C(\Kn_m, T)}{\Kn_m} R_m^{2 - p} \le \frac{1}{m}$. Let $g_m := g_{R_m, \Rball_m} \in C^1([0, T] \times \R^3 \times \R^3)$ be the nonnegative truncated Boltzmann solution of~\eqref{eq:gRR-pde}, with total mass $M_m := M_{\Kn_m, \Rball_m} = \iint \zeta_{\Rball_m} F^{\Kn_m}_{\mathrm{in}} \dd x\dd v > 0$. By~\eqref{eq:gRR-err},
\begin{equation}\label{eq:nsf-diag-gm}
\begin{aligned}
\frac{1}{\Kn_m} \sup_{t \in [0, T]} \big\|g_m(t) - \zeta_{\Rball_m} F^{\Kn_m}(t)\big\|_{\infty, 2\beta + \delta_0/4} &\le \frac{2}{m}, \\
\sup_{t \in [0, T]} \|g_m(t)\|_{\infty, 2\beta} &\le 2 M_F.
\end{aligned}
\end{equation}
\item With $(\Kn_m, \Rball_m, R_m)$ fixed, apply Proposition~\ref{prop:localization}(3) ($\sigma = 1$, activity $\mu_m = M_m / (\Kn_m \eps_m^2)$, $\tilde\eps_m = \eps_m \sqrt{\Kn_m / M_m}$). Using~\eqref{eq:loc-Fk-L1} and~\eqref{eq:loc-F1-weighted}, choose $\eps_m > 0$ obeying $\eps_m < \min\{1/m,\, \allowbreak (\Lambda R_m m)^{-1}\}$ and $\eps_m \le \eps_0(\Kn_m, \allowbreak \Rball_m, \allowbreak R_m, \allowbreak T)$ such that $\Lambda R_m \eps_m < \frac{1}{m}$, $|\log\tilde\eps_m| \ge \max(2, m)$ (so the $k = 2$ estimate applies already at $m = 1$), and the density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(\Kn_m^{-1} t)$ obey:
\begin{align}
\sup_{t \in [0, T]} \big\|F_k^{(m)}(t) - g_m(t)^{\otimes k}\big\|_{L^1((\R^3 \times \R^3)^k)} &\le \frac{1}{m} \qquad \forall\, 1 \le k \le \max(2, m), \label{eq:nsf-diag-Fk} \\
\frac{V_m^4}{\Kn_m^2} \sup_{t \in [0, T]} \Big(\big\|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\big\|_{L^1} + 2 M_m \big\|F_1^{(m)}(t) - g_m(t)\big\|_{L^1} & \nonumber \\
+ \Kn_m \eps_m^2 M_m\Big) &\le \frac{1}{m}, \label{eq:nsf-diag-var} \\
\frac{1}{\Kn_m} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(m)}(t, x, v) - g_m(t, x, v)\big|\dd x\dd v &\le \frac{1}{m}. \label{eq:nsf-diag-w1}
\end{align}
\end{enumerate}

\emph{Proof of~(i) (Local equilibrium and chaos~\eqref{eq:thm-nsf-chaos}).}
Fix any compact set $K \subset \R^3$ and any integer $k \ge 1$, and pick $R_K \ge 1$ with $K \subset B_{R_K}$. For all $m \ge \max(k, \lceil R_K \rceil)$, we have $\zeta_{\Rball_m} \equiv 1$ on $K$. By~\eqref{eq:nsf-diag-gm} and~\eqref{eq:nsf-global-bound},
\begin{align*}
&\sup_{t \in [0, T]} \|g_m(t) - M\|_{L^1(K \times \R^3)} \\
&\quad \le \sup_{t \in [0, T]} \|g_m(t) - F^{\Kn_m}(t)\|_{L^1(K \times \R^3)} + \Kn_m \sup_{t \in [0, T]} \|M^{1/2} g^{\Kn_m}(t)\|_{L^1(K \times \R^3)} \\
&\quad \le |K|\left(\frac{\pi}{2\beta}\right)^{3/2} \frac{2\Kn_m}{m} + |K|^{1/2} \|M^{1/2}\|_{L^2_v} C_p^{1/2} \delta_1 \Kn_m \xrightarrow{\;m \to \infty\;} 0.
\end{align*}
Since $\|g_m(t)\|_{L^1(K \times \R^3)} + \|M\|_{L^1(K \times \R^3)} \le C_K$ uniformly for $m \ge \lceil R_K \rceil$, combining~\eqref{eq:nsf-diag-Fk} with the $L^1$ tensor-power telescoping bound $\|g_m^{\otimes k} - M^{\otimes k}\|_{L^1((K\times\R^3)^k)} \le k C_K^{k - 1} \|g_m - M\|_{L^1(K\times\R^3)}$ proves~\eqref{eq:thm-nsf-chaos}.

\medskip
\noindent\emph{Proof of~(ii) (Macroscopic NSF moments~\eqref{eq:thm-nsf-moments} and empirical observables).}
Fix any divergence-free vector field $\varphi \in C^\infty_c(\R^3; \R^3)$ ($\divx\varphi = 0$) and any scalar test function $\psi \in C^\infty_c(\R^3; \R)$, and pick $R_* \ge 1$ so that $\supp(\varphi) \cup \supp(\psi) \subset B_{R_*}$. For all $m \ge \lceil R_* \rceil$, we have $\zeta_{\Rball_m} \equiv 1$ on $B_{R_*}$. Set $a_u(x, v) := \varphi(x) \cdot v$ and $a_\theta(x, v) := \psi(x)\big(\frac{|v|^2}{5} - 1\big)$, and let $a \in \{a_u, a_\theta\}$ with corresponding macroscopic target $\bar I(t) \in \{\int \varphi \cdot u(t)\dd x,\; \int \psi\,\theta(t)\dd x\}$ and kinetic moment $I^{\Kn_m}(t) := \iint a(x, v) M(v)^{1/2} g^{\Kn_m}(t, x, v)\dd x\dd v$. Notice that:
\begin{itemize}
\item For $a = a_u$: since $\divx\varphi = 0 \implies \Leray\varphi = \varphi$ and $\Leray$ is self-adjoint on $L^2(\R^3)$, we have $I^{\Kn_m}(t) = \int_{B_{R_*}} \varphi \cdot (\Leray u^{\Kn_m})(t)\dd x$, so
\[
\sup_{t \in [0, T]} |I^{\Kn_m}(t) - \bar I(t)| \le \|\varphi\|_{L^2(B_{R_*})} \sup_{t \in [0, T]} \|\Leray u^{\Kn_m}(t) - u(t)\|_{L^2(B_{R_*})} \to 0
\]
by~\eqref{eq:nsf-hydro-conv}.
\item For $a = a_\theta$: $I^{\Kn_m}(t) = \int_{B_{R_*}} \psi\,\tilde\theta^{\Kn_m}(t)\dd x$, so
\[
\sup_{t \in [0, T]} |I^{\Kn_m}(t) - \bar I(t)| \le \|\psi\|_{L^2(B_{R_*})} \sup_{t \in [0, T]} \|\tilde\theta^{\Kn_m}(t) - \theta(t)\|_{L^2(B_{R_*})} \to 0
\]
by~\eqref{eq:nsf-hydro-conv}.
\end{itemize}
Moreover, because $|a(x, v)| \le C_a (1 + |v|^2)\mathbf{1}_{B_{R_*}}(x)$ and $\zeta_{\Rball_m} \equiv 1$ on $B_{R_*}$, splitting
\[
G_1^{(m)} - M^{1/2} g^{\Kn_m} = \Kn_m^{-1}(F_1^{(m)} - g_m) + \Kn_m^{-1}(g_m - \zeta_{\Rball_m} F^{\Kn_m})
\]
on $B_{R_*} \times \R^3$ and applying~\eqref{eq:nsf-diag-w1} and~\eqref{eq:nsf-diag-gm} gives
\begin{align*}
&\sup_{t \in [0, T]} \left|\iint_{\R^3 \times \R^3} a(x, v) G_1^{(m)}(t, x, v)\dd x\dd v - I^{\Kn_m}(t)\right| \\
&\quad \le \frac{C_a}{\Kn_m} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\big|F_1^{(m)}(t) - g_m(t)\big|\dd x\dd v \\
&\qquad + \frac{C_a}{\Kn_m} |B_{R_*}| \left(\int_{\R^3} (1 + |v|^2) e^{-2\beta |v|^2}\dd v\right) \sup_{t \in [0, T]} \|g_m(t) - \zeta_{\Rball_m} F^{\Kn_m}(t)\|_{\infty, 2\beta + \delta_0/4} \\
&\quad \le \frac{C_a'}{m} \xrightarrow{\;m \to \infty\;} 0.
\end{align*}
Combining this with $\sup_{t \in [0, T]} |I^{\Kn_m}(t) - \bar I(t)| \to 0$ proves~\eqref{eq:thm-nsf-moments}.

Finally, for the centered rescaled empirical fluid observable
\begin{equation}\label{eq:nsf-empirical-def}
\mathcal{O}_m(t, a) := \frac{1}{\Kn_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(z_i(\Kn_m^{-1} t)\big) - \iint_{\R^3 \times \R^3} a(x, v) M(v)\dd x\dd v\right),
\end{equation}
we split $\mathcal{O}_m(t, a) - \bar I(t) = J_1^{(m)}(t) + J_2^{(m)}(t) + J_3^{(m)}(t)$ using the velocity cutoff $a_{V_m}(x, v) := a(x, v)\mathbf{1}_{|v| \le V_m}$ and $a_{V_m}^c(x, v) := a(x, v)\mathbf{1}_{|v| > V_m}$ with $V_m$ from~\eqref{eq:nsf-Vm-def}:
\begin{align*}
J_1^{(m)}(t) &:= \frac{1}{\Kn_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}\big(z_i(\Kn_m^{-1} t)\big) - \iint a_{V_m} g_m(t)\dd z\right), \\
J_2^{(m)}(t) &:= \frac{1}{\Kn_m}\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}^c\big(z_i(\Kn_m^{-1} t)\big) - \iint a_{V_m}^c g_m(t)\dd z\right), \\
J_3^{(m)}(t) &:= \frac{1}{\Kn_m} \iint a(z)\big(g_m(t, z) - M(v)\big)\dd z - \bar I(t).
\end{align*}
The deterministic term $J_3^{(m)}(t) = \frac{1}{\Kn_m}\iint a(g_m - \zeta_{\Rball_m} F^{\Kn_m}) + (I^{\Kn_m}(t) - \bar I(t))$ vanishes uniformly on $[0, T]$ as proved above. For the bounded random term $J_1^{(m)}(t)$, since $\|a_{V_m}\|_\infty \le 2 C_a V_m^2$, expanding $\E[J_1^{(m)}(t)^2]$ via~\eqref{eq:loc-Fk-def} for $k = 1, 2$ (using $\iint F_1^{(m)}(t) \le M_m$ and $\iint g_m(t) = M_m$) and applying~\eqref{eq:nsf-diag-var} yields
\[
\sup_{t \in [0, T]} \E\big[|J_1^{(m)}(t)|\big] \le \sup_{t \in [0, T]} \E\big[J_1^{(m)}(t)^2\big]^{1/2} \le 2 C_a m^{-1/2} \xrightarrow{\;m \to \infty\;} 0.
\]
For the velocity-tail random term $J_2^{(m)}(t)$, taking expectations via~\eqref{eq:loc-Fk-def} ($k = 1$) and using~\eqref{eq:nsf-diag-gm} and~\eqref{eq:nsf-diag-w1} yields
\begin{align*}
\sup_{t \in [0, T]} \E\big[|J_2^{(m)}(t)|\big]
&\le \frac{C_a}{\Kn_m} \sup_{t \in [0, T]} \iint_{B_{R_*} \times \{|v| > V_m\}} (1 + |v|^2)\big(F_1^{(m)}(t) + g_m(t)\big)\dd x\dd v \\
&\le \frac{C_a}{\Kn_m} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\big|F_1^{(m)}(t) - g_m(t)\big|\dd x\dd v \\
&\quad + \frac{2 C_a}{\Kn_m} \sup_{t \in [0, T]} \iint_{B_{R_*} \times \{|v| > V_m\}} (1 + |v|^2) g_m(t)\dd x\dd v \\
&\le \frac{C_a}{m} + \frac{4 C_a M_F |B_{R_*}|}{\Kn_m} \int_{|v| > V_m} (1 + |v|^2) e^{-2\beta |v|^2}\dd v \\
&\le \frac{C_a}{m} + \frac{C(a, \beta, M_F)}{\Kn_m} e^{-\beta V_m^2} \le \frac{C'(a, \beta, M_F)}{m} \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
where the last step uses $e^{-\beta V_m^2} \le \Kn_m / m$ from~\eqref{eq:nsf-Vm-def}. Therefore $\sup_{t \in [0, T]} \E\big[|\mathcal{O}_m(t, a) - \bar I(t)|\big] \to 0$ (with the supremum outside the expectation), and Markov's inequality yields convergence in probability uniformly over deterministic times $t \in [0, T]$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}